\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathmorphing}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\Bun}{\operatorname{Bun}}

\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\pr}{\operatorname{pr}}

\newcommand{\Frob}{\operatorname{Frob}}

\setlist{itemsep=3pt,topsep=5pt}
\newcommand{\step}[2]{\medskip\noindent\textit{Step #1: #2.}\ }
\theoremstyle{plain}
\newtheorem{extinput}{Input}
\crefname{extinput}{Input}{Inputs}

\makeatletter
\newcommand{\extlabel}[2]{\expandafter\gdef\csname ext@#1\endcsname{#2}}
\newcommand{\xref}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\textup{#1.\csname ext@#1:#2\endcsname}}}

\newcommand{\xnum}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\csname ext@#1:#2\endcsname}}
\makeatother
\newcommand{\seriestitle}{Automorphic realization of Langlands parameters for split groups over global function fields}

\hypersetup{
 pdftitle={\seriestitle, I: Arithmetic foundations and the main theorems},
 pdfauthor={Boyang Hu}
}
\title{\seriestitle\\[6pt]\Large I. Arithmetic foundations and the main theorems}
\author{Boyang Hu\\[3pt]
{\normalsize Tsinghua University}}
\date{12 November 2026}
\begin{document}
\extlabel{II:rw:sec:II-introduction}{1}
\extlabel{II:fl:def:intro-parameter}{1.1}
\extlabel{II:fl:eq:main-full-label}{1.1}
\extlabel{II:rw:thm:II-main}{1.2}
\extlabel{II:rw:sec:earlier-work}{1.2}
\extlabel{II:fl:sec:strategy}{2}
\extlabel{II:rw:fig:geometry-dependencies}{1}
\extlabel{II:rw:sec:dependencies}{2.7}
\extlabel{II:rw:sec:inputs}{3}
\extlabel{II:rw:in:gr}{1}
\extlabel{II:rw:in:hs}{2}
\extlabel{II:rw:in:saito}{3}
\extlabel{II:rw:in:microstalk}{4}
\extlabel{II:rw:sec:from-I}{3.2}
\extlabel{II:fl:sec:parameters-parameters}{4}
\extlabel{II:fl:app:conventions}{4}
\extlabel{II:fl:def:full-excursion-summand}{4.1}
\extlabel{II:rw:sec:geometric-route}{5}
\extlabel{II:rw:eq:curve-pushout-guide}{5.1}
\extlabel{II:rw:eq:valuation-flag-guide}{5.2}
\extlabel{II:rw:eq:hecke-correspondence-guide}{5.3}
\extlabel{II:rw:def:hecke-family}{5.1}
\extlabel{II:fl:sec:punctured-spectral-fibre}{6}
\extlabel{II:rw:setup:auxiliary-curve}{6.1}
\extlabel{II:fl:lem:geometric-centralizer-torus}{6.2}
\extlabel{II:rw:lem:betti-comparison}{6.3}
\extlabel{II:fl:lem:puncture-fibre-model}{6.4}
\extlabel{II:fl:eq:puncture-fibre}{6.1}
\extlabel{II:fl:lem:puncture-compactness}{6.5}
\extlabel{II:fl:eq:puncture-vacuum}{6.2}
\extlabel{II:fl:eq:projected-vacuum-coefficient}{6.3}
\extlabel{II:rw:eq:arithmetic-coefficient-pullback}{6.4}
\extlabel{II:fl:lem:coarse-covariance}{6.6}
\extlabel{II:fl:eq:puncture-family-hecke}{6.5}
\extlabel{II:rw:eq:family-by-spectral-action}{6.6}
\extlabel{II:fl:lem:scalar-coefficient-covariance}{6.7}
\extlabel{II:rw:rem:homotopy-naturality}{6.8}
\extlabel{II:fl:prop:puncture-exact-trace}{6.10}
\extlabel{II:fl:eq:puncture-exact-trace}{6.7}
\extlabel{II:fl:sec:low-rank-example}{6.4}
\extlabel{II:fl:eq:rank-one-centralizer}{6.8}
\extlabel{II:fl:eq:rank-one-nonzero-trace}{6.9}
\extlabel{II:fl:sec:geometrization}{7}
\extlabel{II:fl:sec:marked-parameter-lifting}{7.1}
\extlabel{II:fl:thm:marked-lifting}{7.1}
\extlabel{II:fl:lem:compact-finite-coefficients}{7.2}
\extlabel{II:fl:lem:local-cocycle-approximation}{7.3}
\extlabel{II:fl:lem:finite-local-lift}{7.4}
\extlabel{II:fl:cor:boundary-return-relations}{7.5}
\extlabel{II:fl:lem:weillocal-reversal}{7.6}
\extlabel{II:fl:prop:geometrization-theta}{7.7}
\extlabel{II:fl:eq:integral-composite}{7.1}
\extlabel{II:fl:eq:composite-theta}{7.2}
\extlabel{II:fl:eq:theta-sign}{7.3}
\extlabel{II:rw:eq:t-normalized}{7.4}
\extlabel{II:fl:eq:explicit-smoothing}{7.5}
\extlabel{II:rw:sec:extending-parameter}{7.4}
\extlabel{II:rw:eq:branch-coordinates}{7.6}
\extlabel{II:fl:lem:balanced-parameter-tower}{7.9}
\extlabel{II:rw:eq:node-chart}{7.7}
\extlabel{II:fl:prop:geometrized-parameter}{7.10}
\extlabel{II:rw:sec:example-curve}{7.5}
\extlabel{II:fl:eq:rank-one-section}{7.8}
\extlabel{II:fl:eq:rank-one-smoothing}{7.9}
\extlabel{II:fl:sec:hecke-extension}{8}
\extlabel{II:fl:sec:valued-nodal-family}{8.1}
\extlabel{II:fl:lem:puiseux-algebraic-closure}{8.1}
\extlabel{II:fl:lem:composed-parameter-gluing}{8.2}
\extlabel{II:fl:lem:closed-return-puncture}{8.3}
\extlabel{II:rw:eq:ula-restriction}{8.1}
\extlabel{II:fl:lem:ula-stack-descent}{8.4}
\extlabel{II:fl:lem:relative-satake-kernels}{8.5}
\extlabel{II:fl:lem:hecke-legwise-ula}{8.6}
\extlabel{II:fl:prop:hecke-equivariant-extension}{8.7}
\extlabel{II:fl:thm:compact-automorphic-family}{8.8}
\extlabel{II:fl:sec:noncharacteristic}{9}
\extlabel{II:rw:setup:rank-one}{9.1}
\extlabel{II:fl:thm:noncharacteristic-hecke-comparison}{9.2}
\extlabel{II:fl:eq:total-hecke-input}{9.1}
\extlabel{II:rw:rem:transverse-naturality}{9.3}
\extlabel{II:rw:sec:detectors}{9.2}
\extlabel{II:fl:lem:fixed-maximal-detectors}{9.4}
\extlabel{II:fl:eq:central-detector}{9.2}
\extlabel{II:rw:sec:hecke-geometry}{9.3}
\extlabel{II:rw:def:hecke-chart}{9.5}
\extlabel{II:rw:lem:hecke-cotangent-projections}{9.6}
\extlabel{II:fl:eq:leg-derivative}{9.3}
\extlabel{II:fl:eq:root-hessian}{9.4}
\extlabel{II:rw:lem:hecke-chart-parameters}{9.7}
\extlabel{II:rw:sec:isolation}{9.4}
\extlabel{II:rw:eq:dF-at-base-point}{9.5}
\extlabel{II:rw:lem:isolated-hecke-contribution}{9.8}
\extlabel{II:rw:eq:fibre-cohomology-vanishes}{9.6}
\extlabel{II:rw:sec:stabilization}{9.5}
\extlabel{II:rw:lem:exact-hyperbolic-coordinates}{9.9}
\extlabel{II:fl:eq:exact-quadratic}{9.7}
\extlabel{II:fl:lem:quadric-detection}{9.10}
\extlabel{II:fl:cor:phase-universal-local-acyclicity}{9.11}
\extlabel{II:fl:sec:boundary-whittaker-geometry-section}{9.6}
\extlabel{II:fl:prop:regular-nilpotent-branch}{9.12}
\extlabel{II:fl:sec:graded-morse-chart}{9.7}
\extlabel{II:rw:lem:equivariant-chart-section}{9.13}
\extlabel{II:fl:lem:graded-morse-chart}{9.14}
\extlabel{II:fl:eq:homogeneous-morse-graph}{9.8}
\extlabel{II:rw:rem:grading-obstruction}{9.15}
\extlabel{II:rw:sec:generic-microstalk}{9.8}
\extlabel{II:fl:lem:vacuum-microstalk-comparison}{9.16}
\extlabel{II:fl:eq:generic-microstalk}{9.9}
\extlabel{II:rw:lem:microstalk-classical-reduction}{9.17}
\extlabel{II:rw:lem:positive-weight-contraction}{9.18}
\extlabel{II:rw:lem:weight-two-vanishing-cycles}{9.19}
\extlabel{II:rw:eq:kirillov-kernel}{9.10}
\extlabel{II:rw:lem:twisted-unipotent-chart}{9.20}
\extlabel{II:rw:lem:homogeneous-vanishing-cycles}{9.21}
\extlabel{II:rw:lem:poincare-kernel}{9.22}
\extlabel{II:rw:eq:kernel-comparison}{9.11}
\extlabel{II:fl:sec:conservation}{10}
\extlabel{II:rw:setup:scaling}{10.1}
\extlabel{II:rw:lem:simultaneous-ula-lattice}{10.2}
\extlabel{II:rw:lem:valuation-successive-cycles}{10.3}
\extlabel{II:fl:eq:sign-comparison-triangle}{10.1}
\extlabel{II:fl:thm:scaling-character-conservation}{10.4}
\extlabel{II:fl:lem:sign-square}{10.5}
\extlabel{II:fl:sec:trace-detector}{10.3}
\extlabel{II:rw:lem:inertia-hyperbolic-exchange}{10.6}
\extlabel{II:rw:eq:inertia-trace-factor}{10.2}
\extlabel{II:fl:thm:homogeneous-detector}{10.7}
\extlabel{II:fl:eq:braden-recollement}{10.3}
\extlabel{II:fl:eq:detector-finite-trace}{10.4}
\extlabel{II:fl:sec:morse-geometry}{10.4}
\extlabel{II:fl:prop:composite-trace-nonzero}{10.9}
\extlabel{II:fl:eq:puncture-special-microfunctor}{10.5}
\extlabel{II:fl:sec:arithmetic-trace}{11}
\extlabel{II:rw:setup:trace}{11.1}
\extlabel{II:rw:eq:theta-alpha}{11.1}
\extlabel{II:fl:thm:arithmetic-family-trace}{11.2}
\extlabel{II:fl:eq:trace-empty-map}{11.2}
\extlabel{II:rw:rem:trace-conventions}{11.3}
\extlabel{II:rw:def:coefficient-functions}{11.4}
\extlabel{II:fl:lem:twisted-representation-trace}{11.5}
\extlabel{II:fl:lem:regular-component-selector}{11.6}
\extlabel{II:fl:eq:component-twisted-character}{11.3}
\extlabel{II:fl:eq:family-excursion-selector}{11.4}
\extlabel{II:rw:def:correspondence-kernel}{11.8}
\extlabel{II:fl:eq:trace-relative-Hom}{11.5}
\extlabel{II:fl:eq:trace-six-functor}{11.6}
\extlabel{II:fl:lem:closed-relative-trace}{11.9}
\extlabel{II:fl:lem:closed-weil-transport}{11.10}
\extlabel{II:fl:eq:trace-Weil-edge-square}{11.7}
\extlabel{II:rw:eq:pairing-coefficient}{11.8}
\extlabel{II:rw:fig:two-orders}{2}
\extlabel{II:rw:rem:lafforgue-conditional}{11.11}
\extlabel{II:fl:lem:excursion-selector-contraction}{11.12}
\extlabel{II:fl:cor:arithmetic-family-eigenfunction}{11.13}
\extlabel{II:fl:sec:exceptional-assembly}{12}
\extlabel{II:fl:prop:passive-bundle-restriction}{12.1}
\extlabel{II:rw:eq:fixed-auxiliary-fibre}{12.1}
\extlabel{II:fl:thm:weyl-prime-realization}{12.2}
\extlabel{II:rw:prop:restricted-family}{12.3}
\extlabel{II:rw:rem:convention-robust}{12.4}
\extlabel{II:rw:app:computer}{A}
\extlabel{II:rw:sec:notation}{A}

\extlabel{III:rw:sec:III-introduction}{1}
\extlabel{III:fl:def:intro-parameter}{1.1}
\extlabel{III:fl:eq:main-full-label}{1.1}
\extlabel{III:rw:thm:III-main}{1.2}
\extlabel{III:rw:sec:earlier-work}{1.2}
\extlabel{III:rw:sec:descent-route}{2}
\extlabel{III:rw:sec:inputs}{3}
\extlabel{III:rw:in:llafforgue}{1}
\extlabel{III:rw:in:descent}{2}
\extlabel{III:rw:sec:from-I}{3.2}
\extlabel{III:fl:sec:parameters-parameters}{4}
\extlabel{III:fl:app:conventions}{4}
\extlabel{III:fl:def:central-period-lattice}{4.1}
\extlabel{III:fl:def:full-excursion-summand}{4.2}
\extlabel{III:fl:sec:classical-descent}{5}
\extlabel{III:fl:sec:parameters}{5}
\extlabel{III:fl:lem:prelim-form}{5.1}
\extlabel{III:fl:prop:prelim-block}{5.2}
\extlabel{III:fl:lem:prelim-pole}{5.4}
\extlabel{III:fl:lem:prelim-coeff}{5.5}
\extlabel{III:fl:prop:prelim-full-parameter}{5.6}
\extlabel{III:fl:sec:type-a}{5.4}
\extlabel{III:fl:lem:central-torus-lift}{5.7}
\extlabel{III:fl:thm:type-a-realization}{5.8}
\extlabel{III:fl:sec:odd-tools}{5.5}
\extlabel{III:fl:lem:odd-exchange}{5.9}
\extlabel{III:fl:lem:odd-averaging}{5.10}
\extlabel{III:fl:cor:jacquet-coset-decomposition}{5.10}
\extlabel{III:fl:sec:common-descent}{6}
\extlabel{III:fl:sec:gl-whittaker}{6.1}
\extlabel{III:fl:lem:gl-whittaker}{6.1}
\extlabel{III:fl:lem:gl-induced-whittaker}{6.2}
\extlabel{III:fl:lem:regularized-eisenstein-family}{6.3}
\extlabel{III:fl:lem:residual-image-square-integrable}{6.4}
\extlabel{III:fl:cor:residual-image-irreducible}{6.5}
\extlabel{III:fl:lem:residual-analytic}{6.6}
\extlabel{III:fl:sec:orthogonal-descent}{7}
\extlabel{III:fl:prop:uniform-b-jacquet}{7.1}
\extlabel{III:rw:eq:descent-roots}{7.1}
\extlabel{III:rw:eq:jacquet-criterion}{7.2}
\extlabel{III:rw:lem:jacquet-double-coset}{7.2}
\extlabel{III:rw:eq:blocks-increase}{7.3}
\extlabel{III:rw:lem:jacquet-intersection}{7.3}
\extlabel{III:rw:lem:jacquet-locus}{7.4}
\extlabel{III:rw:lem:jacquet-characters}{7.5}
\extlabel{III:rw:lem:jacquet-two-parabolics}{7.6}
\extlabel{III:rw:sec:smallest-case}{7.3}
\extlabel{III:fl:lem:uniform-row-separation}{7.8}
\extlabel{III:fl:lem:uniform-interleave}{7.9}
\extlabel{III:rw:fig:interleave}{1}
\extlabel{III:fl:prop:uniform-b-nonzero}{7.10}
\extlabel{III:rw:fig:siegel-exchange}{2}
\extlabel{III:rw:rem:odd-descent-computer}{7.11}
\extlabel{III:fl:sec:odd-symplectic}{8}
\extlabel{III:fl:sec:even-residual}{8.1}
\extlabel{III:fl:sec:even-jacobi}{8.2}
\extlabel{III:fl:lem:even-jacobi-nonzero}{8.1}
\extlabel{III:rw:lem:jacobi-embedding}{8.2}
\extlabel{III:rw:fig:even-groups}{3}
\extlabel{III:fl:eq:even-corrected-period}{8.1}
\extlabel{III:fl:lem:even-period-to-generic}{8.3}
\extlabel{III:rw:tab:even-descent-route}{1}
\extlabel{III:fl:lem:descent-vanishing-and-period}{8.4}
\extlabel{III:fl:prop:even-generic-nonzero}{8.5}
\extlabel{III:fl:sec:char2-d}{9}
\extlabel{III:fl:lem:cartier-character-formula}{9.1}
\extlabel{III:fl:eq:cartier-character}{9.1}
\extlabel{III:fl:lem:char2-cartier}{9.2}
\extlabel{III:fl:eq:cartier-frequency-translation}{9.2}
\extlabel{III:fl:lem:char2-row-iteration}{9.3}
\extlabel{III:fl:eq:char2-root-commutator}{9.3}
\extlabel{III:fl:prop:char2-direct-generic}{9.4}
\extlabel{III:rw:tab:char2-route}{2}
\extlabel{III:rw:fig:char2-cross}{4}
\extlabel{III:rw:eq:terminal-commutator}{9.4}
\extlabel{III:rw:eq:terminal-conjugation}{9.5}
\extlabel{III:fl:cor:char2-descent-split}{9.5}
\extlabel{III:rw:rem:two-frequencies}{9.6}
\extlabel{III:rw:sec:orthogonal-realization}{10}
\extlabel{III:fl:lem:orthogonal-descent-cuspidality}{10.1}
\extlabel{III:fl:thm:orthogonal-realization}{10.2}
\extlabel{III:fl:thm:odd-orthogonal-spin-realization}{10.3}
\extlabel{III:fl:cor:char2-odd-orthogonal-realization}{10.4}
\extlabel{III:fl:sec:odd-theta}{11}
\extlabel{III:fl:eq:quadratic-levi}{11.1}
\extlabel{III:fl:eq:quadratic-unipotent}{11.2}
\extlabel{III:fl:eq:quadratic-fourier}{11.3}
\extlabel{III:fl:lem:theta-jacquet-module}{11.1}
\extlabel{III:fl:eq:quadratic-whittaker-transform}{11.4}
\extlabel{III:rw:lem:whittaker-hecke}{11.2}
\extlabel{III:fl:eq:universal-whittaker-hecke}{11.5}
\extlabel{III:fl:eq:quadratic-interlacing}{11.6}
\extlabel{III:rw:prop:theta-spherical}{11.3}
\extlabel{III:fl:eq:quadratic-lattice-value}{11.7}
\extlabel{III:fl:prop:odd-theta-Whittaker}{11.5}
\extlabel{III:fl:eq:quadratic-global-unfolding}{11.8}
\extlabel{III:fl:cor:odd-theta-moment}{11.6}
\extlabel{III:fl:sec:classical-double-line}{12}
\extlabel{III:fl:lem:generic-double-line-obstruction}{12.1}
\extlabel{III:fl:lem:generic-cuspidal-support}{12.2}
\extlabel{III:fl:prop:classical-doubled-line-extraction}{12.4}
\extlabel{III:fl:thm:symplectic-realization}{12.5}
\extlabel{III:fl:sec:CLA-proof}{13}
\extlabel{III:fl:thm:classical-realization}{13.1}
\extlabel{III:rw:app:computer}{A}
\extlabel{III:rw:sec:notation}{A}

\maketitle
\begin{abstract}
Let \(G\) be a split connected reductive group over a global
function field \(F\). V.~Lafforgue decomposed the space of cusp
forms on \(G\) according to semisimple Langlands parameters. This is
the first of three
papers which prove a converse: every semisimple elliptic parameter
is the parameter of a cusp form on \(G\) over \(F\) itself, which
we call an automorphic realization of the parameter. This holds in
every positive characteristic for classical groups, in characteristic
greater than \(3\) for \(G_2\) and \(F_4\), greater than \(5\) for
\(E_6\), and greater than \(7\) for \(E_7\) and \(E_8\). A parameter
that is not elliptic is the parameter of an automorphic form which
is not cuspidal, under
the bound for the smallest Levi subgroup
through which the parameter factors. The form has the prescribed
eigenvalue for every excursion operator, and we determine for which
lattices in the centre it can be taken invariant.

The present paper contains the arithmetic part of the proof. It
defines excursion operators on functions that are not assumed
cuspidal, proves their compatibility with constant terms, shows that
a function on which they act through an elliptic parameter is a
cusp form, and passes from simply connected groups to isogenous
groups and from Levi subgroups to the group. This reduces the
theorems to the existence of a cusp form with a given elliptic
parameter on a simply connected simple group. That is proved in the
second paper by a geometric method, when the characteristic does
not divide the order of the Weyl group, and in the third paper for
classical groups, by descent from general linear groups.
\end{abstract}

{\small\noindent\textbf{2020 Mathematics Subject Classification.} 11R39, 11F70 (primary); 14D24, 22E55, 14G15 (secondary).

\par}

\tableofcontents
\bigskip

\section{Introduction}
\label{fl:sec:introduction}

Let \(F\) be the function field of a curve over a finite field and
let \(G\) be a split reductive group over \(F\). Vincent Lafforgue
decomposed the space of cusp forms on \(G\) according to semisimple
Langlands parameters
\(\Gamma_F\to\widehat G(\overline{\mathbb Q}_\ell)\). His theorem
attaches a parameter to each summand of the decomposition. It does
not say which parameters occur.

This paper and its two sequels \cite{HuII,HuIII} address the
converse. We show that every semisimple
elliptic parameter is the parameter of a cusp form on \(G\), for
classical groups in every positive characteristic and for the
exceptional groups once the characteristic avoids a short list of
primes. Three features of the result should be
stated at once. The cusp form lives over \(F\) itself: neither the
field nor its field of constants is extended. The parameter may be
ramified at finitely many places and may have disconnected, even
finite, monodromy. And the parameter is recovered in the strongest
available sense, through every excursion operator, so the form
determines \(\sigma\) up to conjugacy and not only the conjugacy
classes of its Frobenius elements.

\subsection{Elliptic parameters}

There are three theorems.
Theorem~\ref{fl:thm:semisimple-elliptic} concerns elliptic
parameters of semisimple groups, which are realized by cusp forms.
Theorem~\ref{fl:thm:main} concerns all semisimple parameters of
reductive groups. A parameter which is not elliptic is realized by
an automorphic form which is not cuspidal, and the definitions
which precede the
theorem describe the space in which this form lives.
Theorem~\ref{fl:thm:central-period-realization} says which lattices
in the centre are compatible with a given parameter. The first
theorem is stated in this subsection, and
Section~\ref{rw:sec:coverage} says how it is proved; a reader
interested only in the elliptic case can stop there.

Let \(X/\mathbb F_q\) be a smooth projective geometrically connected
curve, let \(F=\mathbb F_q(X)\), and put \(p=\operatorname{char}F\).
Fix a prime \(\ell\ne p\), put \(k=\overline{\mathbb Q}_\ell\), and
write \(\Gamma_F=\operatorname{Gal}(F^{\mathrm{sep}}/F)\). For a
split connected reductive group \(G/F\), the dual group
\(\widehat G\) is taken over \(k\).

\begin{definition}\label{fl:def:intro-parameter}
A \emph{parameter} is a continuous homomorphism
\(\sigma:\Gamma_F\to\widehat G(k)\) unramified at all but finitely
many places. It is \emph{semisimple} if the identity component of
the Zariski closure of its image is reductive. It is \emph{elliptic}
if
\[
 C_{\widehat G}(\operatorname{im}\sigma)/Z(\widehat G)
 \quad\text{is finite}.
\]
\end{definition}

The link between cusp forms and parameters is given by excursion
operators. An excursion datum consists of a finite set \(I\), a
function
\(f\in k[\widehat G\backslash\widehat G^I/\widehat G]\), invariant
under simultaneous left and right multiplication, and a tuple
\(\boldsymbol\gamma\in\Gamma_F^I\). Lafforgue's operator
\(S_{I,f,\boldsymbol\gamma}\) acts on cusp forms: it creates an
invariant vector in the cohomology of shtukas with legs indexed by
\(I\), transports it by \(\boldsymbol\gamma\), and contracts with an
invariant covector representing \(f\)
\cite[\S\S0.3--0.5]{VLa18}. These operators commute, and a cusp
form \(\varphi\) has parameter \(\sigma\) when
\begin{equation}\label{fl:eq:main-full-label}
 S^{\mathrm{fun}}_{I,f,\boldsymbol\gamma}\varphi
 =f\bigl((\sigma(\gamma_i))_{i\in I}\bigr)\varphi
 \qquad\text{for every excursion datum }(I,f,\boldsymbol\gamma).
\end{equation}
We write \(\nu_\sigma(I,f,\boldsymbol\gamma)\) for the scalar on the
right. A nonzero function \(\varphi\) which satisfies
\eqref{fl:eq:main-full-label} is called an \emph{automorphic
realization} of \(\sigma\), and we say that it \emph{realizes}
\(\sigma\). The superscript in \(S^{\mathrm{fun}}\) records that we need
these operators on functions that are not yet known to be cuspidal;
on cusp forms \(S^{\mathrm{fun}}\) is Lafforgue's operator, and the
extension is constructed in
Section~\ref{fl:sec:compact-foundations}.

The characteristic enters through the following bound. For a simple
root system put
\[
\begin{array}{c|cccccc}
\Phi&A_n,B_n,C_n,D_n&G_2&F_4&E_6&E_7&E_8\\ \hline
b(\Phi)&0&3&3&5&7&7.
\end{array}
\]
For a reductive group, \(b(G)\) is the maximum of \(b\) over the
simple factors of its derived group, and \(b(G)=0\) for a torus.

\begin{maintheorem}[Elliptic parameters]\label{fl:thm:semisimple-elliptic}
Suppose that \(G\) is split semisimple and \(p>b(G)\). Let
\(\sigma:\Gamma_F\to\widehat G(k)\) be a semisimple elliptic
parameter. Then there are an open compact subgroup
\(K\subset G(\mathbb A_F)\) and a nonzero cusp form
\(\varphi_\sigma\) on \(G(F)\backslash G(\mathbb A_F)/K\) satisfying
\eqref{fl:eq:main-full-label}.
\end{maintheorem}

In the language of Lafforgue's decomposition, the theorem says that
the excursion summand of the space of cusp forms with character
\(\nu_\sigma\) is nonzero at some finite level; a nonzero
finite-dimensional excursion summand always contains a joint
eigenvector, so the two formulations are equivalent. The theorem
covers every group in the isogeny class of a semisimple group, not only the
simply connected and adjoint ones.

In classical terms the theorem has the following consequence. We
write $\Frob_v$ for a geometric Frobenius element at a place $v$.

\begin{corollary}[Hecke eigenvalues]\label{rw:cor:intro-hecke}
In the situation of Theorem~\ref{fl:thm:semisimple-elliptic} there
are a finite set $S$ of places of $F$ and a cuspidal automorphic
representation $\pi$ of $G(\mathbb A_F)$ which is unramified
outside $S$ and whose Satake parameter at each place $v\notin S$ is
the conjugacy class of the semisimple part of $\sigma(\Frob_v)$.
\end{corollary}

The corollary is proved at the end of
Section~\ref{rw:sec:proof-semisimple}. It is weaker than the
theorem: for some groups the
conjugacy classes of the elements $\sigma(\Frob_v)$ do not
determine $\sigma$ up to conjugacy; the excursion operators do.

Two instances may help to fix ideas. If \(G\) is the split group of
type \(E_8\) and \(p>7\), every semisimple elliptic homomorphism
\(\Gamma_F\to E_8(k)\) is the parameter of a cusp form on \(G\).
If \(G=\mathrm{Sp}_{2n}\), the same holds for parameters into
\(\mathrm{SO}_{2n+1}(k)\) in every characteristic, including
\(p=2\). A parameter over \(\mathbb F_5(t)\) with image
\(S_3\subset\mathrm{PGL}_2(k)\) is followed through the first steps
of the geometric construction in
Sections~\xref{II}{fl:sec:low-rank-example}
and~\xref{II}{rw:sec:example-curve}.

\begin{remark}[The characteristic restriction]
\label{rw:rem:characteristic-restriction}
For the types \(G_2,F_4,E_6,E_7,E_8\), the condition \(p>b(G)\) is
the same as \(p\nmid|W_G|\). It is a hypothesis of our geometric
method, in which it supplies nondegenerate invariant forms on the
Lie algebra and its Levi subalgebras and keeps wild inertia inside
tori when the parameter is lifted to characteristic zero. We do not
expect it to reflect an obstruction to automorphy. For classical
groups a second method removes it. For elliptic parameters of the
exceptional types in the excluded characteristics, that is, for
\(G_2\) and \(F_4\) in characteristics two and three, for \(E_6\)
in characteristics two, three and five, and for \(E_7\) and \(E_8\)
in characteristics two, three, five and seven, the theorems make no
assertion in either direction.
\end{remark}

\subsection{The two existence theorems}
\label{rw:sec:coverage}

Theorem~\ref{fl:thm:semisimple-elliptic}, and with it
Theorems~\ref{fl:thm:main}
and~\ref{fl:thm:central-period-realization} below, are deduced in
this paper from two existence theorems for semisimple groups, which
are proved in the two sequels.

\begin{theorem}[Geometric construction
{\cite[Theorem~\xnum{II}{fl:thm:weyl-prime-realization}]{HuII}}]
\label{rw:thm:intro-geometric}
Let \(G\) be split, simply connected and semisimple, and suppose
that \(p\nmid|W_G|\). Then every semisimple elliptic parameter
\(\sigma:\Gamma_F\to\widehat G(k)\) is the parameter of a cusp form
on \(G\): the conclusion of
Theorem~\ref{fl:thm:semisimple-elliptic} holds.
\end{theorem}

\begin{theorem}[Classical groups
{\cite[Theorem~\xnum{III}{fl:thm:classical-realization}]{HuIII}}]
\label{rw:thm:intro-classical}
Let \(G\) be split semisimple with simple factors of types
\(A\), \(B\), \(C\), \(D\), in any positive characteristic. Then
the conclusion of Theorem~\ref{fl:thm:semisimple-elliptic} holds
for every semisimple elliptic parameter of \(G\).
\end{theorem}

\begin{center}
\begin{tabular}{p{0.27\textwidth}p{0.4\textwidth}p{0.22\textwidth}}
\toprule
type of the simple factors & construction & condition on $p$\\
\midrule
$A_n$, $B_n$, $C_n$, $D_n$ &
descent and theta correspondence \cite{HuIII} &
none\\
$G_2$, $F_4$, $E_6$, $E_7$, $E_8$ &
geometric \cite{HuII} &
$p\nmid|W_G|$\\
\bottomrule
\end{tabular}
\end{center}

The proof of Theorem~\ref{rw:thm:intro-geometric} starts from the
geometric Langlands correspondence in characteristic zero. It
provides a sheaf, and the function which the trace of Frobenius
attaches to a nonzero sheaf can vanish identically. The main point
is to arrange that the trace in question is a determinant
\(\det(1-\phi)\) with no zero factor, and that it stays nonzero
under specialization to the given field; an overview is given in
\cite[Section~\xnum{II}{fl:sec:strategy}]{HuII}. The construction
applies to every simply connected group with \(p\nmid|W_G|\), but
it is needed only for the five types in the second row of the
table. The proof of Theorem~\ref{rw:thm:intro-classical} starts
from L.~Lafforgue's theorem for general linear groups and uses
automorphic descent and theta correspondence; an overview is given
in \cite[Section~\xnum{III}{rw:sec:descent-route}]{HuIII}.

The two sequels are independent of each other. Each uses
Sections~\ref{fl:sec:arithmetic-purity}--\ref{fl:sec:arithmetic-central}
of the present paper, and neither uses
Theorems~\ref{fl:thm:semisimple-elliptic}--\ref{fl:thm:central-period-realization}
or
Sections~\ref{fl:sec:minimal-levi}--\ref{fl:sec:reductive-proof}.

\subsection{Parameters which are not elliptic}
\label{rw:sec:general-parameters}

A parameter that is not elliptic factors through a proper Levi
subgroup of \(\widehat G\), and an automorphic form with this
parameter should come from the corresponding Levi subgroup of \(G\)
by Eisenstein series. A minimal dual Levi \(\widehat M\) containing
\(\operatorname{im}\sigma\) exists, and \(\sigma\) is elliptic as a
parameter into \(\widehat M\)
(Proposition~\ref{fl:prop:reductive-centralizer}). The resulting
forms are sought in a space larger than the space of cusp forms,
which we now describe.

By an \emph{automorphic form} we mean a smooth function on
\(G(F)\backslash G(\mathbb A_F)\), invariant under an open compact
subgroup, whose orbit under the spherical Hecke algebra at one
unramified place is finite-dimensional; such a function is
automorphic in the usual sense
(Proposition~\ref{fl:prop:one-place-automorphicity}). Excursion
operators with
arbitrary Galois tuples are not known to act on all such functions.
They do act on those that are invariant under a lattice in the
centre and satisfy an integrality condition for the Hecke action;
integrality is what makes the action of the Weil group extend
continuously to the Galois group. The space
\(\mathcal A^{\mathrm{cont}}(G)\) consists of the
automorphic forms satisfying these two conditions, together with their
twists by characters of the constant field; it is defined in
Definition~\ref{fl:def:parameter-independent-spaces}, and
Theorem~\ref{fl:thm:function-space} gives the action of all
excursion operators on it.

\begin{maintheorem}[Reductive groups]\label{fl:thm:main}
Let \(G/F\) be split connected reductive and let
\(\sigma:\Gamma_F\to\widehat G(k)\) be a semisimple parameter.
Let \(\widehat M\) be a minimal dual Levi containing its image,
and let \(M\) be the corresponding split Levi subgroup of \(G\).
If \(p>b(M)\), there is a nonzero automorphic form
\(\varphi_\sigma\in\mathcal A^{\mathrm{cont}}(G)\) satisfying
\eqref{fl:eq:main-full-label}. If \(\sigma\) is elliptic,
\(\varphi_\sigma\) can be chosen cuspidal; if \(\sigma\) is not
elliptic, \(\varphi_\sigma\) can be chosen not cuspidal.
\end{maintheorem}

When \(\sigma\) is not elliptic, the form \(\varphi_\sigma\) is
not given as a value or a residue of an Eisenstein series induced
from the cuspidal form on \(M\). Its existence is deduced from the
compatibility of the excursion operators with constant terms, by
Nakayama's lemma applied to the functions with compact support
modulo the cuspidal ones (Section~\ref{fl:sec:eisenstein}). The
form obtained in this way is orthogonal to the cuspidal functions
with compact support, and this is why it is not cuspidal.

The twists by characters of the constant field cannot be omitted
from the definition of \(\mathcal A^{\mathrm{cont}}(G)\): when the
centre of \(G\) has positive dimension, the central character of a
continuous parameter need not have finite order.

The bound \(p>b(M)\) depends on the parameter and can be weaker
than \(p>b(G)\). Every proper Levi subgroup of \(E_6\), for example,
has only classical simple factors, so a nonelliptic
\(E_6\)-parameter is realized in every positive characteristic,
while our construction for elliptic \(E_6\)-parameters needs
\(p>5\). Proposition~\ref{fl:prop:levi-root-bound} gives the
comparison for all root systems.

\subsection{A prescribed quotient by the centre}

One often works on the quotient of
\(G(F)\backslash G(\mathbb A_F)\) by a lattice in the centre, and
it is natural to ask which lattices are compatible with a given
parameter. Let \(T_G=(Z_G^\circ)_{\mathrm{red}}\) and
\(C_{T_G}=T_G(F)\backslash T_G(\mathbb A_F)\). A \emph{central lattice} is a free subgroup \(\Xi\subset C_{T_G}\) on which
the adelic degree map
\(\deg:C_{T_G}\to X_*(T_G)\) is injective with image of finite
index. Dual to the inclusion \(T_G\to G\) there is a map
\(\alpha_G:\widehat G\to\widehat T_G\), and class field theory
attaches to \(\sigma\) the character
\[
 \omega_\sigma=\operatorname{CFT}_{T_G}(\alpha_G\sigma)
\]
of \(C_{T_G}\); our normalization sends a parameter \(\chi\) of
\(\mathbb G_m\) to \(t\mapsto\chi(\operatorname{Art}(t)^{-1})\),
with \(\operatorname{Art}\) the arithmetic Artin map
(Section~\ref{fl:sec:parameters-parameters}). Let
\(\mathcal A_\Xi(G)\subset\mathcal A^{\mathrm{cont}}(G)\) be the
subspace of \(\Xi\)-invariant functions satisfying the
integrality condition, without twists
(Definition~\ref{fl:def:parameter-independent-spaces}).

\begin{maintheorem}[Central lattices]
\label{fl:thm:central-period-realization}
Under the hypotheses of Theorem~\ref{fl:thm:main}, let
\(\Xi\subset C_{T_G}\) be a central lattice.
\begin{enumerate}
\item If \(\omega_\sigma|_\Xi=1\), the form \(\varphi_\sigma\) of
Theorem~\ref{fl:thm:main} can be chosen in \(\mathcal A_\Xi(G)\).
\item If \(\sigma\) is elliptic, the excursion summand with
character \(\nu_\sigma\) in the space of cusp forms on
\(G(F)\backslash G(\mathbb A_F)/\Xi\) is nonzero if and only if
\(\omega_\sigma|_\Xi=1\).
\end{enumerate}
\end{maintheorem}

Necessity in (2) is the statement that a cusp form with parameter
\(\sigma\) has central character \(\omega_\sigma\). Sufficiency
rests on the existence theorems. The three theorems are proved
together in Section~\ref{fl:sec:reductive-proof}.

\subsection{Relation to earlier work}
\label{rw:sec:earlier-work}

\emph{General linear groups and excursion operators.}
Laurent Lafforgue proved the correspondence for irreducible
\(\mathrm{GL}_n\)-parameters with finite-order determinant
\cite[Introduction, Theorem \textup{(i)}$_n$--\textup{(ii)}$_n$]{LLa02}.
For a split reductive group, Vincent Lafforgue constructed the
decomposition of cusp forms by parameters \cite[Theorem~0.1]{VLa18}.
That theorem identifies the parameters of the summands that occur;
that the summand of a prescribed parameter is nonzero is a separate
assertion, and it is the subject of this paper. For a split
semisimple group and a parameter which is everywhere unramified
and has Zariski dense image, \cite[Theorem~1.1]{BHKT2019} gives,
after a finite Galois extension of the function field, a cuspidal
representation whose unramified components have the Satake
parameters prescribed by the parameter. Our
conclusion keeps the field fixed.

\emph{Geometric Langlands.}
The geometric input is the restricted geometric Langlands
equivalence of Gaitsgory and Raskin over an algebraically closed
field of characteristic zero \cite[Theorem~1.3.9(ii)]{GR2025},
together with its Whittaker functional. In positive characteristic
their theorem gives an equivalence on a union of connected
components of the spectral side, and whether this union is
everything is their Conjecture~1.3.10. The subsequent preprint
\cite[Theorem~1.4]{OpenAIRestricted2026}, by OpenAI, states that it
is, over \(\overline{\mathbb F}_q\) under the four Lie-theoretic
assumptions of the restricted theory, and over an arbitrary
algebraically closed field when in addition \(p\) is very good and
\(p\nmid|W_G|\); its Corollary~8.2 gives the arithmetic formula for
unramified parameters. We do not use that theorem. Our result
concerns arithmetic parameters over \(F\) that are ramified at
finitely many places and may have finite or disconnected monodromy,
and it produces functions, not sheaves.

Our method does, however, owe several ideas to the three Langlands
preprints
\cite{OpenAIRestricted2026,OpenAIConstructible2026,OpenAIFrobenius2026}
in OpenAI's public \emph{math} repository. Testing a Hecke
eigensheaf against a hypersurface transverse to the nilpotent cone,
letting modification points collide, and working with framed
bundles all appear there and are starting points for
\cite{HuII}. The statements of those preprints have
different hypotheses from ours: the tame eigensheaf theorem
\cite[Theorem~1.1]{OpenAIConstructible2026} assumes geometrically
dense monodromy and one tame regular-unipotent puncture, and the
Frobenius theorem \cite[Theorem~1.1]{OpenAIFrobenius2026} treats
\(\mathrm{SL}_n\) with \(p>n\) and allows a finite extension of
constants. None of them is used as an input.

The steps of the geometric argument which are new, and the further
works on which it draws, are described in
\cite[Section~\xnum{II}{rw:sec:earlier-work}]{HuII}.

\emph{Descent and theta correspondence.}
The second construction starts from automorphy for general linear
groups and uses automorphic descent \cite{GRS1999,GRS2011}, the
theta correspondence \cite{Rallis1984}, and the theory of
automorphic $L$-functions over function fields
\cite{Lomeli2009,Lomeli19}.
The work here is to prove nonvanishing over \(F\), to carry out the
necessary coordinate calculations in small characteristic, in
particular in characteristic two, and to identify the parameter
itself and not only its unramified Hecke eigenvalues.

\emph{What is not proved.}
The theorems assert that the excursion summand of \(\sigma\) is
nonzero at some finite level; the form \(\varphi_\sigma\) is a
nonzero element of it, and it is not unique. We do not determine
multiplicities, the structure of
packets, or compatibility with the local correspondence at the
ramified places.

\subsection{Organization}

Section~\ref{rw:sec:inputs} lists the results we import, and
Section~\ref{fl:sec:parameters-parameters} fixes conventions. The
next seven sections contain the arithmetic used by both
constructions: purity of elliptic parameters
(Section~\ref{fl:sec:arithmetic-purity}); excursion operators on
spaces of functions that are not assumed cuspidal
(Sections~\ref{fl:sec:compact-foundations}
and~\ref{rw:sec:function-spaces-section}); constant terms
(Section~\ref{fl:sec:constant-term}); criteria for cuspidality
(Section~\ref{fl:sec:arithmetic-cuspidality}); irreducible
constituents (Section~\ref{fl:sec:unitary-extraction}); and transfer
between the groups of an isogeny class
(Section~\ref{fl:sec:arithmetic-central}).
Sections~\ref{fl:sec:minimal-levi} and~\ref{fl:sec:eisenstein}
treat Levi subgroups and Eisenstein series, and
Section~\ref{fl:sec:reductive-proof} proves
Theorems~\ref{fl:thm:semisimple-elliptic}--\ref{fl:thm:central-period-realization}
from Theorems~\ref{rw:thm:intro-geometric}
and~\ref{rw:thm:intro-classical}.
Appendix~\ref{rw:app:partial-frobenius} contains the proof of a
lemma on partial Frobenius maps which is used in
Section~\ref{fl:sec:constant-term}. A list of notation is at the
end of the paper.

The elliptic case is shorter than the general one.
Theorem~\ref{fl:thm:semisimple-elliptic} uses from
Section~\ref{fl:sec:constant-term} only the elementary
Lemma~\ref{rw:lem:ct-spherical}, and the elliptic case of
Theorem~\ref{fl:thm:main} uses in addition
Proposition~\ref{fl:prop:reductive-centralizer}.
Theorem~\ref{fl:thm:normalized-ct},
Appendix~\ref{rw:app:partial-frobenius} and
Section~\ref{fl:sec:eisenstein} are needed only for parameters which
are not elliptic.

A reader interested mainly in one of the two constructions needs
only a few statements of this paper. For the geometric
construction it is enough to know the definition of the
operators $S_e^{\mathrm{fun}}$
(Definition~\ref{fl:def:function-excursion-action}) and the
statements of Theorem~\ref{fl:thm:arithmetic-strong-purity}
(elliptic parameters are pure) and of
Proposition~\ref{fl:prop:cuspidal-excursion-character} (a function
whose pairing with functions of compact support has the excursion
eigenvalues of an elliptic parameter is a cusp form with that
parameter). For the construction by descent one needs in addition
the statements of
Lemma~\ref{fl:lem:unitary-admissible-semisimplicity} and of
Theorem~\ref{fl:thm:arithmetic-central-bridge}. Each sequel lists
what it uses from this paper.

\section{Results used from the literature}
\label{rw:sec:inputs}

The proofs rest on a small number of deep theorems. We collect
here, in the form in which they are used, those which enter the
present paper, so that the reader can see what is imported and
where. Precise references to the individual statements are repeated
at each point of use. The results used only in the two
constructions are listed in the sequels.

\begin{extinput}[General linear groups]\label{rw:in:llafforgue}
Let \(\varrho\) be a continuous irreducible \(n\)-dimensional
\(\overline{\mathbb Q}_\ell\)-representation of \(\Gamma_F\),
unramified at almost all places, whose determinant has finite order.
\begin{enumerate}
\item There is a cuspidal automorphic representation \(\pi\) of
\(\mathrm{GL}_n(\mathbb A_F)\) whose Satake parameters at the
unramified places are the eigenvalues of geometric Frobenius
elements in \(\varrho\)
\cite[Introduction, Theorem \textup{(i)}$_n$--\textup{(ii)}$_n$]{LLa02}.
\item The Frobenius eigenvalues of \(\varrho\) at the unramified
places are algebraic numbers all of whose complex absolute values
are one \cite[Theorem~VII.6]{LLa02}.
\item The representation \(\pi\) is tempered at every place
\cite[Theorem~VI.10(i)]{LLa02}.
\end{enumerate}
\end{extinput}

In part (1) the Hecke operators act by right translation, as in
Section~\ref{fl:sec:parameters-parameters}. The statement does not
depend on the conventions of \cite{LLa02} for Hecke operators and
for Frobenius elements: a change of either convention replaces
$\varrho$ by its dual and $\pi$ by its contragredient, and the
theorem applies to all irreducible representations.

Part (2) is the source of the purity theorem of
Section~\ref{fl:sec:arithmetic-purity}. Parts (1) and (3) are not
used in this paper; they are the starting point of \cite{HuIII}.

\begin{extinput}[Excursion operators on cusp forms]\label{rw:in:vlafforgue}
For a split reductive group \(G\) and a level \(N\), the excursion
operators \(S_{I,f,\boldsymbol\gamma}\) form a commutative algebra
of endomorphisms of the space of cusp forms of level \(N\) on the
quotient by a central lattice. They commute with the Hecke algebra,
and at an unramified place \(v\) the operator attached to a
representation \(V\) of \(\widehat G\) and a Frobenius element at
\(v\) is the Hecke operator corresponding to \(V\) under the Satake
isomorphism. Every character of this algebra has the form
\(\nu_\sigma\) for a semisimple parameter \(\sigma\), unique up to
conjugacy
\cite[Theorem~0.1, Definition--Proposition~11.3 and Proposition~11.7]{VLa18}.
\end{extinput}

\begin{extinput}[Shtukas beyond the cuspidal part]\label{rw:in:xue}
We use the following results of Xue on the cohomology of stacks of
shtukas with compact support, without passage to the cuspidal part.
\begin{enumerate}
\item With integral coefficients, and after dividing by a central
lattice, the cohomology at the generic point of the space of legs
is a finitely generated module over the spherical Hecke algebra at
any one unramified place \cite[Theorem~5.0.4]{XueIntegral2023}.
\item The specialization map of the sheaf, from its stalk at the
geometric generic point of the diagonal to its stalk at the
geometric generic point of the space of legs, is an isomorphism,
and the action of partial
Frobenius maps and the fundamental group factors through
\(W_F^I\)
\cite[Propositions~8.1.2 and~8.2.6]{XueIntegral2023}; after
\(\ell\) is inverted, the action is unramified outside the level
\cite[Proposition~5.0.4]{XueSmoothCoh2020}.
\item Excursion operators act on functions with compact support and
satisfy the same relations as on cusp forms
\cite[\S3.4]{XueHecke2020}.
\item The constant-term map along a parabolic subgroup \(P=MU\)
is realized by a morphism from the cohomology of shtukas for \(G\)
to that for \(M\), compatible with partial Frobenius maps and with
creation and annihilation
\cite[Theorem~3.2.6 and Proposition~3.5.3]{XueCusp2020},
\cite[Proposition~4.1.3]{XueHecke2020}.
\end{enumerate}
\end{extinput}

\begin{extinput}[Automorphic forms over function fields]
\label{rw:in:function-field-forms}
\begin{enumerate}
\item Cusp forms of fixed level on a group over a function field
have compact support modulo the centre
\cite[Chapter~I, \S5.3 and Proposition~5.3]{Morris1982}.
\item Eisenstein series over function fields continue
meromorphically, with the constant-term formulas of
\cite[(6.2), (6.4), (6.17)]{G2BernsteinLapid24}. In the same
work automorphic forms are characterized by finite systems of
difference equations satisfied by the cuspidal projections of
their constant terms
\cite[\S9.1]{G2BernsteinLapid24}.
\end{enumerate}
\end{extinput}

\section{Conventions}
\label{fl:sec:parameters-parameters}
\label{fl:app:conventions}

We fix the normalizations of Frobenius, of trace functions, of the
Satake equivalence and of class field theory used in the whole
paper, and define the excursion summand attached to a parameter. The spaces of functions
on which excursion operators act are constructed in
Sections~\ref{fl:sec:compact-foundations}
and~\ref{rw:sec:function-spaces-section}.

\subsection{Frobenius and trace functions}

Let $\deg_F:\Gamma_F\to\widehat{\mathbb Z}$ be the homomorphism
given by the action on the constant field, normalized so that an
arithmetic Frobenius element has degree $1$. The Weil group $W_F$
is the inverse image of $\mathbb Z$; it is dense in $\Gamma_F$. A
geometric Frobenius element at a place $v$ of degree $d_v$ has
degree $-d_v$. We write $\operatorname{Fr}_q$ for the Frobenius
endomorphism of a scheme over $\mathbb F_q$, and $\Frob_q$ for the
action of geometric Frobenius on cohomology.

For a bounded complex $\mathcal K$ with a Weil structure and a
rational point $x$, the trace function is
\[
 t_{\mathcal K}(x)=\sum_i(-1)^i
       \operatorname{Tr}(\Frob_q;H^i(\mathcal K_x)),
\]
and we write $\operatorname{Str}$ for an alternating trace of this
kind. A shift by one changes the sign of the trace function.
Tate twists and shifts are always kept when trace functions are
compared. We fix one square root $q^{1/2}\in k$, once and for all.
When $q$ is the square of an integer we take the positive root;
then in all cases there is an isomorphism of $k$ with $\mathbb C$
which maps $q^{1/2}$ to the positive square root of $q$.

\subsection{The Satake equivalence}
\label{rw:sec:satake-convention}

The Satake sheaves, for $G$ and for all its Levi subgroups, are
those of \cite[Th\'eor\`eme~1.17]{VLa18}, normalized to be pure of
weight zero by the square root of $q$ just fixed. The commutativity
constraint is the modified one \cite[Remarque~1.19]{VLa18}. The
sheaf of the irreducible representation of $\widehat G$ of highest
weight $\omega$ is the intersection complex of the space of
modifications $\phi:\mathcal G\to\mathcal G'$ at a point $x$ in
which the position of the source relative to the target is bounded
by $\omega$: for every dominant weight $\lambda$ of $G$, with Weyl
module $V_\lambda$,
\begin{equation}\label{rw:eq:source-bound}
 \phi(\mathcal G_{V_\lambda})\subset
   \mathcal G'_{V_\lambda}(\langle\lambda,\omega\rangle x)
\end{equation}
\cite[D\'efinition~1.2]{VLa18}. For a line bundle and $\omega=r$
the target is the source twisted by $\mathcal O(-rx)$. For
$\mathrm{GL}_r$ and the standard representation the source
contains the target with a quotient of length one, and for
$I=\{1,2\}$ and $\mathrm{Std}\boxtimes\mathrm{Std}^*$ one obtains
Drinfeld's left shtukas, with the zero at the first leg
\cite[Remarque~2.2\,b)]{VLa18}.

Some of the results we use are stated in terms of the loop group,
and we record the translation. Trivialize the target on the formal
disc at $x$, with a uniformizer $t$. A modification is then given
by its source, a point $gG(\mathcal O)$ of the affine Grassmannian;
for $\mathrm{GL}_r$ it is the lattice $g\mathcal O^r$. By
\eqref{rw:eq:source-bound} the modifications bounded by $\omega$
form the closure of the orbit of $t^{-\omega}$. Let
$\mathsf{Sat}^{\rm lp}_G$ be the Satake equivalence in which the
representation of highest weight $\lambda$ corresponds to the
closure of the orbit of $t^\lambda$, as in \cite{MV2007} and
\cite[\S5.3]{Zhu2017}. Fix a maximal torus of $\widehat G$ and an
automorphism $\epsilon_G$ of $\widehat G$ which is $s\mapsto s^{-1}$
on this torus. Then, as tensor functors,
\begin{equation}\label{rw:eq:satake-loop}
 \mathsf{Sat}_G(V)\simeq\mathsf{Sat}^{\rm lp}_G(V\circ\epsilon_G).
\end{equation}
Indeed, two tensor equivalences from the representations of
$\widehat G$ to the same category differ by a tensor autoequivalence
of the category of representations, which, $k$ being algebraically
closed, is composition with an automorphism of $\widehat G$,
determined up to inner automorphisms. Here it sends the
representation of highest weight $\omega$ to that of highest weight
$-w_0\omega$, because $t^{-\omega}$ and $t^{-w_0\omega}$ lie in the
same orbit. So does $\epsilon_G$; and an automorphism which
preserves the isomorphism class of every irreducible representation
is inner, as one sees on the based root datum.

The automorphism $\epsilon_G$ preserves every Levi subgroup
$\widehat M$ which contains the torus, and with
$\epsilon_M=\epsilon_G|_{\widehat M}$ the formula
\eqref{rw:eq:satake-loop} holds for $M$. Restriction of
representations from $\widehat G$ to $\widehat M$ commutes with
composition with $\epsilon_G$ and $\epsilon_M$. Hence the
restriction of Satake sheaves from $G$ to $M$
\cite[Remark~5.3.16]{Zhu2017} corresponds to restriction of
representations in our normalization too, and the summand on which
the centre of $\widehat M$ acts by the weight $\mu$ lies on the
component of $t^{-\mu}$ of the affine Grassmannian of $M$: it
consists of modifications of $M$-bundles which change the degree
from $\nu$ to $\nu-\mu$.

The normalization is determined by the Hecke operators, in the
following sense.

\begin{lemma}[Change of the Satake normalization]
\label{rw:lem:satake-label}
Let $\delta$ be an automorphism of $\widehat G$. If the Satake
sheaf of every representation $V$ of $\widehat G^I$ is replaced by
that of $V\circ\delta^I$, the excursion operator
$S_{I,f,\boldsymbol\gamma}$ of
Proposition~\ref{fl:prop:canonical-compact} is replaced by
$S_{I,f\circ\delta^I,\boldsymbol\gamma}$. If the operators so
obtained also have property~\textup{(3)} of that proposition, the
compatibility with the Hecke operators at the unramified places,
then $\delta$ is inner, and the excursion operators are unchanged.
\end{lemma}
\begin{proof}
The operator $S_{I,f,\boldsymbol\gamma}$ is constructed from a
representation $V$ of $\widehat G^I$, an invariant vector $x$ and an
invariant linear form $\xi$ with $f(g)=\xi(gx)$. For $V\circ\delta^I$,
with the same $x$ and $\xi$, the function is $f\circ\delta^I$. This
is the first assertion.

Let $v$ be a place and $V$ an irreducible representation of
$\widehat G$, and let $h_V$ be the spherical function at $v$ which
corresponds to $V$ under the Satake isomorphism. By property~(3)
for the two families of operators, the Hecke operators of $h_V$ and
of $h_{V\circ\delta}$ coincide on $C_{N,E}$, for every level $N$
which does not contain $v$. The spherical Hecke algebra at $v$
acts faithfully on the union of these spaces. To see this let $h\ne0$ be
a spherical function and choose $r\in G(F_v)$ with $h(r^{-1})\ne0$.
The set of $\gamma\in G(F)$ which lie in
$r\operatorname{supp}(h)\prod_wG(\mathcal O_w)$ is finite, being the
intersection of a discrete set and a compact set. For each
$\gamma\ne1$ in it there is a level $N$, prime to $v$, with
$\gamma\notin r\operatorname{supp}(h)K_N$; take $N$ which works for
all of them, and let $c$ be the characteristic function of the
class of $1$ in $Y_N$. The value at $r$ of the Hecke operator of
$h$ applied to $c$ is
\[
 \int_{G(F_v)}h(x)c(rx)\,dx=\int_{r^{-1}G(\mathcal O_v)}h(x)\,dx
   =h(r^{-1})\ne0 .
\]
Hence $h_V=h_{V\circ\delta}$, and by the Satake isomorphism
$V\circ\delta$ is isomorphic to $V$. An automorphism with this
property for every $V$ is inner, and then $f\circ\delta^I=f$ for
every function $f$ which is invariant under the diagonal
conjugation.
\end{proof}

By \eqref{rw:eq:satake-loop} and the lemma, the excursion operators
constructed with $\mathsf{Sat}^{\rm lp}_G$ are those of the
parameters $\epsilon_G^{-1}\circ\sigma$: a function with parameter
$\sigma$ in the sense of this paper has parameter
$\epsilon_G^{-1}\circ\sigma$ in that normalization. The automorphism
$\epsilon_G$ differs from the Chevalley involution $\vartheta_G$ of
Section~\ref{rw:sec:chevalley-involution} by an inner automorphism,
so this parameter is conjugate to $\vartheta_G\circ\sigma$.

\subsection{The centre and class field theory}

Let $T_G=(Z_G^\circ)_{\mathrm{red}}$ and
\[
 C_{T_G}=T_G(F)\backslash T_G(\mathbb A_F),\qquad
 \deg(t)(\chi)=\sum_v d_v\,v(\chi(t_v))
\]
for a character $\chi$ of $T_G$. This defines a homomorphism
$\deg:C_{T_G}\to X_*(T_G)$. The degree of the bundle attached to
$t$ is $-\deg(t)$.

\begin{definition}\label{fl:def:central-period-lattice}
A \emph{central lattice} is a free subgroup
$\Xi\subset C_{T_G}$ on which $\deg$ is injective and whose image
under $\deg$ has finite index in $X_*(T_G)$. A function on
$G(F)\backslash G(\mathbb A_F)$ is \emph{invariant under $\Xi$}
if it is invariant under translation by the elements of $\Xi$.
\end{definition}

The quotient of $C_{T_G}$ by a central lattice and an open
compact subgroup is finite.

Class field theory is normalized by the arithmetic Artin map,
$\operatorname{Art}_v(\varpi_v)=\Frob_v^{\mathrm{arith}}$, and a
character $\chi$ of $\Gamma_F$ corresponds to the character
\[
 \operatorname{CFT}_{\Gm}(\chi)(t)
       =\chi(\operatorname{Art}(t)^{-1})
\]
of the idele class group; for a split torus one takes the product
over a basis of characters. Right translation by $a$ is denoted
$T_a$, $(T_ah)(g)=h(ga)$. With these conventions the excursion
operator of a character $\lambda$ of $\widehat T_G$ and a
geometric Frobenius element at $v$ is $T_{\lambda(\varpi_v)}$
\cite[Proposition~6.2]{VLa18}, and a parameter of the form
$c^{\deg_F}$ corresponds to the character $t\mapsto c^{-\deg(t)}$.
Let $\alpha_G:\widehat G\to\widehat T_G$ be the homomorphism dual
to the inclusion $T_G\to G$. The \emph{central character} of a
parameter $\sigma$ is
\[
 \omega_\sigma=\operatorname{CFT}_{T_G}(\alpha_G\sigma),
\]
a character of $C_{T_G}$. This is the character which occurs in
Theorem~\ref{fl:thm:central-period-realization}.

\subsection{Excursion summands}

\begin{definition}\label{fl:def:full-excursion-summand}
Let $V$ be a finite-dimensional vector space on which the
excursion operators $S_e$ act, for all finite sets $I$, all
functions $f$ and all tuples in $\Gamma_F^I$; they generate a
commutative algebra $\mathcal B$ of endomorphisms. Let
$\mathfrak m_\sigma\subset\mathcal B$ be the ideal generated by
the operators $S_e-\nu_\sigma(e)$. The \emph{excursion summand}
of $\sigma$ in $V$ is the generalized eigenspace
\[
 V_{\nu_\sigma}=\bigcup_{n\ge1}
     \{v\in V:\mathfrak m_\sigma^nv=0\}.
\]
For a space which is a union of subspaces $V$ of this kind, the
excursion summand is the union of the $V_{\nu_\sigma}$.
\end{definition}

The definition involves the excursion operators for all tuples
in the Galois group; the Hecke operators at the unramified places
are among them. A nonzero excursion summand in a space of
finite dimension contains a joint eigenvector of the excursion
operators, with eigenvalues $\nu_\sigma(e)$: the commuting
operators $S_e-\nu_\sigma(e)$ are nilpotent on it. So the
existence of a nonzero summand and the existence of an
eigenfunction are equivalent.

\subsection{The Chevalley involution}
\label{rw:sec:chevalley-involution}

Let $\vartheta_G$ be the Chevalley involution of $\widehat G$ which
preserves the pinning. On the maximal torus of the pinning it is
$t\mapsto w_0(t^{-1})$, where $w_0$ is the longest element of the
Weyl group \cite[Definition~3.1.1]{Li19}. We put
\[
 \sigma^\dagger=\vartheta_G\circ\sigma .
\]
The parameter $\sigma^\dagger$ appears because the pairing
between functions with compact support and arbitrary functions
is bilinear: transposition of an excursion operator replaces
$\sigma$ by $\sigma^\dagger$, see
\eqref{fl:eq:chevalley-functional}. The letter $\sigma$ always
denotes the parameter of the main theorems.

\section{Purity of elliptic parameters}
\label{fl:sec:common-arithmetic}
\label{fl:sec:arithmetic-purity}

The geometric construction needs to know that the eigenvalues of
Frobenius under the parameter, in every representation of the dual
group, are algebraic numbers of absolute value one. The main
theorems assume nothing of the kind. This section shows that for
an elliptic parameter with values in a semisimple group the
property is automatic
(Theorem~\ref{fl:thm:arithmetic-strong-purity}). By the theorem of
L.~Lafforgue, an irreducible representation of $\Gamma_F$ has
this property as soon as its determinant has finite order. A
determinant of infinite order would be an algebraic character with
infinite image of the Zariski closure of the image of the
parameter, and such characters are excluded because the centre of
the monodromy group is finite. The property is needed
after every finite extension of $F$, and after such an extension
the closure of the image becomes smaller. The proof therefore
passes through the identity components of the closures, which do
not change.

Throughout this section $k=\overline{\mathbb Q}_\ell$, with
$\ell\ne p$. All closures of subgroups are Zariski closures. We use
the degree map $\deg_F:\Gamma_F\to\widehat{\mathbb Z}$, for which
the arithmetic Frobenius of the field of constants has degree one;
its kernel is denoted $\Gamma_F^{\mathrm{geom}}$.

\subsection{Three lemmas}

\begin{lemma}[A coefficient field for a compact group]
\label{fl:lem:arithmetic-finite-coefficients}
A compact subgroup $\mathscr K\subset\mathrm{GL}_n(k)$ is contained in
$\mathrm{GL}_n(E)$ for some finite extension $E/\mathbb Q_\ell$.
It preserves an $\mathcal O_E$-lattice in $E^n$.
\end{lemma}

\begin{proof}
The field $k$ is the union of countably many finite extensions
$E_j$ of $\mathbb Q_\ell$, so $\mathscr K$ is the union of the
countably many closed subgroups
$\mathscr K\cap\mathrm{GL}_n(E_j)$. A compact group is a Baire
space, so one of these subgroups has nonempty interior and is
therefore open, hence of finite index. Adjoining to $E_j$ the
entries of representatives of the finitely many cosets gives $E$
(see also \cite[Theorem~1]{ConradCompactSubgroups}). For the second
assertion, the $\mathcal O_E$-module spanned by the translates of
a lattice under the compact group $\mathscr K$ is bounded, so it is
a lattice, and it is stable under $\mathscr K$.
\end{proof}

\begin{lemma}[Torus characters on geometric Galois]
\label{fl:lem:torus-geometric-image}
Let $\chi$ be a continuous homomorphism from $\Gamma_F$ to the
points of a torus over $k$, unramified at almost all places. Then
$\chi(\Gamma_F^{\mathrm{geom}})$ is finite.
\end{lemma}

\begin{proof}
In coordinates on the torus, $\chi$ is a finite family of
characters, and it suffices to treat one character
$\chi:\Gamma_F\to k^\times$. By
Lemma~\ref{fl:lem:arithmetic-finite-coefficients} its values lie
in $\mathcal O_E^\times$ for a finite extension $E$ of
$\mathbb Q_\ell$. By class field theory $\chi$ is a character of
the idele class group. At a place $v$ where it is ramified, the
group of principal units of $F_v$ is a pro-$p$ group, while
$\mathcal O_E^\times$ has an open subgroup which is pro-$\ell$; so
the image of the principal units is finite, and $\chi$ is trivial
on the units congruent to one modulo a power of the maximal ideal.
Hence $\chi$ is trivial on an open subgroup of the idele class
group.

The group of idele classes of degree zero is compact
\cite[Chapter~II, \S16]{CasselsFrohlich}, so its image under
$\chi$ is finite. The reciprocity map identifies the image of
$\Gamma_F^{\mathrm{geom}}$ in the abelianization of $\Gamma_F$
with the group of idele classes of degree zero
\cite[\S1.2]{Zywina2013}. So $\chi(\Gamma_F^{\mathrm{geom}})$ is
finite.
\end{proof}

\begin{lemma}[Finite centre and algebraic characters]
\label{fl:lem:finite-centralizer-algebra}
Let $H$ be an algebraic group over a field of characteristic zero
whose identity component is reductive. If the centre of $H$ is
finite, every algebraic character of $H$ has finite image.
\end{lemma}

\begin{proof}
Let $S=Z(H^\circ)^\circ$, a torus, on which the finite group
$H/H^\circ$ acts by conjugation. The fixed points of this action
form the group $S\cap Z(H)$, which is finite. So the lattice of
characters of $S$ invariant under $H/H^\circ$ is zero: its rank is
the dimension of the fixed points. The restriction to $S$ of a
character $\chi$ of $H$ is invariant, hence trivial. Since
$H^\circ$ is generated by $S$ and by its derived group, on which
every character is trivial, $\chi$ is trivial on $H^\circ$ and
factors through the finite group $H/H^\circ$.
\end{proof}

\subsection{Monodromy groups}

For a parameter $\sigma$ with values in a group $H$, the
\emph{arithmetic monodromy group} $H_{\mathrm{ar}}$ is the closure
of $\sigma(\Gamma_F)$, and the \emph{geometric monodromy group}
$H_{\mathrm{geom}}$ is the closure of
$\sigma(\Gamma_F^{\mathrm{geom}})$. The second is a normal subgroup
of the first.

\begin{lemma}[Arithmetic monodromy]
\label{fl:lem:arithmetic-monodromy-quotient}
Suppose that $H$ is semisimple and that
$\sigma:\Gamma_F\to H(k)$ is continuous, finitely ramified,
semisimple and elliptic. Then $H_{\mathrm{ar}}/H_{\mathrm{geom}}$
is a finite cyclic group.
\end{lemma}

\begin{proof}
Let $A=H_{\mathrm{ar}}/H_{\mathrm{geom}}$. The image of an element
of degree one generates a dense subgroup of $A$, because
$\Gamma_F/\Gamma_F^{\mathrm{geom}}=\widehat{\mathbb Z}$. So $A$ is
commutative, and it suffices to prove that it is finite; a finite
group with a dense cyclic subgroup is cyclic.

The identity component of $H_{\mathrm{ar}}$ is reductive because
$\sigma$ is semisimple, and the centre of $H_{\mathrm{ar}}$ is
contained in the centralizer of $\sigma$, which is finite because
$\sigma$ is elliptic and $H$ is semisimple. By
Lemma~\ref{fl:lem:finite-centralizer-algebra} every character of
$H_{\mathrm{ar}}$ has finite image. If $A$ were infinite, its
identity component would be a torus of positive dimension, since
$A$ is commutative with reductive identity component. A nontrivial
character of that torus has a power which extends to a character
of $A$, and this would be a character of $H_{\mathrm{ar}}$ with
infinite image.
\end{proof}

\begin{proposition}[Determinants after base extension]
\label{fl:prop:arithmetic-finite-determinants}
Under the hypotheses of
Lemma~\ref{fl:lem:arithmetic-monodromy-quotient}, let $F'/F$ be a
finite extension and $r:H\to\mathrm{GL}(V)$ an algebraic
representation. Every irreducible constituent of
$r\sigma|_{\Gamma_{F'}}$ has a determinant of finite order.
\end{proposition}

\begin{proof}
A purely inseparable extension does not change the Galois group,
so we may assume $F'/F$ separable. Then $\Gamma_{F'}$ has finite
index in $\Gamma_F$, and
$\Gamma_{F'}^{\mathrm{geom}}=\Gamma_{F'}\cap\Gamma_F^{\mathrm{geom}}$
has finite index in $\Gamma_F^{\mathrm{geom}}$. Let
$H'_{\mathrm{ar}}$ and $H'_{\mathrm{geom}}$ be the monodromy groups
of the restriction of $\sigma$ to $\Gamma_{F'}$.

The closure of a subgroup of finite index has the same identity
component as the closure of the group: finitely many translates of
the smaller closure cover the larger one. Together with
Lemma~\ref{fl:lem:arithmetic-monodromy-quotient} this gives
\[
 (H'_{\mathrm{ar}})^\circ=H_{\mathrm{ar}}^\circ
   =H_{\mathrm{geom}}^\circ=(H'_{\mathrm{geom}})^\circ,
\]
so that $H'_{\mathrm{ar}}/H'_{\mathrm{geom}}$ is finite.

Now let $\chi$ be an algebraic character of $H'_{\mathrm{ar}}$.
The character $\chi\circ\sigma$ of $\Gamma_{F'}$ is continuous and
finitely ramified, so by Lemma~\ref{fl:lem:torus-geometric-image},
applied to $F'$, it has finite image on
$\Gamma_{F'}^{\mathrm{geom}}$. By density $\chi(H'_{\mathrm{geom}})$
is finite, and since $H'_{\mathrm{geom}}$ has finite index in
$H'_{\mathrm{ar}}$, so is $\chi(H'_{\mathrm{ar}})$. The
representation $r$ of the reductive group $H'_{\mathrm{ar}}$ is
semisimple, its irreducible constituents are those of
$r\sigma|_{\Gamma_{F'}}$, and the determinant of each is a
character $\chi$ as above.
\end{proof}

\begin{remark}\label{rw:rem:centre-after-extension}
The proof shows that $H_{\mathrm{ar}}^\circ$ is semisimple. Indeed,
take $F'$ so large that $H'_{\mathrm{ar}}$ is connected, that is,
equal to $H_{\mathrm{ar}}^\circ$. Every character of this
connected group has finite image, hence is trivial, and a
connected reductive group without nontrivial characters is
semisimple. Consequently the centre of $H'_{\mathrm{ar}}$ is finite
for every finite extension $F'$: it centralizes the semisimple
group $H_{\mathrm{ar}}^\circ$, whose centralizer in
$H_{\mathrm{ar}}$ is finite. For a general algebraic group with
finite centre this can fail after passing to a subgroup of finite
index: the group generated by a torus and the inversion has finite
centre, and its identity component is the torus. Such a group is
excluded here by class field theory, through
Lemma~\ref{fl:lem:torus-geometric-image}.
\end{remark}

\subsection{Purity}

\begin{definition}[Strong purity]
\label{fl:def:strong-purity}
A parameter with values in a semisimple group is \emph{strongly
pure of weight zero} if, for every finite extension $F'$ of $F$ and
every algebraic representation of the group, the eigenvalues of the
geometric Frobenius elements of $\Gamma_{F'}$ at the unramified
places are algebraic numbers all of whose complex absolute values
are one.
\end{definition}

\begin{theorem}[Purity from ellipticity]
\label{fl:thm:arithmetic-strong-purity}
Every continuous, finitely ramified, semisimple, elliptic parameter
with values in a semisimple group over $k$ is strongly pure of
weight zero.
\end{theorem}

\begin{proof}
Let $F'/F$ be a finite extension and $r$ an algebraic
representation. By
Lemma~\ref{fl:lem:arithmetic-finite-coefficients} the
representation $r\sigma|_{\Gamma_{F'}}$ and its irreducible
constituents are defined over a finite extension of
$\mathbb Q_\ell$. By
Proposition~\ref{fl:prop:arithmetic-finite-determinants} each
constituent has a determinant of finite order. So
Input~\ref{rw:in:llafforgue}(2)
\cite[Theorem~VII.6(i)--(ii), p.~198]{LLa02} applies to each
constituent, on the open subset of the curve where it is
unramified: its eigenvalues of Frobenius are algebraic numbers of
absolute value one. The eigenvalues of $r\sigma|_{\Gamma_{F'}}$
are those of its constituents.
\end{proof}

\begin{remark}
Ellipticity cannot be omitted. The parameter
$\gamma\mapsto\operatorname{diag}(q^{\deg_F(\gamma)},q^{-\deg_F(\gamma)})$
with values in $\mathrm{SL}_2(k)$ is well defined and continuous,
because $q$ is an $\ell$-adic unit; it is unramified and
semisimple, and its eigenvalues of Frobenius do not have absolute
value one. Its centralizer contains the diagonal torus.
\end{remark}

\subsection{Separating the central character}
\label{fl:sec:common-central-normalization}

For a reductive group, the image of the parameter in the dual of
the connected central torus need not be pure. Its restriction to
$\Gamma_F^{\mathrm{geom}}$ has finite image, by
Lemma~\ref{fl:lem:torus-geometric-image}. We remove a character of
the Galois group of the field of constants, after which the whole
image in the dual of the central torus is finite.

For a split connected reductive group $G$ put
$T_G=(Z_G^\circ)_{\mathrm{red}}$ and $Q_G=G/G_{\mathrm{der}}$. The
restriction $r_G:T_G\to Q_G$ of the quotient map is an isogeny. On
the dual side there are an exact sequence and a homomorphism
\begin{equation}\label{fl:eq:two-central-maps}
\begin{gathered}
 1\longrightarrow\widehat Q_G\xrightarrow{\ j_G\ }\widehat G
   \xrightarrow{\beta_G}\widehat{G_{\mathrm{der}}}\longrightarrow1,
 \qquad \widehat Q_G=Z(\widehat G)^\circ,\\
 \alpha_G:\widehat G\longrightarrow\widehat T_G,
 \qquad \alpha_Gj_G=\widehat r_G ,
\end{gathered}
\end{equation}
so the restriction of $\alpha_G$ to the connected centre of
$\widehat G$ is an isogeny. Recall from
Section~\ref{fl:sec:parameters-parameters} the central character
$\omega_\sigma$ of a parameter, and that with the normalization
fixed there the character attached to $c^{\deg_F}$ is
$t\mapsto c^{-\deg(t)}$.

\begin{definition}[Twists by the field of constants]
\label{fl:def:constant-field-central-homomorphism}
A point $c$ of a torus over $k$ is a \emph{unit point} if the
values of all characters at $c$ are $\ell$-adic units. For a unit
point $c$ of $Z(\widehat G)^\circ$ we denote by $c^{\deg_F}$ the
continuous homomorphism $\Gamma_F\to Z(\widehat G)^\circ(k)$
obtained by extending $n\mapsto c^n$ from $\mathbb Z$ to
$\widehat{\mathbb Z}$ and composing with $\deg_F$.
\end{definition}

The extension exists and is unique: in coordinates, $c$ is a tuple
of units of a finite extension $E$ of $\mathbb Q_\ell$, and the
group $\mathcal O_E^\times$ is profinite, so $n\mapsto c^n$ extends
uniquely to a continuous homomorphism on $\widehat{\mathbb Z}$.
The homomorphism $c^{\deg_F}$ is trivial on
$\Gamma_F^{\mathrm{geom}}$, in particular on every inertia group.

\begin{lemma}[Central normalization]
\label{fl:lem:finite-coefficients}
Every continuous, finitely ramified homomorphism
$\sigma:\Gamma_F\to\widehat G(k)$ can be written as
\[
 \sigma=\psi\,\sigma^{\mathrm{fin}},\qquad
 \psi=c^{\deg_F},
\]
with $c$ a unit point of $Z(\widehat G)^\circ$ and
$\alpha_G\sigma^{\mathrm{fin}}$ of finite image. The parameters
$\sigma$ and $\sigma^{\mathrm{fin}}$ have the same image under
$\beta_G$ and the same restriction to every inertia group, and one
is semisimple, or elliptic, if and only if the other is. If
$\alpha_G\sigma$ has finite image one can take $\psi=1$.
\end{lemma}

\begin{proof}
Choose $\gamma_0\in\Gamma_F$ of degree one. By
Lemma~\ref{fl:lem:torus-geometric-image} the homomorphism
$\alpha_G\sigma$ is finite on $\Gamma_F^{\mathrm{geom}}$. Lift the
point $\alpha_G\sigma(\gamma_0)$ of $\widehat T_G$ to a point $c$
of $Z(\widehat G)^\circ$ through the isogeny $\alpha_G$. The point
$\alpha_G\sigma(\gamma_0)$ is a unit point, because the image of
$\alpha_G\sigma$ is compact, and then so is $c$: the valuations of
the character values of a point and of its image under an isogeny
determine each other. Put $\psi=c^{\deg_F}$ and
$\sigma^{\mathrm{fin}}=\psi^{-1}\sigma$. The homomorphism
$\alpha_G\sigma^{\mathrm{fin}}$ is trivial at $\gamma_0$ and finite
on $\Gamma_F^{\mathrm{geom}}$. Since the powers of $\gamma_0$ are
dense in $\Gamma_F/\Gamma_F^{\mathrm{geom}}$, its image is finite.

The twist $\psi$ has values in the kernel of $\beta_G$ and is
trivial on inertia, which gives the second assertion. Multiplying
by a central element does not change centralizers, so ellipticity
is preserved. For semisimplicity, let $M$ be the closure of the
image of $(\sigma,\psi)$ in
$\widehat G\times Z(\widehat G)^\circ$. The unipotent radical of
$M^\circ$ has trivial image in both factors, because the closures
of the images of $\sigma$ and of $\psi$ have reductive
identity components; so it is trivial. The closure of the image
of $\sigma^{\mathrm{fin}}$ is the image of $M$ under
$(g,z)\mapsto z^{-1}g$, and its identity component is reductive.
The same argument with $\psi^{-1}$ gives the converse.
\end{proof}

\section{Excursion operators on functions with compact support}
\label{fl:sec:compact-foundations}
\label{fl:sec:canonical-compact}

The constructions of \cite{HuII} and
\cite{HuIII} produce functions on
$G(F)\backslash G(\mathbb A_F)$, not automorphic representations,
and at the moment they are produced these functions are not known
to be cuspidal. Lafforgue's excursion operators are defined on cusp
forms. To say that a function has parameter $\sigma$, and to prove
afterwards that it is cuspidal, we need excursion operators on a
larger space. This section and the next one construct them.

The starting point is Xue's extension of the theory of shtukas from
the cuspidal part to cohomology with compact support
(Input~\ref{rw:in:xue}). It gives excursion operators on functions
with compact support, for tuples of elements of the Weil group. Two
things are missing for our purposes, and each occupies one
section.
\begin{itemize}
\item Xue's results are stated after dividing by a lattice $\Xi$ in
the centre. Our functions live on $G(F)\backslash G(\mathbb A_F)$
itself, where the connected components are indexed by all degrees.
In this section we remove the lattice
(Proposition~\ref{fl:prop:canonical-compact}), prove that the
operators are transposed by the natural pairing
(Proposition~\ref{fl:prop:compact-excursion-transpose}), and use
the transpose to let them act on arbitrary functions of finite
level (Definition~\ref{fl:def:function-excursion-action}).
\item The parameter $\sigma$ is a representation of the Galois
group, and its excursion character involves all Galois tuples. The
passage from Weil tuples to Galois tuples needs integral structures
and is the subject of Section~\ref{rw:sec:function-spaces-section}.
\end{itemize}
In this section and the two following ones the space on which the
operators act, and the tuples for which they are defined, change
several times. The table records where one is at each point.
\begin{center}
\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.12\textwidth}p{0.31\textwidth}@{}}
\toprule
space & tuples in & statement\\
\midrule
functions with compact support of level $N$ & $W_F^I$ &
Proposition~\ref{fl:prop:canonical-compact}\\
all functions of level $N$, by transposition & $W_F^I$ &
Definition~\ref{fl:def:function-excursion-action}\\
finite Hecke quotients of the functions with compact support &
$\Gamma_F^I$ & Theorem~\ref{fl:thm:finite-integral-excursion}\\
$\mathcal A^{\mathrm{cont}}(G)$, made of duals of such quotients &
$\Gamma_F^I$ & Theorem~\ref{fl:thm:function-space}\\
constant terms of all functions of finite level & $W_F^I$ &
Theorem~\ref{fl:thm:normalized-ct}\\
constant terms of elements of duals of finite quotients &
$\Gamma_F^I$ & Corollary~\ref{fl:cor:finite-model-ct}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Notation}

Fix a split connected reductive group $G/F$. For a finite subscheme
$N\subset X$, the \emph{level}, write
\[
 K_N=\ker\bigl(G(\textstyle\prod_v\mathcal O_v)\to G(\mathcal O_N)\bigr),
 \qquad Y_N=G(F)\backslash G(\mathbb A)/K_N.
\]
Let $E/\mathbb Q_\ell$ be a finite extension containing the chosen
square root $q^{1/2}$, with ring of integers $\mathcal O=\mathcal O_E$.
The modules of functions with finite support on $Y_N$ are denoted
\[
 C_{N,\mathcal O}=\mathcal O^{(Y_N)},\qquad C_{N,E}=E^{(Y_N)};
\]
we call their elements \emph{functions with compact support}. For a
place $u\notin N$, let $\mathscr H_{G,u,\mathcal O}$ be the
spherical Hecke algebra with coefficients in $\mathcal O$, in which
$G(\mathcal O_u)$ has volume one. The normalized Satake isomorphism
identifies it with the representation ring of the split dual group
over $\mathcal O$; the same square root $q^{1/2}$ is used for every
Levi subgroup.

For a function $c$ with compact support and an arbitrary function
$h$ on $Y_N$, put
\[
 [c,h]_N=\sum_{y\in Y_N}w_N(y)c(y)h(y),
 \qquad
 w_N([g])=\frac{\operatorname{vol}(K_N)}
 {|G(F)\cap gK_Ng^{-1}|}.
\]
The sum is finite. We omit the subscript when the level is fixed,
and use the same notation on the quotient of $Y_N$ by a central
lattice, with the corresponding weights. Over $E$ or over
$k$ this pairing identifies the space of all functions with the
algebraic dual of the space of functions with compact support.

A \emph{central lattice} is a subgroup $\Xi\subset C_{T_G}$ as in
Definition~\ref{fl:def:central-period-lattice}, and the
\emph{$\Xi$-coinvariants} of a module of functions, or of a
cohomology group, are its coinvariants under translation by $\Xi$;
geometrically, they are the corresponding object for the quotient
of the stack of shtukas by $\Xi$.

Let $I$ be a finite set, $V$ a representation of $\widehat G^I$
and $V_{\mathcal O}$ a stable $\mathcal O$-lattice in $V$. The
cohomology of shtukas with legs indexed by $I$ is
\[
 \mathcal H^j_{N,I,V_{\mathcal O}}
 =\bigoplus_{\delta\in\Lambda_G}\varinjlim_\mu
 R^j(p_{I,\mu,\delta})_!\mathcal F_{I,V_{\mathcal O}},
 \qquad
 H^j_{N,I,V_{\mathcal O}}
 =(\mathcal H^j_{N,I,V_{\mathcal O}})_{\bar\eta_I}.
\]
Here the degree of the first bundle of a shtuka is an element of
$\Lambda_G=X_*(G/G_{\mathrm{der}})$; $p_{I,\mu,\delta}$ is the map to
$(X-N)^I$
from the part of the stack of shtukas of level $N$ where that
degree is $\delta$ and the Harder--Narasimhan polygon is bounded by
$\mu$, the sheaf $\mathcal F_{I,V_{\mathcal O}}$ is the Satake
sheaf in the normalization relative to $X^I$ of
\cite[\S1.1.9]{XueIntegral2023}, and $\bar\eta_I$ is a geometric
generic point of $X^I$.

With coefficients in $\mathcal O$ the level $N$ is assumed to be
nonempty. The reason is the following property of the automorphism
groups $A_y=G(F)\cap gK_Ng^{-1}$ of the points $y=[g]$ of $Y_N$.

\begin{lemma}[Automorphism groups at nonempty level]
\label{rw:rem:nonempty-level}
If $N\ne\varnothing$, every group $A_y$ is a finite $p$-group.
\end{lemma}
\begin{proof}
The group $A_y$ is discrete and compact, hence finite. Let
$a\in A_y$, regarded as an automorphism of a bundle with a
trivialization over $N$, and take a faithful representation of $G$
of dimension $n$. The coefficients of the characteristic polynomial
of $a$ on the associated vector bundle are regular functions on the
proper, geometrically connected curve $X$, hence constants. At a
point of $N$ the automorphism is the identity, so the polynomial is
$(T-1)^n$. By the Cayley--Hamilton theorem $(a-1)^n=0$, and
$a^{p^k}=1$ as soon as $p^k\ge n$.
\end{proof}

So $|A_y|$ is a unit of $\mathcal O$, and the cohomology with
compact supports of the classifying groupoid of $A_y$ with
coefficients in $\mathcal O$ is $\mathcal O$ in degree zero and
zero in the other degrees; if $|A_y|$ were not a unit, the torsion
in the cohomology or the homology of $A_y$ could enter. It follows
that for $I=\varnothing$, $V=\mathbf 1$ and $j=0$ the module above
is $C_{N,\mathcal O}$: the constant section on the component of $y$
corresponds to the characteristic function of $y$, and the factor
$|A_y|^{-1}$ is put in the pairing by integration, through the
weights $w_N$.

Functions of empty level are included in this setting. They are
the functions of level $N$ invariant under the finite group
$G(\mathcal O_N)$, which commutes with the Hecke algebra at a place
outside $N$ and with the excursion operators. Since a submodule of
a finitely generated module over a noetherian algebra is finitely
generated, the finiteness statements below pass to these invariants
with coefficients in $\mathcal O$. The projection onto the
invariants by averaging divides by $|G(\mathcal O_N)|$; we use it
only with coefficients in $E$.

\subsection{Removing a central lattice}

Xue fixes a discrete lattice in the centre
\cite[Convention~0.0.6]{XueIntegral2023}, and his finiteness
theorem \cite[Theorem~5.0.4]{XueIntegral2023} concerns the quotient
of the stack of shtukas by that lattice. We need the same statement
for the direct sum over all degrees. The passage rests on two
facts: translation by a central element identifies the components
of different degrees, and such translations are invertible elements
of a spherical Hecke algebra.

\begin{lemma}[Central translations]
\label{fl:lem:central-hecke-units}
At a fixed principal level, every translation by $T_G(\mathbb A)$
is a product of invertible central elements of spherical Hecke
algebras at places outside the level. Translation by
$\lambda(\varpi_v)$ corresponds under the Satake isomorphism to the
character $\alpha_G^*\lambda$ of $\widehat G$. The same holds for
the action on the modules $H^j_{N,I,V_{\mathcal O}}$ and on their
coinvariants under central lattices.
\end{lemma}

\begin{proof}
Let $t\in T_G(\mathbb A)$. By weak approximation in the split torus
$T_G$ there is $t_0\in T_G(F)$ such that $t_0^{-1}t$ lies in $K_N$
at the places of $N$. Translation by a rational central element is
the identity on functions on $G(F)\backslash G(\mathbb A)$, and on
shtukas it is an isomorphism of all the data (bundles, level
structures, modifications and Frobenius); so we may replace $t$ by
$t_0^{-1}t$. Translation by an element of
$T_G(\prod_v\mathcal O_v)\cap K_N$ is trivial at level $N$. What
remains is a finite product of elements $\lambda(\varpi_v)$ with
$v\notin N$ and $\lambda$ a cocharacter of $T_G$.

Translation by $\lambda(\varpi_v)$ is the Hecke operator of the
double coset of $\lambda(\varpi_v)$, which is a single coset
because the element is central. The corresponding Schubert variety
is a point and the modulus character is trivial on it, so under
the normalized Satake isomorphism the operator corresponds to the
one-dimensional representation $\alpha_G^*\lambda$ of $\widehat G$.
It is invertible, its inverse being the operator of $-\lambda$. On
stacks of shtukas the Hecke correspondence of this double coset is
the graph of the translation. The operator is the pullback along
the translation by $\lambda(\varpi_v)$, so it moves the supports
in the direction opposite to that in which the translation moves
points. This gives the assertion for the modules
$H^j_{N,I,V_{\mathcal O}}$ and for their coinvariants.
\end{proof}

\begin{lemma}[An exact degree in a central quotient]
\label{fl:lem:central-degree-stacks}
Put $\Lambda_G=X_*(Q_G)$, where $Q_G=G/G_{\mathrm{der}}$,
and grade the shtuka stack by the degree $\delta\in\Lambda_G$
of its first bundle. Fix a place $u\notin N$. The central ideles
$\lambda(\varpi_u)$, for $\lambda\in X_*(T_G)$, generate a
central lattice $\Xi_u$. Their degree shifts form
\[
 \Lambda_u=-\deg(u)(r_G)_*X_*(T_G)\subset\Lambda_G,
 \qquad r_G:T_G\longrightarrow Q_G.
\]
For every adjoint Harder--Narasimhan bound $\mu$ and every
$\delta$, the quotient map induces an equivalence
\begin{equation}\label{fl:eq:exact-degree-central-quotient}
 \operatorname{Cht}^{\le\mu}_{G,N,I,V,\delta}
 \ \xrightarrow{\ \sim\ }
 \bigl(\operatorname{Cht}^{\le\mu}_{G,N,I,V}/\Xi_u\bigr)_{
                                           \delta\bmod\Lambda_u}.
\end{equation}
The equivalence is over the leg base, preserves the Satake
coefficient, and is compatible with increasing $\mu$.
It also holds with $m\Xi_u$ and $m\Lambda_u$ for every $m\ge1$.
\end{lemma}

\begin{proof}
Since $r_G$ is an isogeny, $\lambda\mapsto-\deg(u)(r_G)_*\lambda$
is injective and $\Lambda_u$ has finite index in $\Lambda_G$.
Twisting a $G$-bundle by the $T_G$-bundle attached to
$\lambda(\varpi_u)$ changes its degree in $\Lambda_G$ by
$-\deg(u)(r_G)_*\lambda$ and does not change the associated bundle
for the adjoint group, so it preserves the bound $\mu$. Applying
the same twist to all the bundles of a shtuka is compatible with
the modifications, the level structure and the Frobenius
isomorphism. Thus $\Xi_u$ acts on the stack of shtukas, and
$\lambda(\varpi_u)$ maps the part of degree $\delta$ isomorphically
onto the part of degree $\delta-\deg(u)(r_G)_*\lambda$.

Consider the union of the parts whose degree lies in
$\delta+\Lambda_u$. By the injectivity just noted, each of them is
the translate of the part of degree $\delta$ by exactly one element
of $\Xi_u$. So every object of the quotient of this union by
$\Xi_u$ is isomorphic to an object of degree $\delta$, and a
morphism in the quotient between two objects of degree $\delta$
involves the translation by an element of $\Xi_u$ which does not
change the degree, that is, by the identity. Hence the functor
\eqref{fl:eq:exact-degree-central-quotient} is essentially
surjective and fully faithful; in particular it preserves
automorphism groups. The part of degree $\delta$ may
have several connected components, indexed by a subset of
$\pi_1(G)$; all of them are kept on both sides.

The Satake sheaf is defined in terms of the relative positions of
the bundles of a shtuka at the legs, which are not changed by a
simultaneous central twist; so it corresponds to itself under the
equivalence. Everything commutes with restriction to open subsets
of $X^I$ and with enlarging $\mu$, and the argument applies without
change to the subgroup $m\Xi_u$.
\end{proof}

On cohomology this equivalence takes the following algebraic form.
The lemma has two uses: part (2) transfers finite generation from the
coinvariants to the whole module, and part (3) allows identities
between operators to be checked on coinvariants.

\begin{lemma}[Graded modules and central translations]
\label{fl:lem:graded-central-period}
Let $\mathscr R$ be an algebra graded by a free abelian group
$\Gamma$, and let $\mathcal V=\bigoplus_{\delta\in\Gamma}
\mathcal V_\delta$ be a graded $\mathscr R$-module. Suppose a
finite-index sublattice $\Lambda\subset\Gamma$ acts by central
homogeneous units $z_\lambda\in\mathscr R_\lambda$, with
$z_{\lambda+\lambda'}=z_\lambda z_{\lambda'}$.
Write $\mathcal V_{\Lambda}=\mathcal V/
\sum_{\lambda\in\Lambda}(z_\lambda-1)\mathcal V$.
Then the following statements hold.
\begin{enumerate}
\item The map $\mathcal V_\delta\to
(\mathcal V_{\Lambda})_{\bar\delta}$ is an isomorphism.
\item If $\mathcal V_{\Lambda}$ is finite over $\mathscr R$,
then $\mathcal V$ is finite over $\mathscr R$.
\item A vector of $\mathcal V$ that maps to zero in
$\mathcal V_{m\Lambda}$ for every $m\ge1$ is zero.
Consequently compatible homomorphisms or operator identities
can be tested on all these modules of coinvariants.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The quotient $\mathcal V_\Lambda$ is graded by $\Gamma/\Lambda$,
and its part of degree $\bar\delta$ is a quotient of
$\bigoplus_{\lambda\in\Lambda}\mathcal V_{\delta+\lambda}$. On this
sum define
\begin{equation}\label{fl:eq:degree-recentering}
 (v_{\delta+\lambda})_{\lambda\in\Lambda}
       \longmapsto\sum_{\lambda\in\Lambda}z_{-\lambda}
                                      v_{\delta+\lambda}
 \in\mathcal V_\delta .
\end{equation}
The sum is finite. The map vanishes on the elements
$(z_\lambda-1)v$, so it factors through
$(\mathcal V_\Lambda)_{\bar\delta}$, and it is inverse to the map
of the statement in both directions.

(2) Choose finitely many generators of $\mathcal V_\Lambda$,
homogeneous for the grading by $\Gamma/\Lambda$, and lift them to
homogeneous elements $v_1,\ldots,v_s$ of $\mathcal V$, of degrees
$\delta_j$. Let $v\in\mathcal V_\delta$, and write its image as
$\sum_ja_j\bar v_j$ with $a_j\in\mathscr R$. Decomposing the $a_j$
into homogeneous components $a_{j,\eta}$ and keeping only the
terms of degree $\bar\delta$, we may assume
$\eta+\delta_j-\delta\in\Lambda$ for all terms. The element
\[
 \sum_{j,\eta}z_{\delta-\eta-\delta_j}a_{j,\eta}v_j
\]
of $\mathcal V$ then has degree exactly $\delta$ and the same
image as $v$ in $\mathcal V_\Lambda$, so it equals $v$ by (1). Thus
$v_1,\dots,v_s$ generate $\mathcal V$.

(3) A vector has components in finitely many degrees. For $m$
large these degrees are distinct modulo $m\Lambda$, and by (1),
applied to $m\Lambda$, each component maps injectively to
$\mathcal V_{m\Lambda}$. So a vector whose image in every
$\mathcal V_{m\Lambda}$ is zero is zero. For the last statement
apply this to the value of the difference of two operators on a
given vector.
\end{proof}

\begin{proposition}[Finiteness over one spherical Hecke algebra]
\label{fl:prop:classical-one-place-finiteness}
For every place $u\notin N$, every finite set $I$, every
representation $V$ with lattice $V_{\mathcal O}$ and every $j$, the
module $H^j_{N,I,V_{\mathcal O}}$ is finitely generated over
$\mathscr H_{G,u,\mathcal O}$. So are its coinvariants under
any central lattice. In particular $C_{N,\mathcal O}$ is
finitely generated over $\mathscr H_{G,u,\mathcal O}$.
\end{proposition}

\begin{proof}
For the $\Xi_u$-coinvariants the finite
generation is \cite[Theorem~5.0.4]{XueIntegral2023}; for
$I=\varnothing$ the module is the space of functions with compact
support, as in Example~2.3.13 of that paper. To pass to the whole
module we apply Lemma~\ref{fl:lem:graded-central-period}. The
algebra $\mathscr H_{G,u,\mathcal O}$ is graded by $\Lambda_G$,
according to the change of the degree of a bundle, and
$H^j_{N,I,V_{\mathcal O}}$ is a graded module over it. By
Lemma~\ref{fl:lem:central-hecke-units} the translations by the
elements of $\Xi_u$ are central homogeneous units of the algebra,
and by Lemma~\ref{fl:lem:central-degree-stacks} the cohomology of
the quotient by $\Xi_u$ is the module of coinvariants. So part (2)
of Lemma~\ref{fl:lem:graded-central-period} gives the finite
generation of $H^j_{N,I,V_{\mathcal O}}$.

For another central lattice $\Xi$, the same identification shows
that the cohomology of the quotient by $\Xi$ is the module of
$\Xi$-coinvariants of $H^j_{N,I,V_{\mathcal O}}$, a quotient of a
finitely generated module. All of this is done with coefficients in $\mathcal O$.
\end{proof}

\begin{remark}\label{fl:rem:deep-periods}
An identity between operators cannot always be checked on the
coinvariants under one lattice. For example, $z_\lambda-1$ becomes zero after quotienting by
$\Lambda$ although it is nonzero before the quotient. Exact-degree
maps can be compared on the coinvariants under one lattice; an identity involving several
degree shifts is compared at all $m\Xi_u$ and then uses
Lemma~\ref{fl:lem:graded-central-period}(3). This distinction will
be used for the excursion identities.
\end{remark}

\subsection{The Weil action and its transpose}

Recall that $W_F=\deg_F^{-1}(\mathbb Z)$ is dense in $\Gamma_F$ and
contains every inertia group. In this section an excursion datum
has its tuple in $W_F^I$. Its function is an invariant regular
function
$f\in E[\widehat G\backslash\widehat G^I/\widehat G]$.
It can be expressed as $f((g_i))=\xi((g_i)x)$, with $x$ and
$\xi$ invariant under the diagonal group in a representation and
its dual.  The corresponding operator creates $x$, transports it
along $(\gamma_i)\in W_F^I$, and contracts with $\xi$.

\begin{definition}[Excursion data]
\label{fl:def:weil-excursion-datum}
Write $e=(I,f,\boldsymbol\gamma)$ for such a datum, and let
$\vartheta_G$ be the pinned Chevalley involution of $\widehat G$.
Define
\begin{equation}\label{fl:eq:star-label}
 e^\star=(I,f^\dagger,\boldsymbol\gamma^{-1}),
 \qquad
 f^\dagger((g_i))=f((\vartheta_G(g_i^{-1}))).
\end{equation}
\end{definition}

\begin{lemma}[Specialization and the Weil action for all degrees]
\label{fl:lem:unperiodized-specialization}
The specialization map from the cohomology at the geometric generic
point of the diagonal to $H^j_{N,I,V_{\mathcal O}}$ is an
isomorphism, and it commutes with central translations. The action
of partial Frobenius maps and of the fundamental group on
$H^j_{N,I,V_{\mathcal O}}$ factors through $W_F^I$.
\end{lemma}

\begin{proof}
Let $H_\Delta$ and $H_\eta$ be the cohomology at the geometric
generic point of the diagonal and at $\bar\eta_I$. The
specialization map $H_\Delta\to H_\eta$ preserves the degree
$\delta$ and commutes with central translations. For each $\delta$
it fits into the square
\[
\begin{tikzcd}[column sep=large]
 H_{\Delta,\delta}\arrow[r,"\mathrm{sp}^*"]
   \arrow[d,"\sim"'] & H_{\eta,\delta}\arrow[d,"\sim"]\\
 (H_\Delta/\Xi_u)_{\bar\delta}
   \arrow[r,"\mathrm{sp}^*"']&(H_\eta/\Xi_u)_{\bar\delta},
\end{tikzcd}
\]
in which $H/\Xi_u$ is the cohomology of the quotient by $\Xi_u$,
or equivalently the module of coinvariants, and the vertical maps
are the isomorphisms of Lemma~\ref{fl:lem:central-degree-stacks}.
The lower map is an isomorphism by
\cite[Proposition~8.1.2]{XueIntegral2023}, so the upper one is.
Taking the sum over $\delta$ gives the first assertion.

The partial Frobenius morphisms of the stacks of shtukas act on
the cohomology groups once the limit over $\mu$ has been taken. A
weight of the centre of $\widehat G$ is an element of
$X^*(Z(\widehat G))=\pi_1(G)$, and it has an image in $\Lambda_G$
under the natural map $\pi_1(G)\to\Lambda_G$; this map is
surjective with finite kernel, and it is not an isomorphism in
general (for $\mathrm{PGL}_2$ the source is $\mathbb Z/2$ and the
target is zero). On the part of the Satake sheaf on which the
centre of $\widehat G$ at a leg acts by a given weight, the partial
Frobenius at that leg shifts the degree $\delta$ by the image of
that weight. These maps commute with
one another and their product is the total Frobenius, which acts
by an isomorphism; so each of them is an isomorphism. Together
with the action of the fundamental group of an open subset of
$X^I$ they define, as in \cite{VLa18,XueIntegral2023}, an action
of a group which maps onto $W_F^I$. An element of the kernel has
degree zero at every leg, so it preserves the degree $\delta$, and
it acts trivially on the coinvariants by
\cite[Proposition~8.2.6]{XueIntegral2023}. By the injectivity of
the vertical maps of the square it acts trivially on
$H^j_{N,I,V_{\mathcal O}}$.
\end{proof}

\begin{remark}[On the proof of the integral form of Drinfeld's lemma]
\label{rw:rem:xue-drinfeld}
The proposition of Xue just quoted rests on
\cite[Lemma~8.2.4]{XueIntegral2023}: if $A$ is a finitely generated
$\mathcal O$-algebra and $M$ a finitely generated $A$-module with a
continuous $A$-linear action of the Frobenius--Weil group, then the
kernel of the map to $W_F^I$ acts trivially on $M$. The proof given
there reduces to the quotients $M/\mathfrak m^nM$, for the maximal
ideals $\mathfrak m$ of $A$, and uses that $A/\mathfrak m^n$ is a
torsion $\mathcal O$-module of finite type. That holds when the
uniformizer $\varpi$ lies in $\mathfrak m$, but not otherwise: for
$A=\mathcal O[t,t^{-1}]$ and $\mathfrak m=(\varpi t-1)$ the quotient
$A/\mathfrak m$ is $E$. The lemma is nevertheless true, and the
missing case is the following. If $\varpi\notin\mathfrak m$, then
$A/\mathfrak m^n$ is an Artinian local algebra of finite type over
$E$, hence of finite dimension over $E$, and so is
$Q=M/\mathfrak m^nM$. By the definition of continuity
\cite[Definition~8.2.3]{XueIntegral2023}, $M$ is a union of
$\mathcal O$-submodules of finite type which are stable under the
geometric part of the group and on which it acts continuously.
Finitely many of them contain lifts of a basis of $Q$; the image of
their sum is a lattice in $Q$ on which the action is continuous.
So the action on $Q$ is a continuous action on a vector space of
finite dimension over $E$, to which Drinfeld's lemma with
coefficients in $E$ applies \cite[\S3.2]{XueHecke2020}. In both
cases the kernel acts trivially on $M/\mathfrak m^nM$, and the end
of Xue's proof, which uses Krull's intersection theorem at each
maximal ideal, applies without change.
\end{remark}

\begin{proposition}[Excursion operators on functions with compact support]
\label{fl:prop:canonical-compact}
For every excursion datum $e=(I,f,\boldsymbol\gamma)$ with
$\boldsymbol\gamma\in W_F^I$ there is an operator $S_e$ on
$C_{N,E}$ with the following properties.
\begin{enumerate}
\item The operators $S_e$ commute with each other and satisfy the
relations of \cite[\S3.4]{XueHecke2020}, which are those of
\cite[Proposition~10.8]{VLa18}:
\begin{itemize}
\item for fixed $I$ and $\boldsymbol\gamma$, the map
$f\mapsto S_{I,f,\boldsymbol\gamma}$ is a homomorphism of
algebras;
\item for a map $\zeta:I\to J$ and
$f^\zeta((g_j)_{j\in J})=f((g_{\zeta(i)})_{i\in I})$, one has
$S_{J,f^\zeta,(\gamma_j)_{j\in J}}
=S_{I,f,(\gamma_{\zeta(i)})_{i\in I}}$;
\item for
$\widetilde f((g_i),(g'_i),(g''_i))=f((g_ig_i'^{-1}g''_i))$,
\[
 S_{I\sqcup I\sqcup I,\widetilde f,
 (\gamma_i)\times(\gamma'_i)\times(\gamma''_i)}
 =S_{I,f,(\gamma_i\gamma_i'^{-1}\gamma''_i)}.
\]
\end{itemize}
On the coinvariants under any central lattice they induce Xue's
excursion operators.
\item They commute with changes of level and with right
translations.
\item For an unramified place $v$, a representation $V$ of
$\widehat G$ and a geometric Frobenius element at $v$, the operator
attached to the character of $V$ is the Hecke operator
corresponding to $V$ under the normalized Satake isomorphism.
\item Each $S_e$ changes the degree in $\Lambda_G$ by one of
finitely many values.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $f((g_i))=\xi((g_i)x)$ as above. The operator $S_e$ is the
composite of four maps: the creation map defined by $x$, from
$C_{N,E}$ to the cohomology at the generic point of the diagonal
with coefficients $V$; the specialization isomorphism of
Lemma~\ref{fl:lem:unperiodized-specialization}; the action of
$\boldsymbol\gamma\in W_F^I$ given by the same lemma; and the
inverse specialization followed by the annihilation map defined by
$\xi$. Creation and annihilation come from the isomorphisms of
coalescence of legs.

Each of these maps commutes with central translations, and on the
$m\Xi_u$-coinvariants the composite is Xue's
excursion operator. That operator does not depend on the choice of
$(V,x,\xi)$, and the operators commute and satisfy the relations
of coalescence
\cite[Lemma~3.4.2, Construction~3.4.6 and
Lemmas~3.4.9, 3.4.10, 3.4.12 and~3.4.14]{XueHecke2020}. To deduce the same statements
on $C_{N,E}$, apply the difference of the two sides of an identity
to a function with compact support. The result has components in
finitely many degrees and vanishes in the $m\Xi_u$-coinvariants
for every $m$, so it is zero by
Lemma~\ref{fl:lem:graded-central-period}(3). This proves (1), and
(2) follows in the same way from the corresponding maps between
stacks of shtukas. Property (3) holds on all coinvariants by the
compatibility of excursion operators with Hecke operators on
cohomology with compact support
\cite[Proposition~7.2.10]{XueIntegral2023}, which extends
\cite[Proposition~6.2]{VLa18}, and is transferred in the same way.

For (4), decompose $x$ according to the weights of the centre of
$\widehat G^I$. A weight is a family of characters of
$Z(\widehat G)$, that is, of elements of $\pi_1(G)$; let
$(\lambda_i)_{i\in I}$ be their images in $\Lambda_G$. Since $x$ is invariant under the diagonal, $\sum_i\lambda_i=0$.
The degree is preserved by specialization and by the action of
the fundamental group. The partial Frobenius morphism at the leg $i$ maps
shtukas of degree $\delta$ to shtukas of degree
$\delta-\lambda_i$, so the pullback by it shifts the degree of a
cohomology class by $\lambda_i$. Hence $S_e$ shifts
the degree by an
element of the finite set
\[
 \Bigl\{-\sum_i\deg_F(\gamma_i)\lambda_i:
          (\lambda_i)\text{ a weight of }x\Bigr\}.
\]
For a geometric Frobenius element at a place $v$ the supports are
shifted by $+\deg(v)\lambda_i$. For a translation by a central
element this is also the shift of the supports in
Lemma~\ref{fl:lem:central-hecke-units}.
\end{proof}

\begin{proposition}[The transpose of an excursion operator]
\label{fl:prop:compact-excursion-transpose}
For functions $c,h$ with compact support,
\begin{equation}\label{fl:eq:full-transpose}
 [S_ec,h]=[c,S_{e^\star}h].
\end{equation}
In the basis of point masses, every $S_e$ has finite rows and columns.
\end{proposition}

\begin{proof}
The proof rests on the pairing constructed by Li on the cohomology
with compact support of the stacks of shtukas with bounded
modification, before any passage to the cuspidal part
\cite[Remark~5.1.3 and (5-1)--(5-2)]{Li19}. It pairs the
cohomology with coefficients $V$ with the cohomology whose
coefficients are the dual of $V$ twisted by the Chevalley
involution, and it is invariant under the partial Frobenius
morphisms \cite[Proposition~5.2.3 and Corollary~5.2.4]{Li19}. The
transposition formula at the end of that paper is stated for cusp
forms only; the argument for all functions with compact support is
the following. The cup product which enters the pairing requires
the diagonal of the stacks of shtukas with bounded modification,
divided by a central lattice, to be proper. It is, because over the
complement of a sufficiently large level these stacks are quotients
of quasi-projective schemes by finite groups
\cite[Remarque~4.3]{VLa18}.

Write $a_x$ for the creation map defined by $x$, $b_\xi$ for the
annihilation map defined by $\xi$, and $\mathrm{sp}$ for the
specialization from the diagonal, so that
\[
 S_e=b_\xi\,\mathrm{sp}^{-1}\,
       \boldsymbol\gamma\;\mathrm{sp}\,a_x .
\]
Li's pairing is defined on the cohomology with coefficients in
$E$. This is enough, because the identity to be proved is between
operators on $C_{N,E}$. Three properties of
the pairing $\langle-,-\rangle_I$ in degree zero, between
$H^0_{N,I,V_{\mathcal O}}\otimes_{\mathcal O}E$ and the same space for
the dual coefficients twisted by the Chevalley
involution, are used. First, the annihilation map
$b_\xi$ is the transpose of the creation map $a_\xi$ on the dual
coefficients, and likewise for $x$; these are statements about
maps of coefficients, so they are compatible with specialization.
Secondly, the action of the fundamental group preserves the
pairing, because the pairing is a morphism of sheaves. Thirdly,
the partial Frobenius morphisms preserve it, by the result of Li
quoted above. The last two properties say that $\boldsymbol\gamma$
preserves the pairing. Hence
\begin{align*}
 [S_ec,h]_N
 &=\langle\boldsymbol\gamma\,\mathrm{sp}\,a_xc,
                     \mathrm{sp}\,a_\xi h\rangle_I\\
 &=\langle\mathrm{sp}\,a_xc,
             \boldsymbol\gamma^{-1}\mathrm{sp}\,a_\xi h\rangle_I\\
 &=[c,b_x\,\mathrm{sp}^{-1}
             \boldsymbol\gamma^{-1}\mathrm{sp}\,a_\xi h]_N ,
\end{align*}
where the inverse of the specialization map exists by
Lemma~\ref{fl:lem:unperiodized-specialization}. The operator in
the last line is defined by the dual representation, the vectors
$\xi$ and $x$ with their roles exchanged, and the tuple
$\boldsymbol\gamma^{-1}$; its function is $f^\dagger$, so it is
$S_{e^\star}$.

Two points remain to be justified, since Li's pairing is defined
for a fixed bound $\mu$ and after division by a lattice in the
centre. The vectors which occur in the calculation are finite in
number, so they lie in the cohomology for some bound $\mu$, and the
pairings for different bounds are compatible. For the lattice,
choose $m$ so large that the finitely many degrees which occur are
distinct modulo $m\Lambda_u$. By
Lemma~\ref{fl:lem:central-degree-stacks} the parts of the stacks
of these degrees, with their Satake sheaves, are identified with
the corresponding parts of the quotient by $m\Xi_u$, with the same
automorphism groups. So the calculation may be made in the
quotient, where the pairing is defined, and
\eqref{fl:eq:full-transpose} follows.

For the last assertion write $S_e\delta_y=\sum_xa_{xy}\delta_x$.
Each column of the matrix $(a_{xy})$ is finite because
$S_e\delta_y$ has compact support. Let $(a^\star_{xy})$ be the
matrix of $S_{e^\star}$ and $w_N(x)\ne0$ the weight of the point
$x$ in the pairing. Then \eqref{fl:eq:full-transpose} says
$w_N(x)a_{xy}=w_N(y)a^\star_{yx}$, so the row of $(a_{xy})$ at $x$
is finite because the column of $(a^\star_{xy})$ at $x$ is.
\end{proof}

By this proposition the operators extend from functions with
compact support to all functions.

\begin{definition}[Action on functions]
\label{fl:def:function-excursion-action}
For any function $h$ on $Y_N$, define $S_e^{\mathrm{fun}}h$ by
\begin{equation}\label{fl:eq:function-action}
 [c,S_e^{\mathrm{fun}}h]=[S_{e^\star}c,h].
\end{equation}
\end{definition}
The operator $S_{e^\star}$ maps the characteristic function of a
point to a function with compact support, so this formula
determines the value of $S_e^{\mathrm{fun}}h$ at each point.
On functions with
compact support it agrees with $S_e$, by
\eqref{fl:eq:full-transpose}.  If
$L_h(c)=[c,h]$ and
$\nu_\sigma(e)=f((\sigma(\gamma_i)))$, then
\begin{equation}\label{fl:eq:chevalley-functional}
 S_e^{\mathrm{fun}}h=\nu_\sigma(e)h\quad\text{for all }e
 \quad\Longleftrightarrow\quad
 L_hS_e=\nu_{\vartheta_G\sigma}(e)L_h\quad\text{for all }e.
\end{equation}
Indeed $\nu_\sigma(e^\star)=\nu_{\vartheta_G\sigma}(e)$.
The Chevalley involution appears because the pairing is bilinear
and not sesquilinear. It is the reason why the constructions of
\cite{HuII} and \cite{HuIII} start
from $\sigma^\dagger=\vartheta_G\sigma$ when the function they
produce is tested through the pairing.

\begin{proposition}[Central twisting]
\label{fl:prop:compact-central-twists}
Let $\psi:\Gamma_F\to Z(\widehat G)^\circ$ be a continuous
homomorphism with finite image. Take a level on which the
character attached to $\psi$ by class field theory is trivial,
and let $T_\psi$ be the multiplication by this character. It
satisfies
\begin{equation}\label{fl:eq:canonical-finite-twist}
 S_eT_\psi=T_\psi S_{e^\psi},
 \qquad
 f^\psi((g_i))=f((g_i\psi(\gamma_i))).
\end{equation}
The formula also holds for $\psi=c^{\deg_F}$ on $W_F$, with any
$c\in Z(\widehat G)^\circ(k)$.
\end{proposition}

\begin{proof}
Choose the modulus $N$ so that the class-field character of
$\psi$ is trivial on the level subgroup of $Q_G$.
By geometric class field theory with modulus there is a
multiplicative Weil local system $\mathcal L_\psi$ of rank
one on $\Bun_{Q_G,N}$: on the generalized Picard group of degree
zero it is given by the Lang isogeny, and on the other components
by the character of the degree. Its trace function is the
character by which $T_\psi$ multiplies. We describe what it
induces on the cohomology of shtukas, before coinvariants are taken.

Consider the part of the stack of shtukas on which the weights at
the legs are fixed, and let $\lambda_i\in X_*(Q_G)$ be the image of
the weight at the leg $i$. On the underlying $Q_G$-bundles the
modification at the leg $i$ is the tensor product with the bundle
attached to $-\lambda_ix_i$, with its canonical level structure
away from $x_i$. Let $\mathcal W_i$ be the local system on $X-N$
obtained by pulling back $\mathcal L_\psi$ along the
Abel--Jacobi map of $+\lambda_ix_i$. Its character is
$(\lambda_i\circ\psi)^{-1}$. Indeed, at a place $v\notin N$
the image of the Abel--Jacobi map is represented by
$\lambda_i(\varpi_v)^{-1}$, and with the normalization of class
field theory of Section~\ref{fl:sec:parameters-parameters} this
gives the value at the geometric Frobenius elements, which are
dense.

Let $E_0,\ldots,E_s$ be the successive $Q_G$-bundles of a shtuka.
Since $\mathcal L_\psi$ is multiplicative, its fibre at the
source of a modification is the tensor product of its fibre at the
target with the fibres $\mathcal W_i(x_i)$ at the legs of the
modification. Composing these isomorphisms along the chain, then
the isomorphism $E_s\simeq{}^\tau E_0$ of the shtuka, then the
Weil structure of $\mathcal L_\psi$ at $E_0$, we get
\[
 \mathcal L_\psi(E_0)
    \ \xrightarrow{\sim}\
 \mathcal L_\psi(E_0)\otimes\bigotimes_{i\in I}\mathcal W_i(x_i),
\]
that is, a section which trivializes the pullback of
$\mathcal W=\boxtimes_i\mathcal W_i$ to the stack of shtukas.

This section is compatible with the partial Frobenius morphisms.
Let $b$ be the isomorphism of lines given by the first
modification and $d$ the composite of those given by the others.
For the original shtuka the section is $b$, followed by $d$,
followed by the Weil structure at $E_0$. For its image under the
partial Frobenius it is $d$, followed by the pullback of $b$ by
Frobenius, followed by the Weil structure at $E_1$. The Weil
structure is natural, so the last two maps can be replaced by the
Weil structure at $E_0$ followed by $b$. The two composites differ
by a cyclic permutation of three isomorphisms between lines, so
they define the same section. Hence multiplication by the section
is a map from the cohomology of shtukas to its tensor product
with $\mathcal W$ which commutes with the fundamental group and
with the partial Frobenius maps.

On the diagonal, creation and annihilation involve only families
of weights with $\sum_i\lambda_i=0$. For these the product of the
Abel--Jacobi twists is canonically trivial, and the section is the
function by which $\mathcal L_\psi$ multiplies on the stack
without legs, that is, $T_\psi$. Transport the trivialization
of $\mathcal W$ on the diagonal to its generic stalk by the chosen
specialization map. In this basis, the equivariance just proved
says that moving the multiplication by the section across the
action of a tuple $(\gamma_i)$ multiplies the result by
$\prod_i\lambda_i(\psi(\gamma_i))$. Summing over the families
of weights which occur in the matrix coefficient $f$ gives
\eqref{fl:eq:canonical-finite-twist}.

For $\psi=c^{\deg_F}$, the operator $T_\psi$ multiplies
the functions supported in degree $\delta$ by a monomial in $c$.
By Proposition~\ref{fl:prop:canonical-compact}(4), applied to a
function supported in one degree, the two sides of
\eqref{fl:eq:canonical-finite-twist} are Laurent polynomials in
$c$. They agree when $c$ has finite order, by the first part, and
the points of finite order are Zariski dense in the torus; so they
agree for all $c$. Finally, multiplication by a function is its
own transpose for $[\ ,\ ]$, and
$(e^\psi)^\star=(e^\star)^{\psi^{-1}}$, because the
Chevalley involution is the inversion on the connected centre.
So the transpose of the formula is the same formula for
$S_e^{\mathrm{fun}}$, with the same $\psi$.
\end{proof}

\section{Galois tuples, finite Hecke quotients and the space \texorpdfstring{$\mathcal A^{\mathrm{cont}}(G)$}{A-cont(G)}}
\label{rw:sec:function-spaces-section}

Section~\ref{fl:sec:compact-foundations} gave excursion operators
for tuples in $W_F^I$. A parameter $\sigma$ is defined on
$\Gamma_F$, and its excursion character
$\nu_\sigma(I,f,\boldsymbol\gamma)$ makes sense for all
$\boldsymbol\gamma\in\Gamma_F^I$. To state that a function has
parameter $\sigma$ in this full sense, the operators must be
defined for Galois tuples.

An action of $W_F$ on a vector space over $E$ does not extend to
$\Gamma_F$ in general: Frobenius could act on a line by $\ell$,
and the powers $\ell^n$ do not converge as $n$ varies in
$\widehat{\mathbb Z}$. It does extend, uniquely and continuously,
when it preserves a lattice
(Lemma~\ref{fl:lem:finite-module-weil-extension}). The plan of this
section is therefore the following.
\begin{enumerate}
\item Divide the module of functions with compact support by an
ideal of the integral spherical Hecke algebra at one place. By
Proposition~\ref{fl:prop:classical-one-place-finiteness} the
quotient is a finitely generated $\mathcal O$-module, and
excursion operators for all Galois tuples act on it
(Theorem~\ref{fl:thm:finite-integral-excursion}).
\item Pass to duals. The dual of such a quotient is a space of
functions annihilated by the ideal
(Proposition~\ref{fl:prop:finite-model-duality}). The space
$\mathcal A^{\mathrm{cont}}(G)$ is spanned by the duals of the
quotients with a central lattice and by their twists by characters
of the degree
(Definition~\ref{fl:def:parameter-independent-spaces}); every
finite set of its elements lies in the dual of one quotient
without a central lattice (Theorem~\ref{fl:thm:function-space}). It is
smaller than the union of all such duals
(Remark~\ref{rw:rem:not-all-duals}).
\item Show that the elements of $\mathcal A^{\mathrm{cont}}(G)$ are
automorphic forms
(Proposition~\ref{fl:prop:one-place-automorphicity}), and give the
criterion by which the functions constructed later are recognized
as elements with parameter $\sigma$
(Corollary~\ref{fl:cor:weil-to-galois-nonzero}).
\end{enumerate}

\subsection{From Weil tuples to Galois tuples}

\begin{definition}[Finite Hecke quotients]
\label{fl:def:finite-hecke-model}
An ideal $\mathfrak a\subset\mathscr H_{G,u,\mathcal O}$ is
\emph{cofinite} if the quotient is a finite $\mathcal O$-module.
For $Y_{N,\Xi}=G(F)\backslash G(\mathbb A)/(K_N\Xi)$, put
\[
 \mathcal Q_{N,\Xi,u,\mathfrak a}
 =\bigl(\mathcal O^{(Y_{N,\Xi})}/
              \mathfrak a\mathcal O^{(Y_{N,\Xi})}\bigr)
                 \otimes_{\mathcal O}k.
\]
For an integral character $\chi:\mathscr H_{G,u,\mathcal O}\to\mathcal O$
we also write
\begin{equation}\label{fl:eq:finite-hecke-quotient}
 \mathcal Q_{N,\Xi,u,\chi,n}
   =\mathcal Q_{N,\Xi,u,(\ker\chi)^n}.
\end{equation}
\end{definition}

These spaces are finite-dimensional by
Proposition~\ref{fl:prop:classical-one-place-finiteness}.
The powers in \eqref{fl:eq:finite-hecke-quotient} are cofinite:
the integral Satake algebra is Noetherian, its quotient by
$\ker\chi$ is $\mathcal O$, and the successive quotients of
the powers of this ideal are finite $\mathcal O$-modules.

\begin{lemma}[Integral extension of a Weil action]
\label{fl:lem:finite-module-weil-extension}
Let $\mathcal V$ be a finitely generated $\mathcal O$-module with
an $\mathcal O$-linear action of $W_F$ whose restriction to
$\Gamma_F^{\mathrm{geom}}$ is continuous. The action extends
uniquely to a continuous action of $\Gamma_F$. Submodules stable
under $W_F$ are stable under $\Gamma_F$; homomorphisms which
commute with $W_F$ commute with $\Gamma_F$; and if several actions
of $W_F$ as above commute with one another, so do their
extensions.
\end{lemma}

\begin{proof}
The group $A=\operatorname{Aut}_{\mathcal O}(\mathcal V)$ is
profinite: since $\mathcal V$ is complete and separated for the
$\varpi$-adic topology, it is the inverse limit of its images in
the finite groups
$\operatorname{Aut}(\mathcal V/\varpi^a\mathcal V)$. Let
$r:W_F\to A$ be the action, and choose
$\gamma_{\mathrm{Frob}}\in W_F$ of degree one, so that
\[
 W_F=\Gamma_F^{\mathrm{geom}}\rtimes
           \gamma_{\mathrm{Frob}}^{\mathbb Z},
 \qquad
 \Gamma_F=\Gamma_F^{\mathrm{geom}}\rtimes
           \gamma_{\mathrm{Frob}}^{\widehat{\mathbb Z}} .
\]
In a profinite group the homomorphism
$n\mapsto r(\gamma_{\mathrm{Frob}})^n$ extends to a continuous
homomorphism $z\mapsto r(\gamma_{\mathrm{Frob}})^z$ of
$\widehat{\mathbb Z}$. The relation
\[
 r(\gamma_{\mathrm{Frob}})^z\,r(g)\,r(\gamma_{\mathrm{Frob}})^{-z}
    =r(\gamma_{\mathrm{Frob}}^zg\gamma_{\mathrm{Frob}}^{-z}),
 \qquad g\in\Gamma_F^{\mathrm{geom}},
\]
holds for $z\in\mathbb Z$, and both sides are continuous in $z$;
so it holds for $z\in\widehat{\mathbb Z}$, and
$g\gamma_{\mathrm{Frob}}^z\mapsto
r(g)r(\gamma_{\mathrm{Frob}})^z$ is a continuous homomorphism on
$\Gamma_F$ which extends $r$. It is unique because $W_F$ is dense
in $\Gamma_F$.

The remaining assertions also follow from density. A submodule of
$\mathcal V$ is closed, so its stabilizer in $\Gamma_F$ is closed;
the set of elements of $\Gamma_F$ which commute with a given
homomorphism, or with a given automorphism of $\mathcal V$, is
closed as well.
\end{proof}

\begin{theorem}[Continuous excursion actions on finite quotients]
\label{fl:thm:finite-integral-excursion}
Let $\mathcal Q$ be one of the finite Hecke quotients of
Definition~\ref{fl:def:finite-hecke-model}, with or without a
central lattice.
\begin{enumerate}
\item For every excursion datum $e=(I,f,\boldsymbol\gamma)$ with
$\boldsymbol\gamma\in\Gamma_F^I$ there is an operator $S_e$ on
$\mathcal Q$, continuous in $\boldsymbol\gamma$, which for
$\boldsymbol\gamma\in W_F^I$ is induced by the operator of
Proposition~\ref{fl:prop:canonical-compact}. These operators
satisfy the same relations as on cusp forms.
\item The operators commute with the maps between such quotients
induced by changes of level, of central lattice, of coefficient
field and of the ideal.
\item There is an $\mathcal O$-lattice spanning $\mathcal Q$ that
is stable under the integral spherical Hecke algebras at all
places outside the level.
\end{enumerate}
\end{theorem}

\begin{proof}
The proof has five steps. Steps~1, 3 and~4 are formal: the maps
which define the excursion operators pass to the quotient, the
action of the Weil group extends by
Lemma~\ref{fl:lem:finite-module-weil-extension}, and identities
extend by density. The one point which needs an argument is
step~2, the continuity of the action of the geometric fundamental
group on a module which is defined as a quotient of an infinite
limit.
We treat the quotient without a central lattice; the argument with a central lattice
is the same, and is in fact the case considered by Xue.

\step{1}{finite modules at the generic point} Let $I$ be a finite
set and $V_{\mathcal O}$ a representation of $\widehat G^I$ on a
free $\mathcal O$-module of finite rank. Besides the module
$H_\eta=H^0_{N,I,V_{\mathcal O}}$ we consider the corresponding
module $H_\Delta$ at the geometric generic point of the diagonal.
The creation map $\mathcal O^{(Y_N)}\to H_\Delta$, the
specialization isomorphism $H_\Delta\to H_\eta$, the action of
$W_F^I$ on $H_\eta$ and the annihilation map
$H_\Delta\to\mathcal O^{(Y_N)}$ all commute with
$\mathscr H_{G,u,\mathcal O}$, because the Hecke correspondences
at $u$ act on the stacks of shtukas with legs outside $u$
compatibly with all the structures. Here the specialization
isomorphism and the action of $W_F^I$ are those of
\cite[Propositions~8.1.2 and~8.2.6]{XueIntegral2023}, extended to
the modules without a central lattice by
Lemma~\ref{fl:lem:unperiodized-specialization}. So all these maps
pass to the quotients by $\mathfrak a$. By
Proposition~\ref{fl:prop:classical-one-place-finiteness} the
module $H_\eta$ is finitely generated over
$\mathscr H_{G,u,\mathcal O}$, and therefore
\[
 \mathcal V=H_\eta/\mathfrak aH_\eta
\]
is a finitely generated $\mathcal O$-module.

\step{2}{continuity} This is the point at which integral
coefficients are needed. We show that the subgroup
$(\Gamma_F^{\mathrm{geom}})^I$ of $W_F^I$ acts continuously on
$\mathcal V$. Fix $a\ge1$, choose finitely many generators of
$\mathcal V/\varpi^a\mathcal V$ and lift them to $H_\eta$. The
module $H_\eta$ is the inductive limit, over the bounds $\mu$ on the
Harder--Narasimhan polygon and over finite sets of degrees, of the
stalks at
$\bar\eta_I$ of the cohomology sheaves of stacks of finite type
over an open subset of $X^I$. So the chosen lifts come from one
such stalk. It is the stalk of a constructible sheaf, on which the
geometric fundamental group of the generic point of $X^I$ acts
continuously; an open subgroup of that group therefore fixes the
lifts modulo $\varpi^a$. The geometric fundamental group maps onto
$(\Gamma_F^{\mathrm{geom}})^I$: over the algebraically closed
field of constants, a product of connected finite coverings of the
geometric generic points of the factors is integral, which gives
the surjectivity on every finite quotient. A continuous surjective
homomorphism of profinite groups is open, and the action on
$\mathcal V$ factors through $W_F^I$. Hence an open subgroup of
$(\Gamma_F^{\mathrm{geom}})^I$ acts trivially on
$\mathcal V/\varpi^a\mathcal V$. Since $a$ is arbitrary, the
action is continuous.

\step{3}{extension to Galois tuples} For each $i\in I$,
Lemma~\ref{fl:lem:finite-module-weil-extension} extends the action
of the $i$-th factor of $W_F^I$ on $\mathcal V$ to an action of
$\Gamma_F$. By the same lemma these extensions commute, and
together they define a continuous action of $\Gamma_F^I$ on
$\mathcal V$. For $x\in V_{\mathcal O}$ and
$\xi\in V_{\mathcal O}^*$ invariant under the diagonal, and
$\boldsymbol\gamma\in\Gamma_F^I$, we let $S_e$ be the composite of
the creation map defined by $x$, the specialization isomorphism,
the action of $\boldsymbol\gamma$ on $\mathcal V$, the inverse of
specialization and the annihilation map defined by $\xi$. It is an
endomorphism of
$\mathcal O^{(Y_N)}/\mathfrak a\mathcal O^{(Y_N)}$, continuous in
$\boldsymbol\gamma$, and for a tuple in $W_F^I$ it is induced by
the operator of Proposition~\ref{fl:prop:canonical-compact}.

A function $f$ on $\widehat G^I$ defined over $E$ is of the form
$f((g_i))=\xi((g_i)x)$ for a representation $V$ over $E$. Such a
representation is a direct sum of irreducible representations, and
each of them contains the Weyl module over $\mathcal O$ of the same
highest weight; so $V$ contains a lattice $V_{\mathcal O}$ which is
a representation of the split group scheme $\widehat G^I$ over
$\mathcal O$. Suitable nonzero multiples $ax$ and $a'\xi$ lie in
$V_{\mathcal O}$ and in its dual. We define $S_e$ on $\mathcal Q$
as $(aa')^{-1}$ times the operator defined by $ax$ and $a'\xi$.

\step{4}{relations and compatibilities} For tuples in $W_F^I$ the
operators just defined are induced by those of
Proposition~\ref{fl:prop:canonical-compact}. So for such tuples
they do not depend on the choices made, they satisfy the relations
of that proposition, and they commute with the maps induced by
changes of level, central lattice, coefficient field and ideal. Each of
these statements is an equality between two continuous functions
of $\boldsymbol\gamma\in\Gamma_F^I$ with values in a
finite-dimensional space, or follows from such equalities, and
$W_F^I$ is dense in $\Gamma_F^I$. This proves (1) and (2).

\step{5}{the lattice} For a place $v\notin N$ the algebra
$\mathscr H_{G,v,\mathcal O}$ commutes with
$\mathscr H_{G,u,\mathcal O}$, so it acts on
$\mathcal O^{(Y_N)}/\mathfrak a\mathcal O^{(Y_N)}$. The image of
this module in $\mathcal Q$ is a finitely generated
$\mathcal O$-module which spans $\mathcal Q$ and is stable under
all these algebras.
\end{proof}

We also record that the action of $\Gamma_F^I$ on the space
$\mathcal V\otimes_{\mathcal O}E$ of step~1 is unramified outside
$N$:
\begin{equation}\label{fl:eq:finite-model-unramified-action}
 \Gamma_F^I\longrightarrow\pi_1(X-N)^I
      \longrightarrow\operatorname{Aut}_E(\mathcal V\otimes E).
\end{equation}
This is a statement with coefficients in $E$, and that is all that
the construction of parameters uses. With a central lattice it is
\cite[Proposition~5.0.4]{XueSmoothCoh2020}, which is formulated
with coefficients in $E$. Without a central lattice, let $v\notin N$ and
consider an inertia group at $v$ in one of the factors. It is
contained in $\Gamma_F^{\mathrm{geom}}$, so it preserves the degree
on $H_\eta\otimes E$, and it acts trivially on the $m\Xi_u$-coinvariants of
$H_\eta\otimes E$ for every $m$; by
Lemma~\ref{fl:lem:graded-central-period}(3), applied after
tensoring with $E$, it acts trivially on $H_\eta\otimes E$, hence
on $\mathcal V\otimes E$. The kernel of the continuous
action of $\Gamma_F^I$ is a closed normal subgroup, and the
quotient of $\Gamma_F$ by the closed normal subgroup generated by
the inertia groups at the places outside $N$ is $\pi_1(X-N)$.

\begin{remark}
The construction works with the modules $\mathcal Q$ themselves and
not with their semisimplifications under the Hecke algebra, so
nilpotent parts of the operators and generalized eigenspaces are
kept; this is used in
Definition~\ref{fl:def:full-excursion-summand}. Note also that the
existence of a stable lattice implies that the Hecke eigenvalues
are integral. At a Satake parameter, every character of the dual
torus and its inverse are integral over the ring of invariants of
the Weyl group, so their values are units.
\end{remark}

Recall the involution $h\mapsto h^\star$,
$h^\star(g)=h(g^{-1})$, of the spherical Hecke algebra. It is the
transposition for the pairing $[\ ,\ ]$: for a Hecke operator $T$
one has $[Tc,h]=[c,T^\star h]$. It preserves the integral algebra
and maps cofinite ideals to cofinite ideals.

\begin{proposition}[Dual quotients]
\label{fl:prop:finite-model-duality}
The pairing $[\ ,\ ]$ identifies
\begin{equation}\label{fl:eq:periodic-annihilator-dual}
 \mathcal Q_{N,\Xi,u,\mathfrak a}^*
 =\{h\in k^{Y_{N,\Xi}}:\mathfrak a^\star h=0\}.
\end{equation}
The same assertion holds without a central lattice. For tuples in $W_F^I$
the transpose of the operator $S_{e^\star}$ on the quotient is the
restriction of the operator $S_e^{\mathrm{fun}}$ of
Definition~\ref{fl:def:function-excursion-action}.
\end{proposition}

\begin{proof}
The pairing identifies the dual of $k^{(Y_{N,\Xi})}$ with
$k^{Y_{N,\Xi}}$. The functional $c\mapsto[c,h]$ factors through
$\mathcal Q_{N,\Xi,u,\mathfrak a}$ if and only if $[Tc,h]=0$ for
all $T\in\mathfrak a$ and all $c$. Since
$[Tc,h]=[c,T^\star h]$, this means $T^\star h=0$ for all
$T\in\mathfrak a$. The last assertion is the definition
\eqref{fl:eq:function-action}.
\end{proof}

By means of this proposition we transpose the operators of
Theorem~\ref{fl:thm:finite-integral-excursion} for all Galois
tuples: on the space \eqref{fl:eq:periodic-annihilator-dual} we
define $S_e^{\mathrm{fun}}$ as the transpose of $S_{e^\star}$.

\subsection{The spaces of functions}
\label{fl:sec:function-spaces}

The quotients $\mathcal Q$ depend on a level, a place, an ideal and
possibly a central lattice. We now assemble their duals into spaces of
functions that do not depend on such choices, and in particular do
not depend on the parameter one wishes to realize.

\begin{definition}
\label{fl:def:finite-integral-orbit}
A finite collection of functions of level $N$ has a \emph{finite
integral spherical orbit} at a place $u\notin N$ if, after a finite
extension of $E$, it is contained in a finitely generated
$\mathcal O_E$-module of functions that is stable under
$\mathscr H_{G,u,\mathcal O_E}$.
\end{definition}

\begin{lemma}[Criterion for lying in the dual of a finite quotient]
\label{fl:lem:all-place-stable-lattice}
At fixed level and central lattice, a finite collection of functions lies
in the dual of one finite Hecke quotient if and only if it has a
finite integral spherical orbit at one place outside the level. It
then has such an orbit at every place outside the level. The same
holds for the quotients without a central lattice.
\end{lemma}

\begin{proof}
Suppose that the functions lie in a finitely generated
$\mathcal O_E$-module $L$ of functions stable under
$\mathscr H_{G,u,\mathcal O_E}$. The image of this algebra in the
endomorphisms of $L$ is a finitely generated $\mathcal O_E$-module,
so the kernel $\mathfrak b$ of the action is a cofinite ideal. As
$\mathfrak bL=0$, formula \eqref{fl:eq:periodic-annihilator-dual}
shows that $L$ is contained in the dual of the quotient defined by
the ideal $\mathfrak b^\star$.

Conversely, let the functions lie in the dual of a finite quotient
$\mathcal Q$. By
Theorem~\ref{fl:thm:finite-integral-excursion}(3) there is a
lattice in $\mathcal Q$ stable under the integral spherical
algebras at all places outside the level. The functions in
$\mathcal Q^*$ which have integral values on this lattice form a
lattice in $\mathcal Q^*$, stable under the same algebras because
they are stable under $\star$. After a finite extension of $E$,
the given functions lie in a multiple of it. So they have a finite
integral spherical orbit at every place outside the level.

It follows that finitely many functions which lie in the duals of
finite quotients for different places and ideals lie in the dual
of a single one: by what has been proved we may use the same place
for all of them, and then the intersection of the ideals, which is
cofinite because the quotient by it embeds into the product of the
quotients.
\end{proof}

\begin{lemma}[Integrality of parameter values]
\label{fl:lem:parameter-satake-integrality}
Let $\sigma$ be a continuous semisimple parameter, unramified at a
place $v$. The character of the spherical Hecke algebra at $v$
defined by the Satake parameter $\sigma(\operatorname{Frob}_v)$
has integral values on the integral Hecke algebra, after a finite
extension of $E$. The same holds for $\vartheta_G\sigma$.
\end{lemma}

\begin{proof}
Under the normalized Satake isomorphism the integral Hecke algebra
is spanned over $\mathcal O$ by the characters of the
representations of $\widehat G$; recall that $q^{1/2}$ is a unit
of $\mathcal O$. So it is enough to see that the trace of
$\sigma(\operatorname{Frob}_v)$ in a representation $V$ of
$\widehat G$ is integral. The image of $\sigma$ is compact and
contained in $\widehat G(E')$ for a finite extension $E'$ of $E$.
A compact subgroup of $\operatorname{GL}(V)(E')$ stabilizes a
lattice, so the traces of its elements are integral. The
involution $\vartheta_G$ exchanges a representation and its dual,
and the argument applies to $\vartheta_G\sigma$.
\end{proof}

\begin{definition}[The spaces $\mathcal A_\Xi(G)$, $\mathcal A^{\mathrm{per}}(G)$ and $\mathcal A^{\mathrm{cont}}(G)$]
\label{fl:def:parameter-independent-spaces}
Define spaces of functions on $G(F)\backslash G(\mathbb A_F)$,
as sums inside the space of all functions of finite level, by
\begin{equation}\label{fl:eq:periodic-function-space}
 \mathcal A_\Xi(G)=\bigcup_N\sum_{E,u,\mathfrak a}
           \mathcal Q_{N,\Xi,u,\mathfrak a}^*,
 \qquad
 \mathcal A^{\mathrm{per}}(G)=\sum_\Xi\mathcal A_\Xi(G),
\end{equation}
and allow twists by characters of the degree with values in the
centre by setting
\begin{equation}\label{fl:eq:continuous-centre-space}
 \mathcal A^{\mathrm{cont}}(G)
     =\sum_{\psi=c^{\deg_F}}T_\psi\mathcal A^{\mathrm{per}}(G),
 \qquad c\text{ a unit point of }Z(\widehat G)^\circ.
\end{equation}
Here the dual of each quotient is regarded as a space of functions
by \eqref{fl:eq:periodic-annihilator-dual}, $\Xi$ runs through the
central lattices, and $T_\psi$ is
multiplication by the character of $G(\mathbb A_F)$ attached to
$\psi$ (Proposition~\ref{fl:prop:compact-central-twists}). In
words: $\mathcal A_\Xi(G)$ consists of the $\Xi$-invariant
functions of finite level with a finite integral spherical orbit
at one place, and $\mathcal A^{\mathrm{cont}}(G)$ is spanned by
the twists of such functions, for varying $\Xi$, by characters of
the degree.
\end{definition}

\begin{theorem}[Excursion operators on $\mathcal A^{\mathrm{cont}}(G)$]
\label{fl:thm:function-space}
\begin{enumerate}
\item For every excursion datum $e$ with tuple in $\Gamma_F^I$ the
operators of Theorem~\ref{fl:thm:finite-integral-excursion}, on the
duals of the finite quotients, define an operator
$S_e^{\mathrm{fun}}$ on $\mathcal A^{\mathrm{cont}}(G)$ that
preserves $\mathcal A_\Xi(G)$ and
$\mathcal A^{\mathrm{per}}(G)$. It does not depend on the way a
function is written as a sum of elements of such duals, and for
tuples in $W_F^I$ it is the operator of
Definition~\ref{fl:def:function-excursion-action}.
\item The three spaces are stable under right translations and
Hecke operators, which commute with the operators
$S_e^{\mathrm{fun}}$.
\item They contain the cusp forms that are invariant under a
central lattice, respectively the twists of such
forms, and on cusp forms $S_e^{\mathrm{fun}}$ is Lafforgue's
operator.
\item For a twist $\psi=c^{\deg_F}$ as in
\eqref{fl:eq:continuous-centre-space}, and for a central parameter
$\psi$ of finite order after shrinking the lattice to the kernel of
its class-field character,
\begin{equation}\label{fl:eq:transported-full-action}
 S_e^{\mathrm{fun}}(T_\psi h)=T_\psi S_{e^\psi}^{\mathrm{fun}}h.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\step{1}{one quotient for finitely many functions} We first show
that every finite collection of elements of
$\mathcal A^{\mathrm{cont}}(G)$ lies in the dual of one finite
quotient without a central lattice. It is enough to consider functions of
the form $T_\psi h'$ with $h'$ in the dual of a quotient
$\mathcal Q_{N,\Xi,u,\mathfrak a}$; we may take the same level for
all of them, and by Lemma~\ref{fl:lem:all-place-stable-lattice}
the same place $u$ outside that level. The function $h'$ has a finite integral
spherical orbit at $u$. Conjugation by $T_\psi$ multiplies
the Hecke operator of a double coset whose elements have valuation
$\lambda$ in $Q_G(F_u)$ by $c^{-\deg(u)\lambda}$, which is a unit.
So it is an automorphism of the integral Hecke algebra, and
$T_\psi h'$ has a finite integral spherical orbit at $u$ as
well. The assertion follows from
Lemma~\ref{fl:lem:all-place-stable-lattice}, in its version
without a central lattice.

\step{2}{definition and independence} On the dual of a finite
quotient without a central lattice, $S_e^{\mathrm{fun}}$ is the transpose
of $S_{e^\star}$. Suppose that a function $h$ lies in the duals of two
finite quotients, with or without a central lattice. For tuples in $W_F^I$
the two operators map $h$ to the same function, namely the
function $S_e^{\mathrm{fun}}h$ of
Definition~\ref{fl:def:function-excursion-action}, which is
defined without reference to a quotient
(Proposition~\ref{fl:prop:finite-model-duality}). For tuples in
$\Gamma_F^I$ the two images of $h$ are continuous functions of
the tuple with values in the sum of the two duals, a space of
functions of finite dimension, and they agree on the dense subset
$W_F^I$; so they agree. By step~1 this defines
$S_e^{\mathrm{fun}}$ on $\mathcal A^{\mathrm{cont}}(G)$. Applied
to a quotient by a central lattice $\Xi$, the same remark shows that
$\mathcal A_\Xi(G)$ is preserved.

\step{3}{twists} The twists by characters of the degree lie in
duals of finite quotients, by step~1. For a central twist of
finite order, enlarge the level so that it contains the places
where the twist is ramified, and replace $\Xi$ by the kernel
of the class-field character of the twist on it. At a place $u$
outside the level this character is constant on each double coset,
so conjugation by the twist multiplies each Hecke operator of a
double coset by a unit. Hence these twists lie in duals of finite
quotients as well. For tuples in $W_F^I$,
\eqref{fl:eq:transported-full-action} is the transpose of
\eqref{fl:eq:canonical-finite-twist}. Both sides are continuous in
$\boldsymbol\gamma\in\Gamma_F^I$: the datum $e^\psi$ depends
on $\boldsymbol\gamma$ through the elements
$\psi(\gamma_i)$, which are continuous in $\gamma_i$ because
$\psi$ is of finite order, or because $c$ is a unit point.
Indeed, the translate of $f$ by an element of the central torus
at each leg is the sum of the components of $f$ of given central
weights, each multiplied by the value of the corresponding
character at $\psi(\gamma_i)$. So
the formula holds for all Galois tuples. This proves (4), and (1)
follows since each $T_\psi\mathcal A^{\mathrm{per}}(G)$ is
preserved.

\step{4}{translations} Let $g\in G(\mathbb A_F)$ and let $h$ be an
element of one of the three spaces, of level $N$. Let $N'$ be a
level of the translate of $h$ by $g$, and let $u\notin N\cup N'$ be a
place with $g_u\in G(\mathcal O_u)$. By
Lemma~\ref{fl:lem:all-place-stable-lattice} the function $h$ has a
finite integral spherical orbit at $u$. Right translation by $g$
commutes with the Hecke algebra at $u$ and with the centre, so the
translate has such an orbit as well and lies in the same space.
For tuples in $W_F^I$ the excursion operators commute with
translations by Proposition~\ref{fl:prop:canonical-compact}(2),
and for Galois tuples by continuity. A Hecke operator is a finite
linear combination of right translations.

\step{5}{cusp forms} By Harder's theorem the cusp forms of level
$N$ invariant under $\Xi$ are supported on a finite subset of
$Y_{N,\Xi}$. Those with values in $\mathcal O$ form a finitely
generated module stable under the integral Hecke algebras, so cusp
forms have a finite integral spherical orbit and belong to
$\mathcal A_\Xi(G)$. On the cuspidal part of the cohomology the
operators of Proposition~\ref{fl:prop:canonical-compact} are those
of \cite{VLa18} by construction, and the latter are continuous in
the Galois tuple; so the two actions agree on cusp forms.
\end{proof}

\begin{proposition}[A finite spherical orbit at one place implies automorphy]
\label{fl:prop:one-place-automorphicity}
A smooth function of finite level on
$G(F)\backslash G(\mathbb A_F)$ whose orbit under the spherical
Hecke algebra at one place outside the level is finite-dimensional
is an automorphic form in the sense of
\cite[\S9.1]{G2BernsteinLapid24}. No growth condition is assumed.
\end{proposition}

\begin{proof}
Let $\varphi$ be the function, $u$ the place, and $\mathfrak b$ an
ideal of finite codimension in the spherical algebra
$\mathscr H_{G,u}$ over $k$ which annihilates $\varphi$.

\step{1}{constant terms} Let $P=MU$ be a parabolic subgroup and
$\varphi_P$ the constant term of $\varphi$ along $P$. Since
$\varphi$ has finite level, $\varphi_P$ is determined by the
finitely many functions
\[
 m\longmapsto\delta_P(m)^{-1/2}\varphi_P(mx)
\]
on $M(F)\backslash M(\mathbb A_F)$, where $x$ runs through a set
of representatives of
$G(\prod_v\mathcal O_v)/K_N$ with component one at $u$. The
computation of the constant term of a convolution
(Lemma~\ref{rw:lem:ct-spherical}) shows that each
of these functions is annihilated by the image of $\mathfrak b$
under the normalized Satake homomorphism
$\mathscr H_{G,u}\to\mathscr H_{M,u}$. In terms of a maximal split
torus $T$ of $M$ this homomorphism is the inclusion
\[
 k[X_*(T)]^{W_G}\subset k[X_*(T)]^{W_M} .
\]
The algebra $k[X_*(T)]$ is a finitely generated module over the
first ring, which is Noetherian, and the second ring is a
submodule of it. Hence $\mathscr H_{M,u}$ is a finitely generated
module over $\mathscr H_{G,u}$, the ideal generated by the image
of $\mathfrak b$ has finite codimension in $\mathscr H_{M,u}$, and
each of the functions above has a finite-dimensional orbit under
$\mathscr H_{M,u}$.

\step{2}{the centre of the Levi subgroup} The criterion of
\cite[\S9.1, Lemma, p.~227]{G2BernsteinLapid24} is formulated in
terms of a lattice $A_P$ in the centre of $M(\mathbb A_F)$, which
in the function field case consists of the elements
$\lambda(\varpi_{v_0})$ for a place $v_0$ chosen once and for all
and $\lambda$ a cocharacter of the connected centre of $M$
\cite[\S6.2]{G2BernsteinLapid24}. We take $v_0=u$. The
translations by these elements belong to $\mathscr H_{M,u}$, so by
step~1 the translates of $\varphi_P$ by $A_P$ span a space $W$ of
finite dimension. The elements of $A_P$ act on $W$ by commuting
operators. Hence there are characters
$\lambda_1,\dots,\lambda_n$ of $A_P$, with $n=\dim W$, such that
\[
 \prod_{i=1}^n\bigl(a_i-\lambda_i(a_i)\bigr)\varphi_P=0
 \qquad\text{for all }a_1,\dots,a_n\in A_P ,
\]
where $a_i$ stands for the translation by $a_i$: decompose $W$
into generalized eigenspaces and use that a product of $d$
commuting nilpotent endomorphisms of a space of dimension $d$ is
zero. This holds for every $P$, and it is the hypothesis of the
criterion, which shows that $\varphi$ is automorphic.

\step{3}{coefficients} The criterion is stated for functions with
complex values. Let $K\subset k$ be a finitely generated subfield
which contains the chosen square root of $q$ and the coefficients
of a set of generators of $\mathfrak b$, and let $\mathfrak b_K$
be the ideal generated by these generators over $K$. By
Proposition~\ref{fl:prop:classical-one-place-finiteness} the
quotient of the space of functions with compact support on $Y_N$
with values in $K$ by $\mathfrak b_K^\star$ has finite dimension:
this can be seen after extension of scalars to $k$. By
transposition $\varphi$ is a linear form on the extension of
scalars of this quotient. So $\varphi$ is a combination, with
coefficients in $k$, of functions with values in $K$ which are
annihilated by $\mathfrak b_K$. The field $K$ embeds into
$\mathbb C$, and the first two steps apply to each of these
functions. The space of automorphic forms with coefficients in $k$
contains their span.
\end{proof}

\begin{corollary}
\label{fl:cor:excursion-space-automorphicity}
Every element of $\mathcal A^{\mathrm{cont}}(G)$ is an
automorphic form.
\end{corollary}

\begin{proof}
By step~1 of the proof of Theorem~\ref{fl:thm:function-space} an
element of this space lies in the dual of a finite quotient
without a central lattice, so its orbit under the spherical Hecke algebra
at one place has finite dimension.
Proposition~\ref{fl:prop:one-place-automorphicity} applies.
\end{proof}

\begin{remark}\label{rw:rem:not-all-duals}
The dual of a finite quotient without a central lattice need not be
contained in $\mathcal A^{\mathrm{cont}}(G)$. For example,
take $G=\mathbb G_m$ over $F=\mathbb F_q(t)$, the trivial level and
a Hecke place of degree one. The quotient of the functions with
compact support on $\mathbb Z$ by the square of the
augmentation ideal of the group algebra of the translations has a
dual which contains the function $n\mapsto n$. On the span of this
function and the constants, translation acts by a nontrivial
Jordan block, whereas it acts semisimply on every element of
$\mathcal A^{\mathrm{cont}}(G)$: on a function with a central lattice it has
finite order, and a twist by a character of the degree multiplies
it by a scalar. For this reason the subspaces $V$ used below are
intersections with $\mathcal A^{\mathrm{cont}}(G)$.
\end{remark}

For a continuous semisimple parameter $\sigma$, let
$\mathfrak m_\sigma$ be the ideal generated by the operators
$S_e^{\mathrm{fun}}-\nu_\sigma(e)$ in the algebra of excursion
operators of the space considered. Every finite collection of
elements of $\mathcal A^{\mathrm{cont}}(G)$ lies in a subspace $V$
of finite dimension stable under the excursion operators, namely
the intersection of $\mathcal A^{\mathrm{cont}}(G)$ with the dual
of a finite quotient: the intersection is stable because both
spaces are
(Theorem~\ref{fl:thm:function-space}(1)). Applying
Definition~\ref{fl:def:full-excursion-summand} to these subspaces
gives the summand
\begin{equation}\label{fl:eq:generalized-block}
 \mathcal A^{\mathrm{cont}}(G)_\sigma
   =\bigcup_V\{h\in V:\mathfrak m_\sigma^a h=0
                             \text{ for some }a\ge1\}
\end{equation}
of $\mathcal A^{\mathrm{cont}}(G)$; a joint eigenfunction is an
element with $a=1$.

\begin{corollary}[Recognizing an eigenfunction for all Galois tuples]
\label{fl:cor:weil-to-galois-nonzero}
Let $\sigma$ be a continuous, finitely ramified, semisimple
parameter, and let $h$ be a nonzero smooth function of finite level
such that $S_e^{\mathrm{fun}}h=\nu_\sigma(e)h$ for every excursion
datum $e$ with tuple in $W_F^I$. Then:
\begin{enumerate}
\item $h$ belongs to $\mathcal A^{\mathrm{cont}}(G)$ and is an
automorphic form;
\item $S_e^{\mathrm{fun}}h=\nu_\sigma(e)h$ for every excursion
datum with tuple in $\Gamma_F^I$;
\item $T_G(\mathbb A)$ acts on $h$ by the character
$\omega_\sigma$;
\item for every central lattice $\Xi$ on which
$\omega_\sigma$ is trivial, $h$ lies in the dual of
$\mathcal Q_{N,\Xi,u,\chi,1}$ for a suitable level $N$, place $u$
and integral character $\chi$.
\end{enumerate}
\end{corollary}

\begin{proof}
We may enlarge the level $N$ so that $\sigma$ is unramified
outside $N$ and $\omega_\sigma$ is trivial on
$T_G(\mathbb A)\cap K_N$.

\step{1}{the central character} By the proof of
Lemma~\ref{fl:lem:central-hecke-units}, the translation by an
element of $T_G(\mathbb A)$ is, on functions of level $N$, a
product of translations by elements $\lambda(\varpi_v)$ with
$v\notin N$, and such a translation is the Hecke operator of the
representation $\alpha_G^*\lambda$ of $\widehat G$. By
Proposition~\ref{fl:prop:canonical-compact}(3) a Hecke operator at
$v$ is an excursion operator with a Frobenius element at $v$, so
$h$ is an eigenvector of these translations. The eigenvalue is
$\omega_\sigma(\lambda(\varpi_v))$. Indeed, by
Section~\ref{fl:sec:parameters-parameters} the excursion operator
$S_e$ attached to $\alpha_G^*\lambda$ and to a geometric Frobenius
element $\operatorname{Frob}_v$ is the translation
$T_{\lambda(\varpi_v)}$ on functions with compact support; its
transpose is $T_{\lambda(\varpi_v)^{-1}}$, so
$S_e^{\mathrm{fun}}=T_{\lambda(\varpi_v)}$ on all functions. Its
eigenvalue on $h$ is
\[
 \nu_\sigma(e)=\lambda\bigl(\alpha_G\sigma(\operatorname{Frob}_v)\bigr)
  =\lambda\bigl(\alpha_G\sigma(\operatorname{Art}(\varpi_v)^{-1})\bigr)
  =\omega_\sigma(\lambda(\varpi_v)),
\]
because $\operatorname{Art}(\varpi_v)$ is an arithmetic Frobenius
element. Since $\omega_\sigma$ is trivial on $T_G(F)$ and on
$T_G(\mathbb A)\cap K_N$, this proves (3).

\step{2}{the case of a central character trivial on a lattice}
Suppose that $\omega_\sigma$ is trivial on $\Xi$. Then $h$ is
invariant under $\Xi$. Let $u\notin N$. By
\eqref{fl:eq:chevalley-functional} and
Proposition~\ref{fl:prop:canonical-compact}(3), the linear form
$c\mapsto[c,h]$ on functions with compact support is an
eigenvector of the Hecke algebra at $u$, for the character $\chi$
defined by $\vartheta_G\sigma(\operatorname{Frob}_u)$. This
character is integral by
Lemma~\ref{fl:lem:parameter-satake-integrality}. The linear form
vanishes on the image of $\ker\chi$, so $h$ lies in the dual of
$\mathcal Q_{N,\Xi,u,\chi,1}$, which is (4), and in particular
$h\in\mathcal A_\Xi(G)$. On this space of finite dimension both
$S_e^{\mathrm{fun}}h$ and $\nu_\sigma(e)h$ are continuous in the
tuple, and they agree on the dense subset $W_F^I$ of $\Gamma_F^I$;
this is (2). The function is an automorphic form by
Corollary~\ref{fl:cor:excursion-space-automorphicity}.

\step{3}{the general case} Write
$\sigma=\psi\sigma^{\mathrm{fin}}$ as in
Lemma~\ref{fl:lem:finite-coefficients}. By
Proposition~\ref{fl:prop:compact-central-twists} the function
$T_\psi^{-1}h$ satisfies the hypothesis of the corollary for
$\sigma^{\mathrm{fin}}$, whose central character has finite order
and is therefore trivial on some central lattice. By step~2, $T_\psi^{-1}h$ lies in
$\mathcal A^{\mathrm{per}}(G)$ and satisfies (2) for
$\sigma^{\mathrm{fin}}$. Hence
$h\in\mathcal A^{\mathrm{cont}}(G)$, and (2) for $h$ and $\sigma$
follows from \eqref{fl:eq:transported-full-action}.
\end{proof}

\subsection{An example: the multiplicative group}
\label{rw:sec:example-gm}

For $G=\mathbb G_m$ the statements of this section are class field
theory, and it may help to see them in this form. Fix a level $N$.
The functions of level $N$ are the functions on the abelian group
\[
 A_N=F^\times\backslash\mathbb A_F^\times/K_N ,
\]
which the degree maps onto $\mathbb Z$ with finite kernel. The
dual group is $\mathbb G_m$, and a function on $\widehat G^I$
invariant under the diagonal translations is a combination of
monomials $\prod_iz_i^{n_i}$ with $\sum_in_i=0$. For the monomial
$z_1^nz_2^{-n}$ and the tuple $(\operatorname{Frob}_v,1)$, with
$v\notin N$, the excursion operator is the translation
$T_{\varpi_v^n}$, where $\operatorname{Frob}_v$ is a geometric
Frobenius element (Section~\ref{fl:sec:parameters-parameters}).

\emph{Eigenfunctions.} A character $\chi:A_N\to k^\times$ is an
eigenfunction of all the translations, and
$T_{\varpi_v^n}\chi=\chi(\varpi_v)^n\chi$. No character has compact
support. This is the reason for which the excursion operators,
which are defined first on functions with compact support, have to
be transposed to spaces of functions without this property.

\emph{The space $\mathcal A^{\mathrm{cont}}(G)$.} A function of
level $N$ which is invariant under a central lattice $\Xi$ is
a function on the finite group $A_N/\Xi$, and every such function
has a finite integral orbit under the translations. So the part of
$\mathcal A^{\mathrm{per}}(G)$ of level $N$ is spanned by the
characters of $A_N$ of finite order. A twist by $c^{\deg_F}$
multiplies a function by $t\mapsto c^{-\deg(t)}$, and a character
of $A_N$ whose values are $\ell$-adic units is the product of a
character of finite order and of a character of this form, with
$c$ a unit. Hence the part of $\mathcal A^{\mathrm{cont}}(G)$ of
level $N$ is spanned by the characters of $A_N$ with values in the
$\ell$-adic units. These are the characters
$\operatorname{CFT}_{\mathbb G_m}(\sigma)$ attached to the
continuous characters $\sigma$ of $\Gamma_F$: a character of the
idele class group extends continuously to the profinite group
$\Gamma_F^{\mathrm{ab}}$ if and only if its values are units.

\emph{Excursion summands.} Let $\sigma$ be a continuous character
of $\Gamma_F$ and $\chi=\operatorname{CFT}_{\mathbb G_m}(\sigma)$.
By Corollary~\ref{fl:cor:weil-to-galois-nonzero}(3) a joint
eigenfunction of the excursion operators with parameter $\sigma$
is a multiple of $\chi$. Conversely $\chi$ is such an
eigenfunction. Indeed, write it as a twist of a character $\chi_0$
of finite order. The excursion operators commute with the
translations, for which the line of $\chi_0$ is a joint eigenspace
in the functions on $A_N/\Xi$; so $\chi_0$ is a joint eigenfunction
of the excursion operators, and its parameter is determined by the
values $\chi_0(\varpi_v)$ at the Frobenius elements, by the theorem
of Chebotarev. The twist is
treated by \eqref{fl:eq:transported-full-action}. So the excursion
summand of $\sigma$ is the line of $\chi$, and the decomposition
of $\mathcal A^{\mathrm{cont}}(G)$ into excursion summands is its
decomposition into characters.

\emph{What is left out.} The character $t\mapsto c^{-\deg(t)}$,
for $c$ which is not a unit, is an eigenfunction of all the
translations, but the corresponding character of the Weil group
does not extend continuously to $\Gamma_F$, and the function is
not in $\mathcal A^{\mathrm{cont}}(G)$. The function $\deg$ is
killed by $(T_a-1)^2$ for every $a$, without being a sum of
eigenfunctions (Remark~\ref{rw:rem:not-all-duals}). For a group
which is not a torus the eigenfunctions with a given parameter
are no longer determined in this way; what
Sections~\ref{fl:sec:constant-term}
and~\ref{fl:sec:arithmetic-cuspidality} add is a control of their
constant terms.

\section{Constant terms and the excursion character}
\label{fl:sec:constant-terms-cuspidality}
\label{fl:sec:constant-term}

An Eisenstein series must have the parameter of the function it
is induced from, composed with the inclusion of dual Levi
subgroups. To prove this in Section~\ref{fl:sec:eisenstein} we
need the constant term to intertwine \emph{all} excursion
operators of $G$ with those of the Levi subgroup, which is
Theorem~\ref{fl:thm:normalized-ct} below. Compatibility with Hecke
operators at unramified places would not be enough there, since
those determine a parameter only up to local conjugacy at each
place.

The theorem is used in Section~\ref{fl:sec:eisenstein}, that is,
for the parameters which are not elliptic in Theorems~B and~C, and
nowhere else. The criterion for cuspidality of
Section~\ref{fl:sec:arithmetic-cuspidality}, on which Theorem~A
and the two constructions \cite{HuII,HuIII}
depend, uses only the elementary
Lemma~\ref{rw:lem:ct-spherical} at the end of this section.

Fix a split maximal torus and a Borel subgroup containing it, in
the split model of $G$ over the integers. Let $P=MU$ be a standard
parabolic subgroup with its standard Levi subgroup, and let
$i:\widehat M\hookrightarrow\widehat G$ be the inclusion of the
dual Levi subgroup. For an excursion datum
$e=(I,f,\boldsymbol\gamma)$ of $G$ put
$i^*e=(I,f\circ i^{\times I},\boldsymbol\gamma)$, an excursion
datum of $M$. Fix a Haar measure on $U(\mathbb A)$, and let $du$
be the measure which it induces on $U(F)\backslash U(\mathbb A)$.
Every element of $G(\mathbb A)$ is of the form $umg_0$ with
$u\in U(\mathbb A)$, $m\in M(\mathbb A)$ and
$g_0\in G(\prod_v\mathcal O_v)$; this is the Iwasawa
decomposition. The normalized constant term of a
function $h$ is
\[
 \mathsf{CT}^{\mathrm{nor}}_P h(mg_0)
 =\delta_P(m)^{-1/2}
       \int_{U(F)\backslash U(\mathbb A)}h(umg_0)\,du .
\]
The integral exists for every smooth function of finite level,
since $U(F)\backslash U(\mathbb A)$ is compact. For fixed $g_0$ we
regard $m\mapsto\mathsf{CT}^{\mathrm{nor}}_Ph(mg_0)$ as a function
on $M(F)\backslash M(\mathbb A)$ and call it the \emph{slice} of
the constant term at $g_0$. A function of finite level has
finitely many different slices.

\begin{theorem}[Constant terms and excursion operators]
\label{fl:thm:normalized-ct}
Let the Satake isomorphisms of $G$ and of $M$ be normalized by the
same square root of $q$ and by geometric Frobenius elements. For
every smooth function of finite level and every excursion datum
$e$ with $\boldsymbol\gamma\in W_F^I$,
\begin{equation}\label{fl:eq:normalized-ct-excursion}
 \mathsf{CT}^{\mathrm{nor}}_P S_e^{G,\mathrm{fun}}
   =S_{i^*e}^{M,\mathrm{fun}}\mathsf{CT}^{\mathrm{nor}}_P ,
\end{equation}
where the operator on the right is applied to each slice. If the
function is invariant under a subgroup of $T_G(\mathbb A)$, so are
both sides.
\end{theorem}

On the level of cohomology of shtukas the comparison is due to
Xue (Input~\ref{rw:in:xue}(4)): there is a constant-term morphism
$\mathsf{CT}^{\mathrm{geo}}_P$ from the cohomology for $G$ to that
for $M$, which for $I=\varnothing$ is the sum over the fibres of
$\Bun_P\to\Bun_M$ with the weights of the stack
\cite[Theorem~3.2.6, Proposition~3.5.3, Example~3.5.15 and
(3.44)]{XueCusp2020},
\cite[Proposition~4.1.3]{XueHecke2020}. What remains is to compare
normalizations, and this is the content of the section. Three
factors have to be accounted for.
\begin{enumerate}
\item The passage from the counting measure of the stack to Haar
measure on $U(F)\backslash U(\mathbb A)$
(Lemma~\ref{fl:lem:constant-term-haar-measure}).
\item The shift and Tate twist in the restriction of Satake sheaves
from $G$ to $M$
(Lemma~\ref{fl:lem:constant-term-arithmetic-restriction}).
\item The degree of a Frobenius map on a torsor of jets that occurs
when a partial Frobenius is compared for $P$ and for $M$
(Proposition~\ref{fl:lem:constant-term-frobenius-normalization}). This
factor depends on an auxiliary choice, the order of the jets, which
must cancel. Its computation is independent of the rest of the
section and is given in Appendix~\ref{rw:app:partial-frobenius}.
\end{enumerate}
The theorem is proved in
Section~\ref{rw:sec:ct-completion}.

\subsection{Measure and Satake normalization}

We fix a level $N$ and put
\[
 R_U=K_N\cap U(\mathbb A),\qquad
 c_U=\operatorname{vol}(R_U),\qquad
 a_P=\det\bigl(\operatorname{Ad}_M|_{\operatorname{Lie}U}\bigr),
\]
so that $a_P$ is a character of $M$ and
$\delta_P(m)=|a_P(m)|$. For an $M$-bundle of degree
$\nu\in\pi_1(M)$ write
\[
 \delta_P(\nu)=q^{\langle\nu,a_P\rangle},
\]
the pairing being that of $a_P$ with the image of $\nu$ in the
cocharacter group of $M/M_{\mathrm{der}}$. Two conventions are in
force. The degree of the bundle attached to an adele is the
negative of its valuation, so that $\delta_P(m)=\delta_P(\nu)$ if
$\nu$ is the degree of the bundle attached to $m$. And a
modification of relative position $\mu$, from its source to its
target, changes the degree from $\nu$ to $\nu-\mu$; for a line
bundle and $\mu=r$ the target is the source twisted by
$\mathcal O(-rx)$. This is the convention of
Section~\ref{rw:sec:satake-convention}, in which the position of
the source relative to the target is bounded by the weights of the
representation. So $\mu$ is also the weight by which the centre of
$\widehat M$ acts on the corresponding summand of a
representation.

\begin{lemma}[The Haar factor]
\label{fl:lem:constant-term-haar-measure}
For $I=\varnothing$, the morphism $\mathsf{CT}^{\mathrm{geo}}_P$ and
the normalized constant term of functions are related by
\begin{equation}\label{fl:eq:geometric-test-haar}
 \mathsf{CT}^{\mathrm{nor}}_P
        =c_U\delta_P^{1/2}\mathsf{CT}^{\mathrm{geo}}_P.
\end{equation}
\end{lemma}

\begin{proof}
Let $h$ be a function of level $N$ and consider the point $mg_0$.
Since $g_0$ normalizes $K_N$, the function $u\mapsto h(umg_0)$ on
$U(F)\backslash U(\mathbb A)$ is invariant under right translation
by $mR_Um^{-1}$. The double cosets in
$U(F)\backslash U(\mathbb A)/mR_Um^{-1}$ are the points of the
fibre of $\Bun_{P,N}\to\Bun_{M,N}$ over the point defined by $m$,
and the automorphism group of the point defined by $u$, relative
to $\Bun_{M,N}$, is
\[
 \Gamma_u=U(F)\cap u(mR_Um^{-1})u^{-1}.
\]
The morphism $\mathsf{CT}^{\mathrm{geo}}_P$ gives this point the
weight $|\Gamma_u|^{-1}$. In the integral, the same double coset
has volume
$\operatorname{vol}(mR_Um^{-1})|\Gamma_u|^{-1}
=c_U\delta_P(m)|\Gamma_u|^{-1}$. So the integral is
$c_U\delta_P(m)$ times the value of
$\mathsf{CT}^{\mathrm{geo}}_Ph$, and multiplication by
$\delta_P(m)^{-1/2}$ gives \eqref{fl:eq:geometric-test-haar}.
Dividing by a lattice in $T_G(\mathbb A)$ changes neither the
groups $\Gamma_u$ nor the character $a_P$, so the formula holds
with a central lattice as well.
\end{proof}

\begin{lemma}[Restriction of Satake sheaves with their Frobenius]
\label{fl:lem:constant-term-arithmetic-restriction}
Let $\mathsf{Sat}_G(V)$ be the Satake sheaf of a representation
$V$ of $\widehat G^I$, normalized to be pure of weight zero. Let
$i^0_\mu$ be the map which forgets the reduction to $P$ on the
space of local modifications of $P$-bundles of relative position
$\mu$ in $\pi_1(M)$, and let $\pi^0_\mu$ be the map from this space
to the modifications of $M$-bundles. We write
$n_\mu=\langle\mu,a_P\rangle$; the pairing depends only on the image
of $\mu$ in $X_*(M/M_{\mathrm{der}})$.
There is an isomorphism
\begin{equation}\label{fl:eq:geometric-test-satake}
 \bigoplus_\mu(\pi^0_\mu)_!(i^0_\mu)^*\mathsf{Sat}_G(V)
       [-n_\mu](-n_\mu/2)
       \simeq\mathsf{Sat}_M(\operatorname{Res}V),
\end{equation}
compatible with the actions of Frobenius and with fusion. Here
$\operatorname{Res}V$ is the restriction of $V$ to $\widehat M^I$.
\end{lemma}

\begin{proof}
Without the Frobenius structures the isomorphism, with its
compatibility with tensor products, is
\cite[Theorem~3.2.6]{XueCusp2020}, and the compatibility with
fusion is \cite[Lemma~4.1.5]{XueHecke2020}. The commutativity
constraint of the Satake category is the one modified by the
Koszul sign \cite[(5.2.8) and Theorem~5.2.9]{Zhu2017}, and the
geometric Satake equivalence with integral coefficients is
understood with the correction of \cite{MVErratum2018}.

We determine the sign of the shift with the conventions of
Section~\ref{rw:sec:satake-convention}. In the local model the
target is trivialized, and a modification is given by the lattice
of its source. A source of relative degree $\mu$ is the lattice
$t^{-\mu}$, so the semi-infinite orbit $U((t))\,t^\lambda$ which
contains it has $\lambda=-\mu$, and by \eqref{rw:eq:satake-loop}
the sheaf is the one attached by $\mathsf{Sat}^{\rm lp}_G$ to
$V\circ\epsilon_G$, in which the weight $\mu$ of $V$ has become the
weight $\lambda$. For restriction to a maximal torus, the cohomology
with compact supports of a Satake sheaf on this orbit is
concentrated in degree $\langle2\rho_G,\lambda\rangle$
\cite[Theorems~3.5 and~3.6]{MV2007}; for $\ell$-adic sheaves in
positive characteristic this is
\cite[Theorem~5.3.9(2)]{Zhu2017}. So the shift which brings it to
degree zero is $[-\langle2\rho_G,\mu\rangle]$. The restriction to
the torus is the composite of the restriction from $G$ to a Levi
subgroup $M$ and of the restriction from $M$ to the torus
\cite[Remark~5.3.16]{Zhu2017}: the shift from
$G$ to $M$ is the difference of the shifts from $G$ and from $M$
to the torus, that is, $[-n_\mu]$. For sheaves normalized to
weight zero the Tate twist is half the shift.
In \cite[(3.17)]{XueCusp2020} the shift and twist are written
$[n](n/2)$; we use the isomorphism with the shift and twist just
determined, and the following example is a check of the sign.
Take $G=\mathrm{GL}_2$, with $P$
the group of upper triangular matrices and $V$ the standard
representation. Then $a_P=(1,-1)$, and a reduction of a bundle to
$P$ is a line subbundle $L_1$ with quotient $L_2$. In the local
model the target $\mathcal G_1$ of the modification is trivialized,
with its reduction, and the source varies
\cite[Definition~1.1.11]{XueCusp2020}. So the modifications are the
lattices $\mathcal G_0\supset\mathcal G_1$ with quotient of length
one; they form a projective line, on which the Satake sheaf is
$E[1](1/2)$. For $\mu=(1,0)$, that is, when $L_1$ changes, the
lattice $\mathcal G_0$ is the sum of $\mathcal G_1$ and the larger
line, so the fibre of $\pi^0_\mu$ is a point and the restriction is
$E[1](1/2)$; here $n_\mu=1$. For $\mu=(0,1)$ the fibre is an affine
line and the restriction is $E[-1](-1/2)$; here $n_\mu=-1$. In both
cases the shift and twist by $[-n_\mu](-n_\mu/2)$ gives the sheaf
$E$ in degree zero with trivial Frobenius, which is the Satake
sheaf of the torus. (If the source were trivialized instead, the two
fibres would be exchanged, and so would the roles of the unipotent
groups of the source and of the target in the quotient by jets. The
quotient stacks are the same. We use the local model as stated
throughout, in particular in
Lemmas~\ref{fl:lem:constant-term-rotation-square}
and~\ref{fl:lem:constant-term-rotation-trace}.)

It remains to see that the isomorphism commutes with Frobenius.
Both sides are additive in $V$, so we may assume that $V$ is an
exterior tensor product of representations of the factors. On the
open subset where the legs are distinct both sides are then
exterior products, and it suffices to consider one leg. Let $T$ be
a maximal torus of $M$. The restriction functor from $M$ to $T$,
normalized in the same way, is faithful, and its composite with
the restriction from $G$ to $M$ is the restriction from $G$ to
$T$. For the intersection complexes normalized to weight zero,
Frobenius acts trivially on every weight space of the restriction
to $T$
\cite[Remark~5.5.15 and proof of Lemma~5.6.3]{Zhu2017}. Apply the
restriction to $T$ to the two sides of
\eqref{fl:eq:geometric-test-satake}. The Frobenius endomorphisms
of both become the identity, so the isomorphism commutes with
them after restriction to $T$, and by faithfulness it commutes
with them. The decomposition according to $\mu$ is the
decomposition according to the weights of the centre of
$\widehat M$, and is respected. By fusion the compatibility
extends from the open subset to the diagonals.
\end{proof}

\subsection{The partial Frobenius}
\label{rw:sec:ct-partial-frobenius}

The third factor is the subject of the following proposition.

\begin{proposition}[Partial Frobenius and the constant term]
\label{fl:lem:constant-term-frobenius-normalization}
Let $\mu_i$ be the relative position at the leg $i$ and
$n_i=\langle\mu_i,a_P\rangle$. Let $F_i^G$ and $F_i^M$ be the
partial Frobenius maps on the cohomology of the shtukas of $G$ and
of $M$, for Satake sheaves normalized to weight zero, and
$\mathsf{CT}^{\mathrm{geo}}_\nu$ the component of the
constant-term morphism with values in the degree $\nu$ of $M$.
Then
\[
 \mathsf{CT}^{\mathrm{geo}}_\nu F_i^G
   =q^{-n_i/2}F_i^M
                \mathsf{CT}^{\mathrm{geo}}_{\nu-\mu_i},
\]
and the morphism which is
$c_U\delta_P(\nu)^{1/2}\mathsf{CT}^{\mathrm{geo}}_\nu$ in degree
$\nu$ commutes with the partial Frobenius maps.
\end{proposition}

The proof is given in Appendix~\ref{rw:app:partial-frobenius}. It
compares the partial Frobenius morphisms of $P$ and of $M$ on a
torsor under a group of jets. A Frobenius map of this torsor has
degree $q^{m_i}$, where $m_i$ depends on the order of the jets,
which is an auxiliary choice
(Lemmas~\ref{fl:lem:constant-term-rotation-square}
and~\ref{fl:lem:constant-term-rotation-trace}). This factor cancels
against the purity isomorphisms, and $q^{-n_i/2}$ remains. A
compatibility of the constant-term morphism with the partial
Frobenius morphisms is stated in \cite[Lemma~4.1.7]{XueHecke2020},
without the normalization of the sheaves on $M$ at each leg and
the indexing of the components by the degree; for this reason we
prove the proposition from the construction of the constant-term
morphism. The appendix also explains the signs which occur when
Satake sheaves are replaced by functions
(Remark~\ref{rw:rem:signed-satake}), and checks the power of $q$ by
counting in the case of $\operatorname{GL}_2$
(Remark~\ref{rw:rem:ct-normalization-check}).

\subsection{Completion of the comparison}
\label{rw:sec:ct-completion}

We say that a linear operator between spaces of functions on
discrete sets has \emph{finite rows} if the value of the image at
each point depends on the values of the function at finitely many
points only.

\begin{lemma}[Operators with finite rows]
\label{fl:lem:finite-row-testing}
Two operators with finite rows which agree on the characteristic
functions of points agree on all functions. A composite of
operators with finite rows has finite rows.
\end{lemma}

\begin{proof}
The value of the difference of the two operators at a point is a
finite linear combination of values of the function, and the
coefficients are the values of the difference on characteristic
functions of points. For a composite, the value at a point
depends on finitely many values of the intermediate function,
each of which depends on finitely many values of the given one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:normalized-ct}]
\step{1}{functions with compact support} The cohomology of the
shtukas of $M$ appears in the constant-term morphism as a limit
over truncations defined by the Harder--Narasimhan polygons of
$G$. In a fixed degree of $M$ these truncations and those defined
by the polygons of $M$ are cofinal in each other, since the
inequalities for the roots differ by the central component of the
degree, which is fixed \cite[\S1.5.17, (1.21)]{XueCusp2020}. So
the target of $\mathsf{CT}^{\mathrm{geo}}_P$ is the cohomology of
the shtukas of $M$ considered in
Section~\ref{fl:sec:compact-foundations}, degree by degree. Infinitely
many degrees of $M$ can occur, so the constant-term morphism takes
its values in the product of the components of given degree.

By Lemma~\ref{fl:lem:constant-term-haar-measure} and
Proposition~\ref{fl:lem:constant-term-frobenius-normalization} the
morphism $c_U\delta_P^{1/2}\mathsf{CT}^{\mathrm{geo}}_P$ is the
normalized constant term for $I=\varnothing$ and commutes with
the partial Frobenius maps and their inverses. It commutes with
the action of the fundamental group and with specialization, as
any morphism of sheaves, and with creation and annihilation by
the compatibility with fusion in
Lemma~\ref{fl:lem:constant-term-arithmetic-restriction}; the
restriction to $\widehat M^I$ of the vectors $x$ and $\xi$
defines the function $f\circ i^{\times I}$. An excursion operator
is a composite of finitely many of these maps. For a given
degree at the end, only finitely many shifts of the degree occur
in between, and every class which enters is represented at a
finite bound of Harder--Narasimhan. Hence
\[
 \mathsf{CT}^{\mathrm{nor}}_PS^G_ec
        =S^M_{i^*e}\mathsf{CT}^{\mathrm{nor}}_Pc
\]
for a function $c$ with compact support, where the right-hand
side is understood as follows. The constant term of $c$ need not
have compact support, but its restriction to each degree of $M$
has \cite[Lemma~1.5.19]{XueCusp2020}. By
Proposition~\ref{fl:prop:canonical-compact}(4) the operator
$S^M_{i^*e}$ shifts the degree by finitely many values. So its
value at a point involves the constant term in finitely many
degrees only, and it coincides with the value of
$S^{M,\mathrm{fun}}_{i^*e}$.

\step{2}{all functions} At a fixed level the normalized constant
term has finite rows, because
$U(F)\backslash U(\mathbb A)$ is compact. The excursion operators
have finite rows by
Proposition~\ref{fl:prop:compact-excursion-transpose}. So both
sides of \eqref{fl:eq:normalized-ct-excursion} have finite rows,
and by Lemma~\ref{fl:lem:finite-row-testing} the identity extends
from functions with compact support to all functions of the given
level. The slice at $g_0$ of the constant term of $h$ is the
slice at $1$ of the constant term of a right translate of $h$,
and excursion operators commute with right translations; this
gives the identity on all slices. Finally the character
$\delta_P$ is trivial on $T_G(\mathbb A)$ and all the maps
commute with translations by this group, which gives the last
assertion.
\end{proof}

\begin{corollary}[Constant terms and finite Hecke quotients]
\label{fl:cor:finite-model-ct}
Let $h$ lie in the dual of a finite Hecke quotient for $G$ without
a central lattice. Then every slice of its normalized constant term
along $P$ lies in the dual of a finite Hecke quotient for $M$
without a central lattice, and
\eqref{fl:eq:normalized-ct-excursion} holds on $h$ for all tuples
$\boldsymbol\gamma\in\Gamma_F^I$.
\end{corollary}

\begin{proof}
Let $h$ be annihilated by $\mathfrak a^\star$, for a cofinite
ideal $\mathfrak a$ of $\mathscr H_{G,u,\mathcal O}$. We use the
finitely many slices at points $g_0$ whose component at $u$ is
one. Let
$\operatorname{Sat}_P:\mathscr H_{G,u,\mathcal O}\to
\mathscr H_{M,u,\mathcal O}$ be the normalized Satake
homomorphism. As in the proof of
Proposition~\ref{fl:prop:one-place-automorphicity}, the second
algebra is a finitely generated module over the first: the
algebra $\mathcal O[X_*(T)]$ is finitely generated as a module
over its Noetherian subring of invariants of $W_G$, and the ring
of invariants of $W_M$ is a submodule. Therefore the ideal
\[
 \mathfrak a_M=\operatorname{Sat}_P(\mathfrak a)
                     \mathscr H_{M,u,\mathcal O}
\]
is cofinite. The homomorphism $\operatorname{Sat}_P$ commutes
with $\star$, since on both algebras $\star$ is induced by the
inversion of $X_*(T)$. By Lemma~\ref{rw:lem:ct-spherical}, each slice is annihilated by
$\mathfrak a_M^\star$, so it lies in the dual of the quotient for
$M$ defined by $\mathfrak a_M$. On these duals both sides of
\eqref{fl:eq:normalized-ct-excursion} are continuous in the
tuple, by Theorem~\ref{fl:thm:finite-integral-excursion}, and
they agree on the dense subset $W_F^I$.
\end{proof}

\subsection{Spherical Hecke operators: the classical formula}

For Hecke operators at an unramified place the compatibility of
Theorem~\ref{fl:thm:normalized-ct} is elementary. We give the
proof, because Section~\ref{fl:sec:arithmetic-cuspidality} uses
only this case; nothing from the rest of the present section
enters it.

Let $u$ be a place. Haar measures on $G(F_u)$, $M(F_u)$ and
$U(F_u)$ are normalized so that the groups of points with values
in $\mathcal O_u$ have volume one. The spherical Hecke algebra
$\mathscr H_{G,u}$ consists of the functions with compact support
on $G(F_u)$ which are invariant on both sides under
$G(\mathcal O_u)$, and $f\in\mathscr H_{G,u}$ acts on functions
invariant on the right under $G(\mathcal O_u)$ by
\[
 (T_fh)(g)=\int_{G(F_u)}h(gx)f(x)\,dx .
\]
Put
\[
 \operatorname{Sat}_P(f)(m)
   =\delta_P(m)^{1/2}\int_{U(F_u)}f(mn)\,dn
 \qquad(m\in M(F_u)).
\]
Let $B=TN$ be a Borel subgroup contained in $P$, with
$T\subset M$. The Satake transform of $G$ is
$f\mapsto\bigl(t\mapsto\delta_B(t)^{1/2}\int_{N(F_u)}f(tn)\,dn\bigr)$
\cite[\S4.2]{Cartier1979}. Since $N=(N\cap M)U$ and
$\delta_B=\delta_{B\cap M}\delta_P$ on $T$, it is the composite of
$\operatorname{Sat}_P$ with the Satake transform of $M$. So
$\operatorname{Sat}_P$ is a homomorphism of algebras
$\mathscr H_{G,u}\to\mathscr H_{M,u}$, and the Satake isomorphisms
of $G$ and of $M$, normalized by the same square root of $q$,
identify it with the inclusion
$k[X_*(T)]^{W_G}\subset k[X_*(T)]^{W_M}$. On the dual side it is
the restriction of representations from $\widehat G$ to
$\widehat M$.

\begin{lemma}[Constant terms and spherical Hecke operators]
\label{rw:lem:ct-spherical}
Let $h$ be a smooth function of finite level on
$G(F)\backslash G(\mathbb A)$, invariant on the right under
$G(\mathcal O_u)$, and let $g_0\in G(\prod_v\mathcal O_v)$ have
component one at $u$. For $f\in\mathscr H_{G,u}$ the slice at
$g_0$ of $\mathsf{CT}^{\mathrm{nor}}_P(T_fh)$ is the image under
$T_{\operatorname{Sat}_P(f)}$ of the slice at $g_0$ of
$\mathsf{CT}^{\mathrm{nor}}_Ph$.
\end{lemma}

\begin{proof}
By the Iwasawa decomposition every $x\in G(F_u)$ is of the form
$x=m'n'k$ with $m'\in M(F_u)$, $n'\in U(F_u)$ and
$k\in G(\mathcal O_u)$, and $dx=dm'\,dn'\,dk$, because
$dm'\,dn'$ is a left Haar measure on $P(F_u)$. The elements of
$G(F_u)$ commute with $g_0$, and $h$ is invariant under $k$. So
for $n\in U(\mathbb A)$ and $m\in M(\mathbb A)$
\[
 (T_fh)(nmg_0)=\int_{M(F_u)}\int_{U(F_u)}
    h(nmm'n'g_0)\,f(m'n')\,dn'\,dm' .
\]
We integrate over $n\in U(F)\backslash U(\mathbb A)$. Since
$nmm'n'=n\cdot mm'n'(mm')^{-1}\cdot mm'$ and the measure on
$U(F)\backslash U(\mathbb A)$ is invariant under translations, the
integral of $h(nmm'n'g_0)$ is
$\delta_P(mm')^{1/2}\,\mathsf{CT}^{\mathrm{nor}}_Ph(mm'g_0)$,
whatever $n'$ is. Multiplying by $\delta_P(m)^{-1/2}$ we get
\[
 \mathsf{CT}^{\mathrm{nor}}_P(T_fh)(mg_0)
   =\int_{M(F_u)}\mathsf{CT}^{\mathrm{nor}}_Ph(mm'g_0)\,
      \delta_P(m')^{1/2}\!\int_{U(F_u)}f(m'n')\,dn'\,dm' ,
\]
which is the assertion.
\end{proof}

If the Hecke algebra is made to act through $f(x^{-1})$ instead of
$f(x)$, the lemma holds in the same form, because
$\operatorname{Sat}_P$ commutes with the involutions
$f\mapsto f(x^{-1})$ of the two algebras: on both, the involution
is induced by the inversion of $X_*(T)$.

\section{Criteria for cuspidality}
\label{fl:sec:arithmetic-cuspidality}

The main result of this section is
Proposition~\ref{fl:prop:full-label-cuspidality}: a function of
finite level whose excursion character is an elliptic parameter is
cuspidal. The idea is that a nonzero constant term along a proper
parabolic subgroup $P=MU$ would produce a parameter $\sigma_M$ of
the Levi subgroup $M$ such that $\sigma$ and the composite
$i\sigma_M$ of $\sigma_M$ with $\widehat M\to\widehat G$ have
conjugate images of Frobenius at almost all places. For a general
reductive group this does not make the two parameters conjugate.
It does make their composites with the adjoint representation of
$\widehat G$ isomorphic, and the spaces of invariants of these two
representations have different dimensions when $\sigma$ is elliptic
and $M$ is proper. The argument uses only the Hecke operators at
unramified places and the classical formula for the constant term
of a convolution (Lemma~\ref{rw:lem:ct-spherical}).

Around this result there are three auxiliary statements, used by
the constructions of \cite{HuII} and
\cite{HuIII}, which deliver their functions with
different amounts of information.
\begin{itemize}
\item Lemma~\ref{fl:lem:faithful-satake-model}: a function known to
satisfy only the Hecke equations of one faithful representation
lies in the spaces of Section~\ref{fl:sec:function-spaces}.
\item Lemma~\ref{fl:lem:hecke-moment-extraction}: from a function
whose pairing with one test function has the right Hecke
eigenvalues, one can extract a function with the right generalized
Hecke character and nonzero pairing.
\item Proposition~\ref{fl:prop:cuspidal-excursion-character}: the
form in which the geometric construction delivers its function, as
a functional on functions with compact support.
\end{itemize}

\subsection{Functions with the Hecke equations of one representation}

Let $u$ be a place and $W$ a finite-dimensional space of
functions stable under the spherical Hecke algebra at $u$. The
joint eigencharacters of the algebra on $W$ correspond, by the
Satake isomorphism, to finitely many points of the dual torus up
to the Weyl group; we call them the \emph{Satake parameters} of
$W$.

\begin{definition}[Unit-valued Satake parameters]
\label{fl:def:unit-satake-support}
The space $W$ has \emph{unit-valued Satake parameters} if every
character of the dual torus takes an $\ell$-adic unit value at
each of its Satake parameters.
\end{definition}

The condition does not depend on the representative modulo the
Weyl group. It does not say that every eigenvalue of a Hecke
operator is a unit: such an eigenvalue is a sum of values of
characters, and can be zero.

\begin{lemma}[From one representation to the whole Hecke algebra]
\label{fl:lem:faithful-satake-model}
Let $r:\widehat G\to\mathrm{GL}(V)$ be a representation with
finite kernel, and $u$ a place outside the level of a smooth
function $h$ of finite level. Let $\mathscr C_r$ be the
subalgebra of the spherical Hecke algebra at $u$ generated by the
operators which correspond to the coefficients of the
characteristic polynomial of $r$ and to the inverse of its
determinant.
\begin{enumerate}
\item If $\mathscr C_rh$ has finite dimension, the orbit of $h$
under the whole spherical Hecke algebra at $u$ has finite
dimension.
\item If moreover, at every joint eigencharacter of $\mathscr C_r$
on $\mathscr C_rh$, the roots of the characteristic polynomial are
$\ell$-adic units, then this orbit has unit-valued Satake
parameters, and it is spanned by a lattice stable under the
integral spherical Hecke algebra.
\item If in addition $h$ is invariant under a central lattice
$\Xi$, it belongs to $\mathcal A_\Xi(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\widehat T$ be the dual torus and
$\mathscr L=k[X^*(\widehat T)]$, so that the spherical Hecke
algebra is $\mathscr H=\mathscr L^{W_G}$. We show that
$\mathscr L$ is integral over $\mathscr C_r$. For a weight $\mu$
of $r$ the monomial $t^\mu$ is a root of the characteristic
polynomial of $r$, a monic polynomial with coefficients in
$\mathscr C_r$; and $t^{-\mu}$ is a root of the reciprocal
polynomial, which becomes monic after multiplication by the
inverse of the determinant. Since the kernel of $r$ is finite,
the weights of $r$ generate a subgroup of finite index in
$X^*(\widehat T)$. So for every $\lambda$ some power of
$t^\lambda$ is a product of monomials $t^{\pm\mu}$, and
$t^\lambda$ is integral over $\mathscr C_r$.

The algebra $\mathscr L$ is finitely generated and integral over
$\mathscr C_r$, hence a finitely generated module over it. The
ring $\mathscr C_r$ is Noetherian, so the submodule $\mathscr H$
is finitely generated as well. If $a_1,\dots,a_s$ are generators,
then $\mathscr Hh=\sum_ja_j\,\mathscr C_rh$ has finite dimension.

(2) At a Satake parameter of $\mathscr Hh$ the values of the
weights of $r$ are roots of the characteristic polynomial at a
joint eigencharacter of $\mathscr C_r$, hence units. Since the
weights generate a subgroup of finite index, a power of the value
of any character is a unit, and so is the value itself.

For the lattice, choose finitely many generators $T_1,\dots,T_m$
of the integral spherical Hecke algebra as an algebra over
$\mathcal O$. Their eigenvalues on $\mathscr Hh$ are sums of
values of characters at the Satake parameters, hence integral. So
the characteristic polynomial of each $T_j$ on $\mathscr Hh$ has
integral coefficients, and by the theorem of Cayley and Hamilton
the algebra generated over the ring of integers by the commuting
operators $T_j$ is spanned by finitely many monomials in them.
The image under this algebra of a finite set which spans
$\mathscr Hh$ is the required lattice.

(3) This follows from (2) and
Lemma~\ref{fl:lem:all-place-stable-lattice}.
\end{proof}

For the functions constructed later, the roots in (2) are
eigenvalues of the image of a Frobenius element under a continuous
parameter, and they are units because the image of the parameter
is compact (Lemma~\ref{fl:lem:parameter-satake-integrality}). This
is where the continuity of the parameter is used.

\subsection{Ellipticity implies cuspidality}

The first lemma keeps track of all excursion operators on a
constant term. It depends on Theorem~\ref{fl:thm:normalized-ct}
and is used only in Section~\ref{fl:sec:eisenstein}.

\begin{lemma}[A cuspidal constant term inherits all relations]
\label{fl:lem:minimal-cuspidal-support}
Let $h\ne0$ be a smooth function of finite level on
$G(F)\backslash G(\mathbb A)$ whose orbit under the spherical
Hecke algebra at one place outside the level has finite dimension
and unit-valued Satake parameters. There are a standard Levi
subgroup $M\subset G$ and a nonzero cuspidal function on $M$
which is a joint eigenfunction of the excursion operators of $M$,
for tuples in the Weil group, with a parameter $\sigma_M$ which is
continuous, semisimple and ramified at finitely many places, such
that
\[
 Bh=0\quad\Longrightarrow\quad \nu_{i\sigma_M}(B)=0
\]
for every polynomial $B$ in excursion operators of $G$ with
tuples in the Weil group. Here
$i:\widehat M\hookrightarrow\widehat G$ is the inclusion, and
$\nu_{i\sigma_M}(B)$ is the value of the polynomial when each
operator $S_e$ is replaced by $\nu_{i\sigma_M}(e)$. If $h$ is not
cuspidal, $M$ can be chosen proper.
\end{lemma}

\begin{proof}
\step{1}{a cuspidal constant term} Among the standard parabolic
subgroups, $G$ included, along which the constant term of $h$ is
not zero, choose one whose Levi subgroup $M$ has minimal
semisimple rank, and let $h_M$ be a nonzero slice of the
normalized constant term. The constant term of $h_M$ along a
proper parabolic subgroup of $M$ is a slice of the constant term
of $h$ along a smaller parabolic subgroup of $G$, which vanishes
by the choice of $M$. So $h_M$ is cuspidal. If $h$ is not
cuspidal, some proper parabolic subgroup has a nonzero constant
term, and $M$ is proper.

\step{2}{a finite spherical orbit} Let $u$ be the place of the
hypothesis. Take the slice at a point of $G(\prod_v\mathcal O_v)$
whose component at $u$ is one; this is possible because $h$ is
invariant under $G(\mathcal O_u)$. If $B$ is a polynomial in Weil
excursion operators of $G$ with $Bh=0$, then $(i^*B)h_M=0$ by
Theorem~\ref{fl:thm:normalized-ct}. Let $J$ be the annihilator in
$\mathscr H_{G,u}$ of the orbit of $h$. By
Lemma~\ref{rw:lem:ct-spherical} the ideal
$\operatorname{Sat}_P(J)\mathscr H_{M,u}$ annihilates $h_M$. Since
$\mathscr H_{G,u}/J$ has finite dimension and $\mathscr H_{M,u}$
is a finitely generated module over $\mathscr H_{G,u}$, the orbit
$\mathscr H_{M,u}h_M$ has finite dimension. Its elements are cusp
forms, and they are annihilated by every $i^*B$ as above, because
spherical Hecke operators commute with Weil excursion operators.
Let $v$ be a joint eigenvector of $\mathscr H_{M,u}$ in this
orbit. Its Satake parameter, taken modulo the Weyl group of $G$,
is one of the Satake parameters of the orbit of $h$. So all
characters of the dual torus take unit values at it.

\step{3}{a central lattice} Let $\Xi$ be the group generated by the
images of the elements $\lambda(\varpi_u)$, $\lambda\in X_*(T_M)$.
It is a central lattice of $M$. The translations by its
elements are spherical Hecke operators, so $\Xi$ acts on $v$
through a character with unit values. The degree maps $\Xi$
isomorphically onto a subgroup of finite index of $X_*(Q_M)$, and
the group of units of the ring of integers of $k$ is divisible. So
there is a point $c$ of $Z(\widehat M)^\circ(k)$, at which all
characters take unit values, such that the character of
$M(\mathbb A)$ attached to $\psi=c^{\deg_F}$ is the inverse of
this character on $\Xi$. The point $c$ is defined over a finite
extension of $\mathbb Q_\ell$, and $n\mapsto c^n$ extends
continuously to $\widehat{\mathbb Z}$. The function
$v'=T_\psi v$ is cuspidal and invariant under $\Xi$. For a
polynomial $R$ in Weil excursion data of $M$ let
$R^{\psi^{-1}}$ be its image under the substitution
$e\mapsto e^{\psi^{-1}}$ of
\eqref{fl:eq:canonical-finite-twist}. That formula gives
$R^{\psi^{-1}}v'=T_\psi Rv$, which is zero for
$R=i^*B$ with $Bh=0$.

\step{4}{a parameter for $M$} By \cite[Theorem~0.1]{VLa18} the
cusp form $v'$, which is invariant under $\Xi$, is a sum of
components indexed by parameters of $M$. Let $\tau$ be the
parameter of a nonzero component. The projections onto the
components commute with the excursion operators, so the operators
$R^{\psi^{-1}}$ of step~3 annihilate this component. On the
summand of $\tau$ the only eigenvalue of $R^{\psi^{-1}}$ is
$\nu_\tau(R^{\psi^{-1}})$, which is therefore zero. Let $w$
be a joint eigenvector of the excursion operators in the summand,
and put $\sigma_M=\tau\psi^{-1}$. This parameter is
continuous, finitely ramified and semisimple, because $\psi$
is a continuous unramified character with values in the centre.
The cusp form $T_{\psi^{-1}}w$ is not zero, and the Weil
excursion operators act on it through $\sigma_M$. For $B$ with
$Bh=0$,
\[
 \nu_{i\sigma_M}(B)=\nu_{\sigma_M}(i^*B)
 =\nu_\tau\bigl((i^*B)^{\psi^{-1}}\bigr)=0.
\]
\end{proof}

\begin{definition}[Generalized excursion character]
\label{fl:def:locally-generalized-weil-label}
A function $h$ has \emph{generalized excursion character}
$\sigma$ \emph{for Weil tuples} if for every excursion datum $e$
with tuple in $W_F^I$ there is an integer $n_e\ge1$ with
\[
 (S_e^{\mathrm{fun}}-\nu_\sigma(e))^{n_e}h=0.
\]
The exponent may depend on $e$.
\end{definition}

\begin{lemma}[A function which is not cuspidal has a parameter in a Levi subgroup]
\label{rw:lem:noncuspidal-levi-parameter}
Let $h$ be a smooth function of finite level and $S$ a finite set
of places containing the level of $h$. For each place $u\notin S$
let $\mathscr A_u$ be a finitely generated subalgebra of the
spherical Hecke algebra $\mathscr H_{G,u}$ over which
$\mathscr H_{G,u}$ is a finitely generated module, and $\chi_u$ a
character of $\mathscr A_u$ such that for every $T\in\mathscr A_u$
some power of $T-\chi_u(T)$ annihilates $h$. Suppose that $h$ is
not cuspidal, and that at one place $u_0\notin S$ every character
of $\mathscr H_{G,u_0}$ which extends $\chi_{u_0}$ is given by a
Satake parameter at which all characters of the dual torus take
$\ell$-adic unit values. Then there are a proper standard Levi
subgroup $M$ of $G$ and a continuous semisimple parameter
$\sigma_M:\Gamma_F\to\widehat M(k)$, unramified outside $S$, such
that for every $u\notin S$ the character of $\mathscr H_{G,u}$
given by the Satake parameter $i\sigma_M(\operatorname{Frob}_u)$
restricts to $\chi_u$ on $\mathscr A_u$.
\end{lemma}

\begin{proof}
The argument is the classical one for automorphic forms: a nonzero
constant term along a parabolic subgroup which is minimal for this
property is cuspidal (step~1), it satisfies the Hecke equations
obtained from those of $h$ by the Satake transform (step~2), and a
cuspidal function has a parameter by the theorem of V.~Lafforgue
(step~5). Steps~3 and~4 are needed because $h$ is not assumed
invariant under a lattice in the centre: they show that the
constant term becomes invariant under such a lattice after a
twist.

\step{1}{a cuspidal constant term} As in step~1 of the proof
of Lemma~\ref{fl:lem:minimal-cuspidal-support}, choose a proper
standard parabolic subgroup $P=MU$ along which the constant term
of $h$ is not zero, with $M$ of minimal semisimple rank, and a
nonzero slice $h_M$ of the normalized constant term, at a point
$g_0\in G(\prod_v\mathcal O_v)$. Since $h$ is invariant under
$G(\mathcal O_u)$ for $u\notin S$, the slice does not depend on the
components of $g_0$ at these places, and we take them equal to
one. The slice is a cuspidal function on $M(F)\backslash M(\mathbb A)$.
If $K_N$ is the level of $h$, then $h_M$ is invariant under
$M(\mathbb A)\cap g_0K_Ng_0^{-1}$, which contains
$M(\mathcal O_u)$ for every $u\notin S$.

\step{2}{its Hecke equations} Let $u\notin S$, $T\in\mathscr A_u$
and $n\ge1$. By Lemma~\ref{rw:lem:ct-spherical} the slice at $g_0$
of the
normalized constant term of $(T-\chi_u(T))^nh$ is
$(\operatorname{Sat}_P(T)-\chi_u(T))^nh_M$. Hence
\begin{equation}\label{rw:eq:levi-hecke-equations}
 \bigl(\operatorname{Sat}_P(T)-\chi_u(T)\bigr)^nh_M=0
 \qquad(T\in\mathscr A_u,\ n\text{ large}).
\end{equation}

\step{3}{a finite-dimensional orbit} Take $u=u_0$. If
$T_1,\dots,T_s$ generate $\mathscr A_{u_0}$ and
$(\operatorname{Sat}_P(T_j)-\chi_{u_0}(T_j))^{n_j}h_M=0$, the
orbit of $h_M$ under $\operatorname{Sat}_P(\mathscr A_{u_0})$ is
spanned by the functions
$\prod_j(\operatorname{Sat}_P(T_j)-\chi_{u_0}(T_j))^{a_j}h_M$ with
$0\le a_j<n_j$. The algebra $\mathscr H_{M,u_0}$ is a finitely
generated module over $\operatorname{Sat}_P(\mathscr H_{G,u_0})$:
in terms of a maximal torus $T$ these are the invariants of $W_M$
and of $W_G$ in the algebra $k[X_*(T)]$, which is a finitely
generated module over its Noetherian subring of invariants of
$W_G$. By hypothesis $\mathscr H_{G,u_0}$ is a finitely generated
module over $\mathscr A_{u_0}$. So the space
\[
 V=\mathscr H_{M,u_0}h_M
\]
has finite dimension. Its elements are cuspidal functions on $M$
of the same level as $h_M$, and they satisfy
\eqref{rw:eq:levi-hecke-equations} at every $u\notin S$, since the
Hecke operators at $u_0$ commute with those at $u$. Let $v\in V$
be a joint eigenvector of $\mathscr H_{M,u_0}$, and
$t\in\widehat T$ its Satake parameter, which is defined up to
$W_M$. By \eqref{rw:eq:levi-hecke-equations} the character of
$\mathscr H_{G,u_0}$ defined by $t$ extends $\chi_{u_0}$, so by
hypothesis all characters of $\widehat T$ take unit values at $t$.

\step{4}{a central lattice and a twist} Let
$T_M=(Z_M^\circ)_{\mathrm{red}}$, and let $\Xi$ be the image in
$C_{T_M}$ of the group of the elements $\lambda(\varpi_{u_0})$,
$\lambda\in X_*(T_M)$, where $\varpi_{u_0}$ is a uniformizer at
$u_0$. The degree maps $\Xi$ isomorphically onto
$d_{u_0}X_*(T_M)$, so $\Xi$ is a central lattice of $M$.
Translation by $\lambda(\varpi_{u_0})$ is the Hecke operator in
$\mathscr H_{M,u_0}$ of the characteristic function of a coset of
$M(\mathcal O_{u_0})$ by a central element, and its Satake
transform is the monomial attached to $\lambda$. Hence $\Xi$ acts
on $v$ by a character $\chi_\Xi$, whose values $\lambda(t)$ are units
of the ring of integers $\mathcal O_k$ of $k$.

Put $Q_M=M/M_{\mathrm{der}}$, a split torus with dual torus
$Z(\widehat M)^\circ$, and let
$\deg_M:M(\mathbb A)\to X_*(Q_M)$ be the degree, defined as for
$T_G$ in Section~\ref{fl:app:conventions}. Since $T_M\to Q_M$ is
an isogeny, $\deg_M$ maps $\Xi$ isomorphically onto a subgroup of
finite index. The group $\mathcal O_k^\times$ is divisible, so
$\chi_\Xi$ extends to a homomorphism
$c:X_*(Q_M)\to\mathcal O_k^\times$, that is, to a point $c$ of
$Z(\widehat M)^\circ$ at which all characters take unit values.
It is defined over a finite extension of $\mathbb Q_\ell$. Let
$\chi_c=c\circ\deg_M$. It is a character of
$M(F)\backslash M(\mathbb A)$, trivial on $M(\mathcal O_u)$ for
all $u$, and $v'=\chi_c^{-1}v$ is a nonzero cuspidal function of
finite level, invariant under $\Xi$. By Harder's theorem
\cite[Chapter~I, \S5.3, p.~104]{Morris1982} its support is compact
modulo $\Xi$.

\step{5}{a parameter of $M$} By \cite[Theorem~0.1]{VLa18},
applied to $M$ and $\Xi$, the space of cuspidal functions of the
level of $v'$ which are invariant under $\Xi$ is the direct sum of
subspaces $\mathfrak H_\tau$ indexed by continuous semisimple
parameters $\tau$ of $M$, unramified outside $S$. The projections
onto the summands are polynomials in excursion operators, which
commute with the Hecke operators. For $u\notin S$ every
$T\in\mathscr H_{M,u}$ has on $\mathfrak H_\tau$ the single
eigenvalue $\widehat T(\tau(\operatorname{Frob}_u))$, where
$\widehat T$ denotes the Satake transform of $T$, a function on
$\widehat T/W_M$. Let $w\ne0$ be the component of $v'$ in one of
the spaces $\mathfrak H_\tau$.

For $f\in\mathscr H_{M,u}$ and a function $\phi$ on
$M(\mathbb A)$ the definition of $T_f$ gives
$T_f(\chi_c^{-1}\phi)=\chi_c^{-1}\,T_{\chi_c^{-1}f}\phi$. So
\eqref{rw:eq:levi-hecke-equations}, which holds for $v$, gives
\[
 \bigl(T_{\chi_c\operatorname{Sat}_P(T)}-\chi_u(T)\bigr)^nv'=0
 \qquad(u\notin S,\ T\in\mathscr A_u,\ n\text{ large}),
\]
and the same holds for $w$. Comparing with the eigenvalue on
$\mathfrak H_\tau$ we find
\begin{equation}\label{rw:eq:twisted-satake-values}
 \chi_u(T)=\widehat{\chi_c\operatorname{Sat}_P(T)}
            \bigl(\tau(\operatorname{Frob}_u)\bigr)
 \qquad(u\notin S,\ T\in\mathscr A_u).
\end{equation}
Multiplication by $\chi_c$ on $\mathscr H_{M,u}$ corresponds under
the Satake isomorphism to a translation of the dual torus. Indeed,
the Satake transform of a function supported on the double coset
of $\lambda(\varpi_u)$ is a combination of monomials, the exponents
of which all have the image $\bar\lambda$ of $\lambda$ in
$X_*(Q_M)$; and on this double coset $\chi_c$ is equal to
$c(d_u\bar\lambda)=\bar\lambda(c^{d_u})$. So the Satake transform of
$\chi_cf$ is the translate by $c^{d_u}$ of that of $f$. Moreover
the Satake
transform of $\operatorname{Sat}_P(T)$ is that of $T$, regarded as
a function on $\widehat T/W_M$. So the right-hand side of
\eqref{rw:eq:twisted-satake-values} is the value of the Satake
transform of $T$ at
$c^{d_u}\tau(\operatorname{Frob}_u)$.

Recall that a geometric Frobenius element at $u$ has degree
$\deg_F(\operatorname{Frob}_u)=-d_u$. Since $c$ lies in a compact
subgroup of $Z(\widehat M)^\circ(k)$, the homomorphism
$\gamma\mapsto c^{-\deg_F(\gamma)}$ is defined and continuous,
and
\[
 \sigma_M(\gamma)=\tau(\gamma)\,c^{-\deg_F(\gamma)}
\]
is a continuous parameter of $M$, unramified outside $S$. It is
semisimple: the Zariski closures of the images of $\tau$ and of
$\sigma_M$ have the same image in
$\widehat M/Z(\widehat M)^\circ$, and a closed subgroup of
$\widehat M$ whose image there has reductive identity component
has reductive identity component itself. Finally
$\sigma_M(\operatorname{Frob}_u)
=c^{d_u}\tau(\operatorname{Frob}_u)$, so
\eqref{rw:eq:twisted-satake-values} is the assertion.
\end{proof}

\begin{proposition}[Ellipticity implies cuspidality]
\label{fl:prop:full-label-cuspidality}
Let $\sigma:\Gamma_F\to\widehat G(k)$ be a continuous semisimple
elliptic parameter, and let $h$ be a smooth function of finite
level with generalized excursion character $\sigma$ for Weil
tuples. Then $h$ is cuspidal. If $h$ is invariant under a central
lattice, its support is compact modulo this lattice.

More generally, let $S$ be a finite set of places containing the
level of $h$ and the places where $\sigma$ is ramified, and for
$u\notin S$ let $\chi_u$ be the character of $\mathscr H_{G,u}$
given by the Satake parameter $\sigma(\operatorname{Frob}_u)$. If
for every $u\notin S$ and every $T\in\mathscr H_{G,u}$ some power
of $T-\chi_u(T)$ annihilates $h$, then $h$ is cuspidal.
\end{proposition}

\begin{proof}
We prove the second assertion first. The Hecke operators give only
the conjugacy classes of the Frobenius elements, and the point is
that this suffices: it determines the composite of a parameter
with the adjoint representation, and the invariants of this
representation detect ellipticity.

Suppose that $h$ is not cuspidal. At every $u\notin S$ the
Satake parameter $\sigma(\operatorname{Frob}_u)$ is unit-valued,
because $\sigma$ is continuous
(Lemma~\ref{fl:lem:parameter-satake-integrality}). So
Lemma~\ref{rw:lem:noncuspidal-levi-parameter} applies, with
$\mathscr A_u=\mathscr H_{G,u}$,
and gives $M$ and $\sigma_M$. For $u\notin S$ the semisimple parts
of $\sigma(\operatorname{Frob}_u)$ and of
$i\sigma_M(\operatorname{Frob}_u)$ define the same character of
$\mathscr H_{G,u}$; so they are conjugate in $\widehat G$, and
have the same trace in the adjoint representation of $\widehat G$
on its Lie algebra $\widehat{\mathfrak g}$. The two
representations
\[
 \operatorname{Ad}\circ\sigma,\qquad
 \operatorname{Ad}\circ i\sigma_M
\]
of $\Gamma_F$ on $\widehat{\mathfrak g}$ are continuous and
unramified outside $S$, so by the theorem of Chebotarev their
characters are equal. Both are semisimple, because the identity
components of the Zariski closures of the images of $\sigma$ and
of $i\sigma_M$ are reductive and $k$ has characteristic zero. So
they are isomorphic, and their spaces of invariants have the same
dimension. The invariants of the first form the Lie algebra of the
centralizer of the image of $\sigma$, whose dimension is
$\dim Z(\widehat G)$ because $\sigma$ is elliptic. The invariants
of the second contain the Lie algebra of $Z(\widehat M)^\circ$,
and $\dim Z(\widehat M)>\dim Z(\widehat G)$ because $M$ is proper.
This is a contradiction. So $h$ is cuspidal.

Let now $h$ have generalized excursion character $\sigma$ for Weil
tuples, and let $S$ be the set of places where $h$ or $\sigma$ is
ramified. For $u\notin S$ every element $T$ of $\mathscr H_{G,u}$
is a linear combination $\sum_ja_jS_{e_j}$ of excursion operators
with tuples in the Weil group, and
$\sum_ja_j\nu_\sigma(e_j)=\chi_u(T)$
(Proposition~\ref{fl:prop:canonical-compact}(3)). These operators
commute, and $(S_{e_j}-\nu_\sigma(e_j))^{n_j}h=0$; expanding the
power of $T-\chi_u(T)=\sum_ja_j(S_{e_j}-\nu_\sigma(e_j))$ with
exponent $\sum_jn_j$ shows that it annihilates $h$. So the
hypothesis of the second assertion holds, and $h$ is cuspidal. The
assertion on the support is the theorem of Harder quoted above.
\end{proof}

\begin{remark}
Equality of Satake parameters at the unramified places gives only
local conjugacy of $\sigma$ and $i\sigma_M$, which for a general
reductive group is weaker than conjugacy. The proof does not need
more: local conjugacy already determines the composite with every
representation of $\widehat G$ up to isomorphism, and the adjoint
representation detects ellipticity. Identifying the parameter of a
cuspidal function is a different matter, and uses the excursion
operators of all tuples: in \cite{HuII} through
Proposition~\ref{fl:prop:cuspidal-excursion-character}, and in
\cite{HuIII} through
Proposition~\xref{III}{fl:prop:prelim-full-parameter}.
Lemma~\ref{rw:lem:noncuspidal-levi-parameter} is
stated for a subalgebra $\mathscr A_u$ because the construction of
\cite{HuIII} controls only the Hecke operators of
the standard representation.
\end{remark}

\subsection{Extracting a function from one pairing}
\label{fl:sec:hecke-moment-extraction}

\begin{lemma}[Extraction from a pairing]
\label{fl:lem:hecke-moment-extraction}
Fix a level $K$ and a central lattice $\Xi$, and let
$\mathscr H^{\mathrm{good}}$ be the algebra generated by the
spherical Hecke algebras at the places outside the level. Let $v$
be a function on $G(F)\backslash G(\mathbb A)/K\Xi$, let $c$ be a
function with compact support on the same set, and let
$\eta:\mathscr H^{\mathrm{good}}\to k$ be a character, such that
\[
 [c,Tv]=\eta(T)[c,v]\quad(T\in\mathscr H^{\mathrm{good}}),
 \qquad [c,v]\ne0.
\]
Then there is a function $h$ on the same set with $[c,h]\ne0$
which is annihilated by a power of a maximal ideal of the
spherical Hecke algebra at one place and by a power of
$T-\eta(T)$ for every $T\in\mathscr H^{\mathrm{good}}$. It is an
automorphic form. If the Satake parameter of $\eta$ at
that place is unit-valued, $h$ belongs to $\mathcal A_\Xi(G)$.
\end{lemma}

\begin{proof}
Let $C$ be the space of functions with compact support on
$G(F)\backslash G(\mathbb A)/K\Xi$ with values in $k$, let $u$ be
a place outside the level and
$\mathscr H=\mathscr H_{G,u,k}$.

\step{1}{a finite algebra} By
Proposition~\ref{fl:prop:classical-one-place-finiteness}, $C$ is
a finitely generated module over $\mathscr H$. Let $A$ be the
image of $\mathscr H^{\mathrm{good}}$ in
$\operatorname{End}_{\mathscr H}(C)$. Evaluation on a finite set
of generators embeds $\operatorname{End}_{\mathscr H}(C)$ into a
finite sum of copies of $C$; so $A$ is a finitely generated
module over the Noetherian ring $\mathscr H$.

\step{2}{a maximal ideal} Write $L_v(d)=[d,v]$ for $d\in C$ and
$\eta^\star(T)=\eta(T^\star)$. Transposing the hypothesis we get
\[
 L_v(Tc)=\eta^\star(T)L_v(c),\qquad T\in\mathscr H^{\mathrm{good}}.
\]
Since $L_v(c)\ne0$, the character $\eta^\star$ vanishes on the
operators which act by zero on $C$. So it is a character of $A$;
let $\mathfrak m$ be its kernel. The image of $c$ in the
localization $C_{\mathfrak m}$ is not zero: otherwise $sc=0$ for
some $s\notin\mathfrak m$, while
$L_v(sc)=\eta^\star(s)L_v(c)\ne0$.

\step{3}{a finite quotient} The ideal
$\mathfrak j=\mathfrak m\cap\mathscr H$ is maximal, because $A$
is integral over the image of $\mathscr H$. By the intersection
theorem of Krull, applied to the finitely generated module
$C_{\mathfrak m}$ over the Noetherian local ring
$A_{\mathfrak m}$, there is an $n$ such that the image of $c$ is
not in $\mathfrak j^nC_{\mathfrak m}$. The space
$C/\mathfrak j^nC$ has finite dimension and is a module over the
Artinian ring $A/\mathfrak j^nA$, which is a product of local
rings; the factor attached to $\mathfrak m$ cuts out the direct
summand $C_{\mathfrak m}/\mathfrak j^nC_{\mathfrak m}$. Choose a
linear form on this summand which does not vanish on the image of
$c$, and extend it by zero on the other summands. On the summand
every $T-\eta^\star(T)$ is nilpotent, so the linear form is
annihilated by a power of the transpose of $T-\eta^\star(T)$.

\step{4}{the function} By the pairing, the linear form is
$d\mapsto[d,h]$ for a function $h$. Then $[c,h]\ne0$; the
function $h$ is annihilated by the ideal $(\mathfrak j^n)^\star$
of $\mathscr H$; and it is annihilated by a power of $T-\eta(T)$
for every $T\in\mathscr H^{\mathrm{good}}$. Its orbit under
$\mathscr H$ has finite dimension, so it is an
automorphic form by
Proposition~\ref{fl:prop:one-place-automorphicity}. The only
Satake parameter of this orbit is that of $\eta$ at $u$; if it is
unit-valued, the orbit is spanned by a stable lattice as in the
proof of Lemma~\ref{fl:lem:faithful-satake-model}(2), and
$h\in\mathcal A_\Xi(G)$ by
Lemma~\ref{fl:lem:all-place-stable-lattice}.
\end{proof}

\begin{remark}
The power $\mathfrak j^n$ cannot be replaced by $\mathfrak j$. For
$C=k[t]$ and $c=t$, the functional with value $1$ on $t$ and $0$ on
the other monomials satisfies the hypothesis for the character
$t\mapsto0$, but $c$ vanishes in $C/tC$; it survives in $C/t^2C$.
\end{remark}

\subsection{The form used by the geometric construction}
\label{fl:sec:arithmetic-excursion}

The geometric construction of \cite{HuII} produces
a function $\varphi$ and proves an eigenvalue equation for the
functional $c\mapsto[c,\varphi]$ on functions with compact support.
Transposing this equation into one for $\varphi$ itself introduces
the Chevalley involution, by \eqref{fl:eq:chevalley-functional}.
The following proposition records the outcome.

\begin{proposition}[From a functional to a cusp form]
\label{fl:prop:cuspidal-excursion-character}
Let $G/F$ be split semisimple, let $N$ be a level, and let
$\varphi\ne0$ be a function on
$\operatorname{Bun}_{G,N}(\mathbb F_q)$. Let
$\sigma_{\mathrm{coeff}}:\pi_1(X-\operatorname{supp}N)\to\widehat G(k)$
be continuous, semisimple and elliptic. Suppose that the linear
form $L_\varphi=[\ ,\varphi]$ on functions with compact support
satisfies
\begin{equation}\label{fl:eq:functional-excursion}
 L_\varphi S_e=\nu_{\sigma_{\mathrm{coeff}}}(e)L_\varphi
\end{equation}
for every excursion datum $e$ with tuple in the Weil group. Then
$\varphi$ is cuspidal with compact support, and
\[
 S^{\mathrm{fun}}_{I,f,\boldsymbol\gamma}\varphi
  =f\bigl(((\vartheta_G\sigma_{\mathrm{coeff}})(\gamma_i))_{i\in I}\bigr)
      \varphi
 \qquad\text{for all }\boldsymbol\gamma\in\Gamma_F^I .
\]
\end{proposition}

\begin{proof}
For a function $c$ with compact support and a tuple in the Weil
group, \eqref{fl:eq:function-action} and
\eqref{fl:eq:chevalley-functional} give
\[
 [c,S_e^{\mathrm{fun}}\varphi]
   =[S_{e^\star}c,\varphi]
   =\nu_{\sigma_{\mathrm{coeff}}}(e^\star)[c,\varphi]
   =\nu_{\vartheta_G\sigma_{\mathrm{coeff}}}(e)[c,\varphi].
\]
Taking for $c$ the characteristic functions of points, whose
weights in the pairing are not zero, we get
$S_e^{\mathrm{fun}}\varphi
=\nu_{\vartheta_G\sigma_{\mathrm{coeff}}}(e)\varphi$. The
parameter $\vartheta_G\sigma_{\mathrm{coeff}}$ is continuous,
finitely ramified, semisimple and elliptic, like
$\sigma_{\mathrm{coeff}}$. So $\varphi$ is cuspidal by
Proposition~\ref{fl:prop:full-label-cuspidality}, with compact
support because $G$ is semisimple, and the equations hold for all
Galois tuples by Corollary~\ref{fl:cor:weil-to-galois-nonzero}.
The level is $N$ throughout.
\end{proof}

\subsection{The Chevalley involution and excursion summands}

The parameters $\sigma$ and $\vartheta_G\sigma$ play symmetric
roles for the existence of cusp forms. On the spaces of cusp forms
invariant under a central lattice this is the transposition formula of W.-W.~Li
\cite[Lemma~5.3.3 and Proposition~5.3.4]{Li19}.

\begin{lemma}[Duality of excursion summands]
\label{rw:lem:chevalley-dual-summand}
Let $N$ be a level, $\Xi$ a central lattice, and
$C^{\mathrm{cusp}}$ the space of cusp forms of level $N$
invariant under $\Xi$, with values in $k$.
\begin{enumerate}
\item The pairing $[\ ,\ ]$ of
$Y_{N,\Xi}=G(F)\backslash G(\mathbb A)/K_N\Xi$ is nondegenerate
on $C^{\mathrm{cusp}}$.
\item For all excursion data $e$ with tuples in $\Gamma_F^I$ and
all $c,h\in C^{\mathrm{cusp}}$,
$[S_ec,h]=[c,S_{e^\star}h]$.
\item The pairing identifies the excursion summand of
$\vartheta_G\sigma$ in $C^{\mathrm{cusp}}$ with the dual of the
excursion summand of $\sigma$. In particular one is zero if and
only if the other is.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Harder's theorem the cusp forms of level $N$ invariant
under $\Xi$ are supported on a finite subset $Y_0$ of
$Y_{N,\Xi}$. For a function of level $N$ the constant term at a
point is a finite sum of values of the function with positive
rational coefficients, if the Haar measures are chosen so that
open compact subgroups have rational volumes. So
$C^{\mathrm{cusp}}$ is the space of solutions in $k^{Y_0}$ of a
system of linear equations with rational coefficients, and it is
spanned by the space $C^{\mathrm{cusp}}_{\mathbb Q}$ of solutions
with rational values. The weights $w_N(y)$ of the pairing are
positive rational numbers, so the pairing is positive definite on
$C^{\mathrm{cusp}}_{\mathbb Q}$. Hence it is nondegenerate on
$C^{\mathrm{cusp}}_{\mathbb Q}$ and on
$C^{\mathrm{cusp}}=C^{\mathrm{cusp}}_{\mathbb Q}\otimes k$.

(2) The pairing with the weights $1/|\operatorname{Aut}(y)|$ is
the pairing by integration for the measure which gives $K_N$ the
volume one, as in \cite[Remark~2.2.3]{Li19}. Dividing by the
lattice does not change the stabilizers: the lattice acts freely on
the adelic double quotient, because the degree, with values in
$X_*(Q_G)$, is injective on it. The identity for all Galois tuples
is then \cite[Lemma~5.3.3]{Li19}, with
$e^\star=(I,f^\dagger,\boldsymbol\gamma^{-1})$.

(3) Let $V_\nu$ and $V_{\nu'}$ be the generalized eigenspaces in
$C^{\mathrm{cusp}}$ of two characters of the algebra generated by
the excursion operators. Suppose that $\nu(e)\ne\nu'(e^\star)$
for some $e$. Then $S_{e^\star}-\nu(e)$ is invertible on
$V_{\nu'}$, while a power of $S_e-\nu(e)$ annihilates $V_\nu$; by
(2), $[V_\nu,V_{\nu'}]=0$. Since $C^{\mathrm{cusp}}$ is the
direct sum of the generalized eigenspaces, (1) shows that the
pairing between $V_\nu$ and $V_{\nu'}$ is perfect when
$\nu'(e^\star)=\nu(e)$ for all $e$. For $\nu=\nu_\sigma$ this
character $\nu'$ is $\nu_{\vartheta_G\sigma}$, because
$\nu_\sigma(e^\star)=\nu_{\vartheta_G\sigma}(e)$
by \eqref{fl:eq:chevalley-functional}.
\end{proof}

\section{Irreducible constituents and nonzero Whittaker functionals}
\label{fl:sec:unitary-extraction}

The constructions of \cite{HuIII} give spaces of
cusp forms stable under right translation, together with a
Whittaker functional that does not vanish on them. To state results
about generic representations we must pass to an irreducible
subrepresentation on which the functional is still nonzero. This
short section provides the tool: such spaces are semisimple, because
they are admissible and carry an invariant inner product after the
coefficients are transported to $\mathbb C$.

Fix an isomorphism of fields $\iota:k\xrightarrow{\sim}\mathbb C$
which maps $q^{1/2}$ to the positive square root of $q$.
We use it to transport functions and representations; algebraic
identities are preserved. Let $\Xi$ be a central lattice. A
cusp form of a given level which is invariant under $\Xi$ has
compact support modulo $\Xi$: its support is compact modulo the
centre \cite[Chapter~I, Proposition~5.3]{Morris1982}, and the
quotient of the adelic points of the centre by its rational points
and by $\Xi$ is compact. So the cusp forms invariant under $\Xi$
are square integrable on $G(F)\backslash G(\mathbb A)/\Xi$, and
right translation, which commutes with $\Xi$, is unitary on them.
At a fixed level they form a space of finite dimension
\cite[Theorem~0.1]{VLa18}. So every space of cusp forms invariant
under $\Xi$ which is stable under right translation is an
admissible subspace of the smooth vectors of a unitary
representation. No character of the centre is fixed here: when the
centre of $G$ is not connected, a space of this kind can contain
several of them.

The lemma below is a statement about smooth representations. After
it has been applied, an irreducible subrepresentation and a
functional which does not vanish on it are transported back to
$k$. The excursion operators commute with this transport. A given
vector lies in a finite-dimensional space of functions of fixed
level, so it is defined over a finite extension of the field of
coefficients already in use.

\begin{lemma}[Admissible subspaces of unitary representations]
\label{fl:lem:unitary-admissible-semisimplicity}
Let $\mathcal H$ be a unitary representation of a totally
disconnected locally compact group on a Hilbert space, and $V$ a
subspace of smooth vectors which is stable under the group and
admissible. Then $V$ is a semisimple representation. Every vector
of $V$ lies in a finite sum of irreducible subrepresentations,
and a linear form which does not vanish on the vector does not
vanish on one of them.
\end{lemma}

\begin{proof}
Let $U\subset V$ be a subrepresentation and $\overline U$ its
closure in $\mathcal H$. For a compact open subgroup $K$, the
average over $K$ is a continuous projection of $\mathcal H$ onto
the vectors fixed by $K$. It maps a sequence in $U$ converging to
a vector of $(\overline U)^K$ to a sequence in $U^K$ with the
same limit. Hence
\[
 (\overline U)^K=\overline{U^K}=U^K ,
\]
the last equality because $U^K$ has finite dimension, by
admissibility, and is therefore closed.

Since the representation is unitary, $\overline U$ and its
orthogonal complement are stable under the group, and the
orthogonal projection onto $\overline U$ commutes with the group.
It maps $V^K$ into $(\overline U)^K=U^K$. Every vector of $V$ is
fixed by some $K$, so the projection maps $V$ onto $U$. Thus
every subrepresentation of $V$ is a direct summand, and $V$ is
semisimple. The subrepresentation generated by one vector is
semisimple and finitely generated, hence a finite sum of
irreducible subrepresentations. A linear form which vanishes on
all of them vanishes on the vector.
\end{proof}

\begin{remark}
Admissibility is used in the equality $(\overline U)^K=U^K$. Without
it, orthogonal projection would only map $V$ to the closure of $U$,
and the algebraic statement would not follow.
\end{remark}

\begin{proposition}[Images of restricted tensor products]
\label{fl:prop:restricted-tensor-unitary-image}
Let $G/F$ be split connected reductive. For every place $v$ let
$V_v$ be a smooth admissible complex representation of $G(F_v)$
of finite length whose largest semisimple quotient $W_v$ is
irreducible, and let $\mathcal T=\bigotimes'_vV_v$ be the
restricted tensor product with respect to vectors which, for
almost all $v$, are fixed by $G(\mathcal O_v)$ and have nonzero
image in $W_v$. Let
\[
 T:\mathcal T\longrightarrow\mathcal H^\infty
\]
be a nonzero $G(\mathbb A)$-equivariant map into the smooth
vectors of a unitary representation $\mathcal H$ of
$G(\mathbb A)$. Then the image of $T$ is irreducible and
isomorphic to $\bigotimes'_vW_v$.
\end{proposition}

\begin{proof}
Fix a place $v$ and a pure tensor $w$ in the restricted tensor
product of the $V_{v'}$ with $v'\ne v$. The map
$x\mapsto T(x\otimes w)$ from $V_v$ to $\mathcal H^\infty$
commutes with $G(F_v)$. Its image is admissible: taking the
vectors fixed by a compact open subgroup is an exact functor on
smooth complex representations, by averaging over the subgroup.
The image is a subrepresentation of the restriction of
$\mathcal H$ to $G(F_v)$. By
Lemma~\ref{fl:lem:unitary-admissible-semisimplicity}
the image is semisimple, so the map factors through $W_v$. This
holds for all $v$ and $w$. Therefore $T$ vanishes on the sum of
the subspaces obtained by replacing one factor $V_v$ by the
kernel of $V_v\to W_v$. The quotient of $\mathcal T$ by this sum
is $\bigotimes'_vW_v$: this is clear for finite tensor products,
and the restricted tensor product is their union.

The representation $\bigotimes'_vW_v$ is irreducible, as a
restricted tensor product of irreducible admissible
representations. So the nonzero map which $T$ induces on it is
injective.
\end{proof}

\section{Passing to isogenous groups while preserving the parameter}
\label{fl:sec:arithmetic-central}

The papers \cite{HuII} and \cite{HuIII} realize
parameters for simply connected groups. This section transfers the
result to the other groups with the same root system: to a quotient
$G=H_0/C$ of a semisimple group by a finite central subgroup
(Theorem~\ref{fl:thm:arithmetic-central-bridge}), and from the
derived group of a reductive group to the group itself
(Lemma~\ref{fl:lem:derived-extension}). As a consequence
Theorem~\ref{fl:thm:semisimple-elliptic} reduces to simply connected
simple groups (Corollary~\ref{fl:cor:simple-group-reduction}).

The difficulty is the following. Let
$\mathsf a:\widehat G\to\widehat{H_0}$ be the isogeny dual to
$H_0\to G$. A parameter $\sigma$ of $G$ determines the parameter
$\mathsf a\sigma$ of $H_0$, but several parameters of $G$ can have
the same image, and a cusp form on $H_0$ with parameter
$\mathsf a\sigma$ does not single one of them out. The proof
proceeds in three steps: embed $H_0$ in a group
$G^{\mathrm{env}}$ which maps onto $G$ with kernel a central
torus;
extend the cusp form to $G^{\mathrm{env}}$ and twist it by a
character so that its parameter is the prescribed one; and descend
to $G$. That the descended form has parameter $\sigma$, and not
only a parameter with the same image under $\mathsf a$, rests on
the surjectivity of a restriction map between rings of invariant
functions (Lemma~\ref{fl:lem:central-envelope-invariants}).

All groups in this section are split. For a parameter $\sigma$ we
write $\mathcal A_{\mathrm{cusp}}(G)_\sigma$ for the excursion
summand of $\sigma$ in the space of cusp forms on
$G(F)\backslash G(\mathbb A)$; functions on this set of a given
level are identified with functions on the points of the stack of
bundles with level structure as in \cite[Remark~8.21]{VLa18}. The
cusp forms of a given level which are invariant under a given
central lattice form a space of finite dimension
\cite[Theorems~0.1 and 12.3]{VLa18}. We use the notation
$T_G$, $Q_G$, $\alpha_G$, $\beta_G$ of
\eqref{fl:eq:two-central-maps}, and write $\pi_a:G\to Q_G$ for
the quotient map. For a homomorphism
$\psi:\Gamma_F\to Z(\widehat G)^\circ=\widehat Q_G$ which
has finite image or is of the form $c^{\deg_F}$, let
$\chi_\psi=\operatorname{CFT}_{Q_G}(\psi)$, normalized
as in Section~\ref{fl:sec:parameters-parameters}. As in
Proposition~\ref{fl:prop:compact-central-twists}, $T_\psi$
is the multiplication by this character:
\begin{equation}\label{fl:eq:central-twist-operator}
 (T_\psi h)(g)=\chi_\psi(\pi_a(g))h(g).
\end{equation}

\subsection{Functoriality and descent of all invariant functions}

\begin{lemma}[Pullback along a central map]
\label{fl:lem:arithmetic-central-pullback}
Let $v:G_1\to G_2$ be a homomorphism whose image is normal and
whose kernel is central, as a group scheme, and let
$\widehat v:\widehat G_2\to\widehat G_1$ be the dual
homomorphism. For compatible levels and central lattices,
\[
 v^*\mathcal A_{\mathrm{cusp}}(G_2)_\sigma
 \subseteq
 \mathcal A_{\mathrm{cusp}}(G_1)_{\widehat v\sigma}.
\]
The kernel of $v$ is not assumed to be smooth. The map $v^*$
commutes with right translations.
\end{lemma}

\begin{proof}
\step{1}{cuspidality} Let $P_1=P_{G_1}(\lambda)$ be the
parabolic subgroup of $G_1$ defined by a cocharacter $\lambda$,
and $P_2=P_{G_2}(v\lambda)$. Since the kernel of $v$ is central,
$v$ maps each root subgroup of $G_1$ isomorphically onto a root
subgroup of $G_2$. Since the image of $v$ is normal, the other
roots of $G_2$ belong to simple factors which commute with the
image, and they are orthogonal to $v\lambda$. So $v$ maps the
unipotent radical of $P_1$ isomorphically onto that of $P_2$,
and $P_2$ is proper if $P_1$ is. Consequently the constant term
of $v^*h$ along $P_1$ is the pullback of the constant term of
$h$ along $P_2$, and $v^*$ preserves cusp forms.

\step{2}{excursion operators} For every function $f$ on
$\widehat G_1^I$ invariant under the diagonal translations,
\[
 S^{G_1}_{I,f,\boldsymbol\gamma}v^*
 =
 v^*S^{G_2}_{I,f\circ\widehat v^{\,I},
                 \boldsymbol\gamma}
\]
by \cite[Proposition~12.5]{VLa18}, where the corresponding
morphism of stacks of shtukas is shown to be compatible with
creation, with the action of the Galois groups and with
annihilation. By the comparison of roots in step~1, the
Schubert varieties which correspond have the same dimension, so
the Satake sheaves have the same normalization. For a central isogeny
$v$ and a coweight $\lambda$ of $G_1$, the map from the reduced
Schubert variety of $\lambda$ to that of $v\lambda$ is a finite
universal homeomorphism. To see this, work over an algebraically
closed extension of the residue field. The two positive loop
groups have the same root subgroups, and each is generated by its
root subgroups and by the integral points of the split torus. The
torus fixes the point of the coweight and normalizes the root
subgroups, so the map is surjective on the open orbits. It is
injective on geometric points: $v$ is finite, so a loop of $G_1$
whose image in $G$ is integral is integral. On the closures of the
orbits the map is proper with dense image, hence surjective; being
proper and injective on geometric points, it is finite and
radicial. The \'etale site is invariant under such a map, so the
intersection complexes correspond, with the same dimensions and
twists. For the simply connected cover this map is discussed in
\cite[Introduction, (1.1)]{HLRNormality}.

It follows that $v^*$ transforms a polynomial in the operators
$S^{G_2}_e-\nu_\sigma(e)$ into the corresponding polynomial in
the operators $S^{G_1}_{e'}-\nu_{\widehat v\sigma}(e')$, which
gives the inclusion. The compatibility with right translations
is \cite[Remark~12.4]{VLa18}.
\end{proof}

\begin{proposition}[Products]
\label{fl:prop:cuspidal-products}
If the parameters $\sigma_j$ have nonzero cuspidal excursion
summands on the groups $G_j$, the parameter $\prod_j\sigma_j$ has
a nonzero cuspidal excursion summand on $\prod_jG_j$.
\end{proposition}

\begin{proof}
A product of nonzero cusp forms on the factors is a nonzero cusp
form on the product. For a given set of legs, the stack of
shtukas of the product is the fibre product of the stacks of
shtukas of the factors over the space of the legs, and for an
exterior tensor product of representations the complex of
coefficients is the exterior product of those of the factors. By
the K\"unneth formula for direct images with compact supports,
the creation maps, the action of the Galois groups and the
annihilation maps are, on the tensor product of the parts of
degree zero, the tensor products of the corresponding maps for the
factors. Only these parts enter an excursion operator: creation
starts in degree zero on each factor, and the three operations
preserve the degree on each factor. A function on
$\prod_j\widehat G_j^I$ invariant under the diagonal translations
is a sum of products of such functions on the factors, so every
excursion operator of the product is a sum of tensor products of
excursion operators of the factors. On the tensor product of the
excursion summands of the $\sigma_j$ it is therefore the sum of
the scalar $\nu_{\prod\sigma_j}(e)$ and of a nilpotent operator.
No condition on the images of the $\sigma_j$ is needed.
\end{proof}

\begin{lemma}[Invariant functions restrict surjectively]
\label{fl:lem:central-envelope-invariants}
Let $H\hookrightarrow H^{\mathrm{env}}$ be a closed immersion of
reductive groups over $k$ such that
$H^{\mathrm{env}}=Z(H^{\mathrm{env}})^\circ H$.
For every $m\ge0$ the restriction map
\[
 k[(H^{\mathrm{env}})^m]^{H^{\mathrm{env}}}
       \longrightarrow k[H^m]^H
\]
between the rings of functions invariant under simultaneous
conjugation is surjective.
\end{lemma}

\begin{proof}
The restriction $k[(H^{\mathrm{env}})^m]\to k[H^m]$ is surjective,
and it commutes with conjugation by $H^{\mathrm{env}}$, which
normalizes $H$. A reductive group in characteristic zero is
linearly reductive, so the map remains surjective on invariants
of $H^{\mathrm{env}}$. The centre of $H^{\mathrm{env}}$ acts
trivially on $H^m$, so the invariants of $H^{\mathrm{env}}$ in
$k[H^m]$ are the invariants of $H$.
\end{proof}

\begin{lemma}[Descent along a quotient by a central torus]
\label{fl:lem:cuspidal-central-quotient}
Let $\pi_c:G^{\mathrm{env}}\to G$ be the quotient by a split
central torus $\mathsf T$, and
$\widehat{\pi_c}:\widehat G\to\widehat{G^{\mathrm{env}}}$ the
dual homomorphism. Every cusp form on $G^{\mathrm{env}}$ which is
invariant under $\mathsf T(\mathbb A)$ and under a central
lattice, and lies in the excursion summand of
$\widehat{\pi_c}\sigma$, is the pullback of a cusp form on $G$,
invariant under a central lattice, in the excursion summand
of $\sigma$. Joint
eigenfunctions correspond to joint eigenfunctions, the values of
Whittaker functionals are the same, and irreducible cuspidal
subrepresentations correspond to each other.
\end{lemma}

\begin{proof}
By Hilbert's Theorem~90 the map $\pi_c$ is surjective on points
with values in $F$ and in the fields $F_v$. At all but
finitely many places the exact sequence extends to the split models
over $\mathcal O_v$, and it is surjective on points with values in
$\mathcal O_v$ because $\operatorname{Pic}(\mathcal O_v)=0$. Hence
$G^{\mathrm{env}}(\mathbb A)\to G(\mathbb A)$ is surjective with
kernel $\mathsf T(\mathbb A)$. So $\pi_c^*$ is a bijection from
functions on $G(F)\backslash G(\mathbb A)$ to functions on
$G^{\mathrm{env}}(F)\backslash G^{\mathrm{env}}(\mathbb A)$
invariant under $\mathsf T(\mathbb A)$. The unipotent radicals of
corresponding parabolic subgroups are identified by $\pi_c$, so
constant terms and Whittaker coefficients correspond, and the
action of $G^{\mathrm{env}}(\mathbb A)$ on the invariant
functions is the action of $G(\mathbb A)$.

Next we choose compatible central lattices. Let $\pi_c^*h$ be invariant
under $\mathsf T(\mathbb A)$ and under a central lattice
$\Xi'$ of $G^{\mathrm{env}}$. The centre of $G$ is the quotient of
the centre of $G^{\mathrm{env}}$ by $\mathsf T$, so $\pi_c$ maps
$T_{G^{\mathrm{env}}}$ onto $T_G$ with kernel $\mathsf T$, and $h$
is invariant under the image of $\Xi'$. Choose elements of
$\Xi'$ whose degrees in $X_*(T_G)$ are a basis of a subgroup of
finite index. Their images generate a central lattice
$\Xi_G$ of $G$, under which $h$ is invariant; and these elements,
together with a central lattice of $\mathsf T$, generate a
central lattice of $G^{\mathrm{env}}$ which maps onto $\Xi_G$
and under which $\pi_c^*h$ is invariant.

It remains to compare excursion operators. By
Lemma~\ref{fl:lem:arithmetic-central-pullback}, applied with
these lattices, for a function
$f^{\mathrm{env}}$ on $(\widehat{G^{\mathrm{env}}})^I$,
\[
 S^{G^{\mathrm{env}}}_{I,f^{\mathrm{env}},\boldsymbol\gamma}\,
    \pi_c^*
 =\pi_c^*\,S^{G}_{I,f,\boldsymbol\gamma},
 \qquad f=f^{\mathrm{env}}\circ\widehat{\pi_c}^{\,I}.
\]
We claim that every function $f$ on $\widehat G^I$ invariant
under the diagonal translations is of this form. For
$I=\varnothing$ there are only constants. Otherwise choose
$i_0\in I$. The map $(g_i)\mapsto(g_ig_{i_0}^{-1})_{i\ne i_0}$
identifies the functions invariant under the diagonal
translations with the functions on $\widehat G^{I-\{i_0\}}$
invariant under simultaneous conjugation, and likewise for
$\widehat{G^{\mathrm{env}}}$. The homomorphism
$\widehat{\pi_c}$ is a closed immersion, and
\[
 \widehat{G^{\mathrm{env}}}
  =Z(\widehat{G^{\mathrm{env}}})^\circ\,
     \widehat{\pi_c}(\widehat G).
\]
So the claim follows from
Lemma~\ref{fl:lem:central-envelope-invariants}.

Now let $\pi_c^*h$ lie in the excursion summand of
$\widehat{\pi_c}\sigma$. For an excursion datum $e=(I,f,
\boldsymbol\gamma)$ of $G$ choose $f^{\mathrm{env}}$ as in the
claim and let $e^{\mathrm{env}}$ be the corresponding datum.
Then $\nu_{\widehat{\pi_c}\sigma}(e^{\mathrm{env}})
=\nu_\sigma(e)$, and
\[
 \pi_c^*\prod_e\bigl(S^G_e-\nu_\sigma(e)\bigr)h
   =\prod_e\bigl(S^{G^{\mathrm{env}}}_{e^{\mathrm{env}}}
       -\nu_{\widehat{\pi_c}\sigma}(e^{\mathrm{env}})\bigr)
        \pi_c^*h
\]
for every finite product. Since $\pi_c^*$ is injective, the same
power of the ideal $\mathfrak m_\sigma$ annihilates $h$; for the
first power this is the statement about eigenfunctions.
\end{proof}

\subsection{The central character of a cuspidal summand}

\begin{proposition}[The central character of a cuspidal summand]
\label{fl:prop:connected-central-character}
Let $\Xi$ be a central lattice for $G$. On the cusp forms
invariant under $\Xi$ which lie in the excursion summand of
$\sigma$, the group $T_G(\mathbb A)$ acts by the character
\begin{equation}\label{fl:eq:extended-centre-label}
 \omega_\sigma=\operatorname{CFT}_{T_G}(\alpha_G\sigma).
\end{equation}
If there is a nonzero cusp form of this kind,
$\alpha_G\sigma$ has finite image.
\end{proposition}

\begin{proof}
Fix a level $N$ such that $\sigma$ is unramified outside $N$ and
$\omega_\sigma$ is trivial on $T_G(\mathbb A)\cap K_N$. On
functions of level $N$ invariant under $\Xi$ the group
$T_G(\mathbb A)$ acts through a finite quotient, and the action
commutes with the excursion operators. So the summand is the
direct sum of its eigenspaces for $T_G(\mathbb A)$, and it
suffices to show that a character $\omega$ which occurs is
$\omega_\sigma$.

Let $v\notin N$ and let $\lambda$ be a cocharacter of $T_G$. The
translation by $\lambda(\varpi_v)$ is the Hecke operator at $v$
of the character $\alpha_G^*\lambda$ of $\widehat G$
(Lemma~\ref{fl:lem:central-hecke-units}), hence an excursion
operator, and on the excursion summand of $\sigma$ its only
eigenvalue is $\omega_\sigma(\lambda(\varpi_v))$, by the
normalization of Section~\ref{fl:sec:parameters-parameters}. So
$\omega$ and $\omega_\sigma$ agree on these elements. Both
characters are trivial on $T_G(F)$ and on
$T_G(\mathbb A)\cap K_N$, and by the proof of
Lemma~\ref{fl:lem:central-hecke-units} the elements
$\lambda(\varpi_v)$ with $v\notin N$ generate $T_G(\mathbb A)$
modulo these two subgroups. Hence $\omega=\omega_\sigma$.

In particular $\omega_\sigma$ factors through a finite group, and
by class field theory $\alpha_G\sigma$ has finite image.
\end{proof}

\subsection{Extension from the derived group}

Let $G$ be split connected reductive. Recall from
\eqref{fl:eq:two-central-maps} that
$\ker\beta_G=\widehat Q_G=Z(\widehat G)^\circ$ and that the
restriction of $\alpha_G$ to $\widehat Q_G$ is an isogeny.

\begin{lemma}[Extension by zero from the derived group]
\label{fl:lem:cuspidal-zero-extension}
Let $\varphi_0$ be a nonzero cusp form on $G_{\mathrm{der}}$.
There are a central lattice $\Xi$ of $G$ and a cusp form on
$G$, invariant under $\Xi$, whose restriction to
$G_{\mathrm{der}}(\mathbb A)$ is $\varphi_0$.
\end{lemma}

\begin{proof}
\step{1}{extension by zero} Let $K_{\mathrm{der}}$ be an open
compact subgroup under which $\varphi_0$ is invariant. Since
$G_{\mathrm{der}}$ is semisimple, the support of $\varphi_0$ is
compact \cite[Chapter~I, Proposition~5.3]{Morris1982}. The group
$Q_G(F)$ is discrete in $Q_G(\mathbb A)$, so there is an open
compact subgroup $K_G\subset G(\mathbb A)$ with
\[
 \pi_a(K_G)\cap Q_G(F)=\{1\},\qquad
 K_G\cap G_{\mathrm{der}}(\mathbb A)\subset K_{\mathrm{der}}.
\]
We claim that the map
\[
 G_{\mathrm{der}}(F)\backslash G_{\mathrm{der}}(\mathbb A)
     /(K_G\cap G_{\mathrm{der}}(\mathbb A))
 \longrightarrow G(F)\backslash G(\mathbb A)/K_G
\]
is injective. Indeed, let $h_2=\gamma h_1\kappa$ with
$h_1,h_2\in G_{\mathrm{der}}(\mathbb A)$, $\gamma\in G(F)$ and
$\kappa\in K_G$. Applying $\pi_a$ we get
$\pi_a(\gamma)\pi_a(\kappa)=1$, hence
$\pi_a(\gamma)=\pi_a(\kappa)=1$ by the choice of $K_G$, and
$\gamma\in G_{\mathrm{der}}(F)$,
$\kappa\in G_{\mathrm{der}}(\mathbb A)$. Let $\varphi^c$ be the
function on $G(F)\backslash G(\mathbb A)/K_G$ which is
$\varphi_0$ on the image of this map and zero elsewhere. It has
compact support, contained in the image of
$\mathcal S=G(F)G_{\mathrm{der}}(\mathbb A)K_G$.

\step{2}{cuspidality} The unipotent radical $U$ of a parabolic
subgroup of $G$ is contained in $G_{\mathrm{der}}$, and
$\mathcal S$ is stable under left multiplication by
$G_{\mathrm{der}}(\mathbb A)$, which is normal. So the constant
term of $\varphi^c$ vanishes at points outside $\mathcal S$. At a
point $\gamma h\kappa$ of $\mathcal S$ we have
\[
 \int_{U(F)\backslash U(\mathbb A)}
     \varphi^c(u\gamma h\kappa)\,du
 =\int_{U'(F)\backslash U'(\mathbb A)}\varphi_0(u'h)\,du',
 \qquad U'=\gamma^{-1}U\gamma ,
\]
and $U'$ is the unipotent radical of a proper parabolic subgroup
of $G_{\mathrm{der}}$. The integral is zero because $\varphi_0$
is cuspidal.

\step{3}{the lattice} Since $r_G:T_G\to Q_G$ is an isogeny, there
is a central lattice $\Xi$ of $G$ on which the degree of the
image in $Q_G$ is injective. Put
$\varphi(g)=\sum_{\xi\in\Xi}\varphi^c(g\xi)$. The image in $Q_G$
of a point of $\mathcal S$ has degree zero, so at most one term
of the sum is not zero, and for
$g\in G_{\mathrm{der}}(\mathbb A)$ it is the term $\xi=1$. Thus
$\varphi$ is a cusp form invariant under $\Xi$ which restricts
to $\varphi_0$.
\end{proof}

\begin{lemma}[From the derived group to the group]
\label{fl:lem:derived-extension}
Let $\sigma:\Gamma_F\to\widehat G(k)$ be continuous,
finitely ramified and semisimple, and suppose that
$\beta_G\sigma$ has a nonzero cuspidal excursion summand on
$G_{\mathrm{der}}$.
\begin{enumerate}
\item There is a nonzero cuspidal joint eigenfunction of the
excursion operators in $\mathcal A^{\mathrm{cont}}(G)$ with
parameter $\sigma$.
\item If $\alpha_G\sigma$ has finite image, there is a full
central lattice $\Xi$ such that the excursion summand of $\sigma$
in the cusp forms invariant under $\Xi$ is not zero.
\end{enumerate}
\end{lemma}

\begin{proof}
The function is obtained in three moves: extend a cusp form from
$G_{\mathrm{der}}$ to $G$ by zero, choose in the extension a
component with a parameter $\sigma_{\mathrm{in}}$ which has the
right image in $\widehat{G_{\mathrm{der}}}$, and twist by the
character of $G/G_{\mathrm{der}}$ which corresponds to the
quotient of $\sigma$ by $\sigma_{\mathrm{in}}$. The point which
makes this work for the parameter itself, and not only for its
conjugacy class at each place, is in step~1: the two parameters
are made equal after projection, as homomorphisms, so that their
quotient is a homomorphism to the centre.

\step{1}{a parameter with the right image in the derived group}
Let $\varphi_0\ne0$ be in the excursion summand of
$\beta_G\sigma$, and let $\varphi$ be an extension as in
Lemma~\ref{fl:lem:cuspidal-zero-extension}. The cusp forms on $G$
of the level of $\varphi$ invariant under $\Xi$ are the direct
sum of their excursion summands, and each summand belongs to a
parameter; write $\varphi=\sum_\tau\varphi_\tau$ accordingly. By
Lemma~\ref{fl:lem:arithmetic-central-pullback}, applied to the
inclusion of $G_{\mathrm{der}}$, the restriction of
$\varphi_\tau$ to $G_{\mathrm{der}}$ lies in the excursion
summand of $\beta_G\tau$. The excursion summands on
$G_{\mathrm{der}}$ of parameters which are not conjugate are
independent, so $\varphi_0$ is the sum of the restrictions of
the $\varphi_\tau$ with $\beta_G\tau$ conjugate to
$\beta_G\sigma$. Choose such a $\tau$ with nonzero restriction
and call it $\sigma_{\mathrm{in}}$. After conjugating
$\sigma_{\mathrm{in}}$ by an element of $\widehat G$ which lifts
the conjugating element, we have
$\beta_G\sigma_{\mathrm{in}}=\beta_G\sigma$.

\step{2}{the difference of the two parameters} Put
\[
 z(\gamma)=\sigma(\gamma)\sigma_{\mathrm{in}}(\gamma)^{-1}
       \in\ker\beta_G=\widehat Q_G .
\]
Since $z$ has values in the centre, it is a homomorphism: in
$\sigma(\gamma\delta)\sigma_{\mathrm{in}}(\gamma\delta)^{-1}$
write $\sigma(\delta)=z(\delta)\sigma_{\mathrm{in}}(\delta)$ and
move $z(\delta)$ to the left. It is continuous and finitely
ramified. By Lemma~\ref{fl:lem:finite-coefficients}, applied to
the torus $\widehat Q_G$, we can write $z=z_0\psi$ with
$z_0$ of finite image and $\psi=c^{\deg_F}$.

\step{3}{twisting} By \eqref{fl:eq:transported-full-action} the
operator $T_{z_0}$ maps the excursion summand of
$\sigma_{\mathrm{in}}$ into that of $\sigma_{\mathrm{in}}z_0$,
after $\Xi$ has been replaced by its subgroup of finite index
$\Xi\cap\ker\chi_{z_0}$, which is again a central lattice.
(This can also be seen from
Lemma~\ref{fl:lem:arithmetic-central-pullback} and
Proposition~\ref{fl:prop:cuspidal-products}: $T_{z_0}h$ is the
pullback of the function $h\otimes\chi_{z_0}$ on $G\times Q_G$
by $g\mapsto(g,\pi_a(g))$, and the dual of this homomorphism is
the multiplication
$\widehat G\times\widehat Q_G\to\widehat G$.) In the same way
$T_\psi$ maps the excursion summand of
$\sigma_{\mathrm{in}}z_0$ to a space of functions in
$\mathcal A^{\mathrm{cont}}(G)$ of finite dimension on which the
operators $S_e^{\mathrm{fun}}-\nu_\sigma(e)$ are nilpotent, since
$\sigma_{\mathrm{in}}z_0\psi=\sigma$. Both twists preserve
cusp forms, because the characters are trivial on unipotent
radicals. The space obtained is not zero, so it contains a joint
eigenvector. This proves (1).

\step{4}{the case of a finite central character} By
Proposition~\ref{fl:prop:connected-central-character},
$\alpha_G\sigma_{\mathrm{in}}$ has finite image. If
$\alpha_G\sigma$ has finite image, so has $\alpha_Gz$. The
restriction of $\alpha_G$ to $\widehat Q_G$ has finite kernel, so
$z$ has finite image. Then we may take $\psi=1$, and the
twist by $z_0=z$ gives cusp forms invariant under a central
lattice. This proves (2).
\end{proof}

\begin{corollary}[Genericity is preserved]
\label{fl:cor:generic-derived-extension}
In Lemma~\ref{fl:lem:derived-extension}(2), suppose that the
Whittaker functional does not vanish on the excursion summand of
$\beta_G\sigma$ on $G_{\mathrm{der}}$. Then the excursion summand
of $\sigma$ on $G$ contains a globally generic irreducible
cuspidal representation.
\end{corollary}

\begin{proof}
Choose $\varphi_0$ with nonzero Whittaker coefficient. The
maximal unipotent subgroups of $G$ and of $G_{\mathrm{der}}$ are
the same, so the extension $\varphi$ has the same Whittaker
coefficient at the identity. In step~1 of the preceding proof the
sum of the $\varphi_\tau$ with $\beta_G\tau$ conjugate to
$\beta_G\sigma$ restricts to $\varphi_0$, so one of them has a
nonzero Whittaker coefficient, and we take it for
$\sigma_{\mathrm{in}}$. The twist by $z$ multiplies the Whittaker
coefficient at the identity by a nonzero scalar. The resulting
cusp form lies in the excursion summand of $\sigma$ and is
invariant under a central lattice. The representation which
it generates under right translation consists of cusp forms
invariant under this lattice, in the same summand. By
Section~\ref{fl:sec:unitary-extraction} and
Lemma~\ref{fl:lem:unitary-admissible-semisimplicity} it contains
an irreducible subrepresentation on which the Whittaker
functional is not zero.
\end{proof}

\subsection{Finite central quotients and the prescribed lift}

\begin{theorem}[Transfer to a central quotient]
\label{fl:thm:arithmetic-central-bridge}
Let $H_0$ be split semisimple, let $C\subset Z_{H_0}$ be a
finite diagonalizable group scheme, and put $G=H_0/C$. Let
$\mathsf a:\widehat G\to\widehat{H_0}$ be the dual isogeny. If
$\mathsf a\sigma$ has a nonzero cuspidal excursion summand on
$H_0$, then $\sigma$ has a nonzero cuspidal excursion summand on
$G$. If the first summand contains a globally generic irreducible
cuspidal representation, so does the second.
\end{theorem}

\begin{proof}
Embed $C$ in a split torus $\mathsf T$ and put
\begin{equation}\label{fl:eq:central-envelope}
 G^{\mathrm{env}}
   =(H_0\times\mathsf T)/\{(c,c^{-1}):c\in C\},
 \qquad \mathsf Q=\mathsf T/C.
\end{equation}
The derived group of $G^{\mathrm{env}}$ is $H_0$, and $\mathsf T$
is its maximal central torus. The centre of
$G^{\mathrm{env}}$ is $(Z_{H_0}\times\mathsf T)/C$, and the quotient
of this centre by $\mathsf T$ is $Z_{H_0}/C$. So the centre is not
connected in general, and in characteristic $p$ it can be
nonreduced; we use only the torus $\mathsf T$. There
are exact sequences
\[
 1\to\mathsf T\to G^{\mathrm{env}}\xrightarrow{\pi_c}G\to1,
 \qquad
 1\to H_0\to G^{\mathrm{env}}\to\mathsf Q\to1.
\]
The dual sequences are
\begin{equation}\label{fl:eq:dual-central-envelope}
\begin{split}
 1&\to\widehat G\xrightarrow{\widehat{\pi_c}}
          \widehat{G^{\mathrm{env}}}
          \xrightarrow{\alpha}\widehat{\mathsf T}\to1,\\
 1&\to\widehat{\mathsf Q}\to\widehat{G^{\mathrm{env}}}
          \xrightarrow{\beta}\widehat{H_0}\to1,
 \qquad \beta\,\widehat{\pi_c}=\mathsf a ,
\end{split}
\end{equation}
where $\alpha$ and $\beta$ are the maps
$\alpha_{G^{\mathrm{env}}}$ and $\beta_{G^{\mathrm{env}}}$ of
\eqref{fl:eq:two-central-maps}.

Consider the parameter $\widehat{\pi_c}\sigma$ of
$G^{\mathrm{env}}$. Its image under $\beta$ is $\mathsf a\sigma$,
which has a nonzero cuspidal excursion summand on $H_0$, and its
image under $\alpha$ is trivial. By
Lemma~\ref{fl:lem:derived-extension}(2) there are nonzero cusp
forms on $G^{\mathrm{env}}$, invariant under a central
lattice, in the excursion summand of $\widehat{\pi_c}\sigma$. By
Proposition~\ref{fl:prop:connected-central-character} the group
$\mathsf T(\mathbb A)$ acts on them by the character
$\omega_{\widehat{\pi_c}\sigma}$, which is trivial. By
Lemma~\ref{fl:lem:cuspidal-central-quotient} they are pullbacks
of cusp forms on $G$ in the excursion summand of $\sigma$. The
statement on generic representations follows from
Corollary~\ref{fl:cor:generic-derived-extension} and the last
assertion of Lemma~\ref{fl:lem:cuspidal-central-quotient}.
\end{proof}

\begin{remark}
For $\mathrm{Sp}_6\to\mathrm{PGSp}_6$ one can take
$G^{\mathrm{env}}=\mathrm{GSp}_6$, and the dual groups are
$\mathrm{Spin}_7\subset\mathrm{GSpin}_7\to\mathrm{SO}_7$. Any
two lifts of the same $\mathrm{SO}_7$-valued homomorphism to
$\mathrm{GSpin}_7$ differ by a central character.
The proof does not stop there: it conjugates the parameter found
on $\mathrm{GSp}_6$ so that the two images in $\mathrm{SO}_7$ are
equal as homomorphisms, and then twists by the quotient $z$ of
the two parameters. So it produces a cusp form with the
prescribed parameter $\widehat{\pi_c}\sigma$, and not only one
with the same representation of dimension seven. In the descent
to $\mathrm{PGSp}_6$ it is the surjectivity of
Lemma~\ref{fl:lem:central-envelope-invariants} which shows that
no excursion operator is lost.
\end{remark}

\begin{corollary}[Reduction to simply connected simple groups]
\label{fl:cor:simple-group-reduction}
Let $G$ be split semisimple, with simply connected cover
$\prod_aG_a$, the $G_a$ simple, and let $\sigma$ be an elliptic
parameter of $G$. The images $\sigma_a$ of $\sigma$ in the groups
$\widehat G_a$ are elliptic, and if every $\sigma_a$ has a nonzero
cuspidal excursion summand on $G_a$, then $\sigma$ has one on
$G$. Thus Theorem~\ref{fl:thm:semisimple-elliptic} follows from
the same statement for simply connected simple groups, with the
bounds on the characteristic attached to their types. The central
subgroup by which the cover is divided need not be a product of
subgroups of the factors.
\end{corollary}

\begin{proof}
The dual of the covering map is a central isogeny
$\widehat G\to\prod_a\widehat G_a$. It induces an isomorphism of
Lie algebras compatible with the adjoint actions, so the Lie
algebra of the centralizer of $\sigma$ is the direct sum of the
Lie algebras of the centralizers of the $\sigma_a$. Hence each
$\sigma_a$ is elliptic. If each $\sigma_a$ has a nonzero cuspidal
excursion summand, so has the product parameter on $\prod_aG_a$
by Proposition~\ref{fl:prop:cuspidal-products}, and
Theorem~\ref{fl:thm:arithmetic-central-bridge}, applied once to
the product and the central subgroup, gives the summand of
$\sigma$ on $G$.
\end{proof}

\section{The smallest Levi containing a parameter}
\label{fl:sec:minimal-levi}

The papers \cite{HuII} and \cite{HuIII} treat
elliptic parameters. A semisimple parameter $\sigma$ that is not
elliptic factors through the dual of a Levi subgroup $M$ of $G$,
and is elliptic as a parameter of $M$ if $M$ is chosen minimal
(Corollary~\ref{fl:cor:elliptic-minimal-levi-parameter}). The
cusp form on $M$ given by the elliptic case is then transferred to
$G$ by Eisenstein series, in
Section~\ref{fl:sec:eisenstein}. The Levi subgroup $M$ is
determined by the centralizer of $\sigma$, and the restriction on
the characteristic in Theorem~\ref{fl:thm:main} is the one needed
for $M$, not for $G$
(Proposition~\ref{fl:prop:levi-root-bound}).

\begin{proposition}[Minimal Levi subgroups containing a reductive subgroup]
\label{fl:prop:reductive-centralizer}
Let $\widehat G$ be a connected reductive group over $k$ and
$H\subset\widehat G$ a closed subgroup with $H^\circ$ reductive.
Let $C=C_{\widehat G}(H)$.
\begin{enumerate}
\item The group $C^\circ$ is reductive.
\item If $S$ is a maximal torus of $C^\circ$, then
\begin{equation}\label{fl:eq:minimal-centralizer}
 \widehat M=C_{\widehat G}(S)
\end{equation}
is a Levi subgroup of $\widehat G$ containing $H$ and minimal with
this property, $Z(\widehat M)^\circ=S$, and
\begin{equation}\label{fl:eq:minimal-ellipticity}
 C_{\widehat M}(H)^\circ=Z(\widehat M)^\circ.
\end{equation}
\item Every minimal Levi subgroup containing $H$ is conjugate to
$\widehat M$ by an element of $C^\circ$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In characteristic zero a group whose identity component is
reductive is linearly reductive: an invariant complement under
$H^\circ$ can be averaged over the finite group $H/H^\circ$. So
$H$ is completely reducible in $\widehat G$, and the identity
component of its centralizer is reductive
\cite[Lemma~2.6 and Proposition~3.12]{BMR2005}.

(2) The centralizer of a torus is a Levi subgroup, and
$\widehat M$ contains $H$ because $S\subset C$. We have
$S\subset Z(\widehat M)^\circ\subset C^\circ$, the second
inclusion because $H\subset\widehat M$; as $Z(\widehat M)^\circ$
is a torus containing the maximal torus $S$, they are equal.
Next,
\[
 C_{\widehat M}(H)^\circ=C_C(S)^\circ=C_{C^\circ}(S)=S,
\]
since the centralizer of a maximal torus of the connected
reductive group $C^\circ$ is that torus. Finally, if
$\widehat L\subset\widehat M$ is a Levi subgroup containing $H$,
then $Z(\widehat L)^\circ$ is a torus in $C^\circ$ containing $S$,
hence equal to $S$, and
$\widehat L=C_{\widehat G}(Z(\widehat L)^\circ)=\widehat M$.

(3) Let $\widehat L$ be a minimal Levi subgroup containing $H$.
The torus $Z(\widehat L)^\circ$ lies in $C^\circ$; let $S'$ be a
maximal torus of $C^\circ$ containing it. Then
$C_{\widehat G}(S')\subset C_{\widehat G}(Z(\widehat L)^\circ)
=\widehat L$ is a Levi subgroup containing $H$, so it equals
$\widehat L$ by minimality. The maximal tori $S$ and $S'$ are
conjugate in $C^\circ$.
\end{proof}

\begin{corollary}[Factorization through a minimal Levi subgroup]
\label{fl:cor:elliptic-minimal-levi-parameter}
Let $G$ be split connected reductive and
$\sigma:\Gamma_F\to\widehat G(k)$ a continuous, finitely ramified,
semisimple parameter. After conjugation,
\begin{equation}\label{fl:eq:minimal-factorization}
 \sigma=i\circ\sigma_M,\qquad
 i:\widehat M\hookrightarrow\widehat G,
\end{equation}
where $M$ is a standard Levi subgroup of $G$ and
$\sigma_M:\Gamma_F\to\widehat M(k)$ is semisimple and elliptic. It
is ramified at the same places as $\sigma$ and takes values in a
finite extension of $\mathbb Q_\ell$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{fl:prop:reductive-centralizer} to the
Zariski closure $H$ of the image of $\sigma$, and conjugate the
resulting Levi subgroup to the dual of a standard Levi subgroup
of $G$. The closure of the image is still $H$, whose identity
component is reductive, and \eqref{fl:eq:minimal-ellipticity} says that
$\sigma_M$ is elliptic. Continuity and ramification are not
affected, since $\sigma_M$ is the same map with a smaller target.
For the field of values, enlarge that of
Lemma~\ref{fl:lem:arithmetic-finite-coefficients} to contain the
entries of the conjugating element.
\end{proof}

\begin{example}\label{fl:ex:minimal-levi-gl}
For $\widehat G=\mathrm{GL}_n$, write a semisimple parameter as
$\bigoplus_a\rho_a\otimes k^{m_a}$ with pairwise nonisomorphic
irreducible $\rho_a$. Its centralizer is
$\prod_a\mathrm{GL}_{m_a}$, and a maximal torus of it, the
diagonal torus in the multiplicity spaces, gives
\[
 \widehat M
   =\prod_a\prod_{j=1}^{m_a}\mathrm{GL}_{\dim\rho_a}.
\]
For instance $\chi\oplus\chi\oplus\rho$, with $\rho$ irreducible
of dimension two, has minimal Levi subgroup
$\mathrm{GL}_1\times\mathrm{GL}_1\times\mathrm{GL}_2$. The Levi
subgroup $\mathrm{GL}_2\times\mathrm{GL}_2$ also contains the
image, but $\chi\oplus\chi$ is not elliptic in $\mathrm{GL}_2$.
\end{example}

\subsection{The characteristic bound belongs to this Levi}

Recall the bounds of Theorem~\ref{fl:thm:main}:
\begin{equation}\label{fl:eq:root-bound-values}
\begin{gathered}
 b(A_r)=b(B_r)=b(C_r)=b(D_r)=0,\qquad b(G_2)=b(F_4)=3,\\
 b(E_6)=5,\qquad
 b(E_7)=b(E_8)=7,\qquad b(\varnothing)=0,
\end{gathered}
\end{equation}
and, for a reductive group, $b$ is the maximum over the simple
factors of its derived group. Let also
\begin{equation}\label{fl:eq:proper-levi-bound}
 b^{\mathrm{proper}}(G)
    =\max_{M\subsetneq G\ \mathrm{Levi}} b(M),
\end{equation}
which is $0$ if $G$ is a torus.

\begin{proposition}[Bounds for Levi subgroups]
\label{fl:prop:levi-root-bound}
For every Levi subgroup $M\subset G$,
\begin{equation}\label{fl:eq:levi-bound-monotonicity}
 b(M)\le b(G).
\end{equation}
If the root system of $G$ is irreducible, then
\[
\begin{array}{c|ccc}
 \text{type of }G&A,B,C,D,G_2,F_4,E_6&E_7&E_8\\ \hline
 b^{\mathrm{proper}}(G)&0&5&7 .
\end{array}
\]
If the root system of $G$ has at least two irreducible
components, then
\begin{equation}\label{fl:eq:product-proper-bound}
 b^{\mathrm{proper}}(G)=b(G).
\end{equation}
\end{proposition}

\begin{proof}
The Dynkin diagram of a Levi subgroup is obtained from that of
$G$ by removing vertices. A proper connected subdiagram of the
diagram of $F_4$ or $E_6$ is of classical type. A proper connected
subdiagram of $E_7$ has at most six vertices and is of classical
type or of type $E_6$, which occurs. The diagram of $E_8$
contains that of $E_7$, and $b\le7$ for all its proper
subdiagrams. Subdiagrams of classical diagrams and of $G_2$ are
classical. This gives the first two assertions. If there are at
least two components, remove a vertex from a component other than
one on which $b$ is maximal.
\end{proof}

\begin{remark}\label{fl:rem:proper-bound-scope}
A central torus does not count as a component in
\eqref{fl:eq:product-proper-bound}. For a given parameter the
condition that matters is $p>b(M)$ for its minimal Levi subgroup
$M$. For example every parameter of a group of type $F_4$ or $E_6$
which is not elliptic factors through a Levi subgroup all of whose
factors are classical, and is covered in every characteristic.
\end{remark}

\section{Eisenstein transfer of the excursion character}
\label{fl:sec:eisenstein}

Let $\varphi_M$ be an eigenfunction of the excursion operators on a
Levi subgroup $M$, with parameter $\sigma_M$. We want an
eigenfunction on $G$ with parameter $i\sigma_M$
(Theorem~\ref{fl:thm:eisenstein-full-label}). The Eisenstein
series induced from $\varphi_M$ would be one, but it may have a
pole at the point in question. We avoid choosing a value or a
residue. The Eisenstein series are used, in the region of
convergence and for a family of unramified twists of $\varphi_M$,
only to prove that every relation among the excursion operators on
functions with compact support holds for the values given by
$i\sigma_M$ (Lemma~\ref{fl:lem:eisenstein-relation-specialization}):
for the twists this follows from the constant term, and a relation
is a Laurent polynomial in the twist, so it holds at the
untwisted point as well. When $M\ne G$ the same is true of the
relations which hold only modulo the cuspidal functions with
compact support, because a convergent Eisenstein series is
orthogonal to these functions
(Lemma~\ref{rw:lem:eisenstein-relation-mod-cusp}). Hence $i\sigma_M$
defines a character of the algebra generated by the excursion
operators on the quotient of the space of functions with compact
support by the cuspidal ones. This quotient is a finitely generated
faithful module over that algebra, so the character occurs in a
quotient of it (Lemma~\ref{fl:lem:faithful-finite-character-fibre}).
The function obtained is orthogonal to the cuspidal functions with
compact support, and a cuspidal function with this property is zero
(Lemma~\ref{rw:lem:compact-cusp-tests}).

\begin{theorem}[Transfer from a Levi subgroup]
\label{fl:thm:eisenstein-full-label}
Let $P=MU$ be a parabolic subgroup of a split connected reductive
group $G$, with dual inclusion
$i:\widehat M\hookrightarrow\widehat G$. Let
$\sigma_M:\Gamma_F\to\widehat M(k)$ be continuous, finitely
ramified and semisimple, and suppose there is a nonzero smooth
function $\varphi_M$ of finite level on $M$ on which the Weil
excursion operators act through $\sigma_M|_{W_F}$. Then there is
a nonzero automorphic form
$\varphi\in\mathcal A^{\mathrm{cont}}(G)$ with connected central
character $\omega_{i\sigma_M}$ such that
\begin{equation}\label{fl:eq:eisenstein-full-label}
 S^{G,\mathrm{fun}}_{I,f,\boldsymbol\gamma}\varphi
    =f\bigl((i\sigma_M(\gamma_j))_{j\in I}\bigr)\varphi
 \qquad(\boldsymbol\gamma\in\Gamma_F^I).
\end{equation}
For every central lattice $\Xi$ on which
$\omega_{i\sigma_M}$ is trivial, $\varphi$ lies in the dual of a
finite quotient defining $\mathcal A_\Xi(G)$, with the first power
of the spherical ideal. If $M\ne G$, the form $\varphi$ can be
chosen not cuspidal.
\end{theorem}

In the assertion on the lattices the ideal is the spherical ideal
$(\ker\chi_{i\sigma_M,u})^\star$ at a place $u$ outside the level, over a
sufficiently large finite coefficient field. Here $\varphi$ is
an eigenfunction, and not only a generalized one. The function
$\varphi_M$ may be a twist of a cuspidal eigenfunction by a
continuous central character.

\subsection{Relations among excursion operators}

For a parameter $\tau$ of $G$ and a polynomial $r$ in excursion
data, $\nu_\tau(r)$ denotes the value of $r$ when each datum
$(I,f,\boldsymbol\gamma)$ is replaced by
$f((\tau(\gamma_j))_j)$.

\begin{lemma}[Relations among excursion operators]
\label{fl:lem:eisenstein-relation-specialization}
In Theorem~\ref{fl:thm:eisenstein-full-label} assume that
$\varphi_M$ is cuspidal. There is a level $K$ of $G$ such that,
with $\mathcal C=C_c(G(F)\backslash G(\mathbb A)/K,k)$, every
polynomial $r$ in Weil excursion data whose operator on
$\mathcal C$ is zero satisfies $\nu_{i\sigma_M}(r)=0$.
\end{lemma}

\begin{proof}
\step{1}{the level and the section} Let
$K_0=G(\prod_v\mathcal O_v)$, and let $K\subset K_0$ be a
principal level such that $M(\mathbb A)\cap K$ fixes $\varphi_M$.
By the Iwasawa decomposition there are representatives $g_a$ of
$P(\mathbb A)\backslash G(\mathbb A)/K$ in $K_0$, and we take $1$
as one of them. Define $\Phi$ by
$\Phi(umk)=\delta_P(m)^{1/2}\varphi_M(m)$ on $P(\mathbb A)K$ and
by $\Phi=0$ on the other double cosets. This is well defined: the
image of $P(\mathbb A)\cap K$ in $M(\mathbb A)$ is
$M(\mathbb A)\cap K$, which fixes $\varphi_M$ and on which
$\delta_P$ is trivial. Its restrictions
\[
 \varphi_{M,a}(m)=\delta_P(m)^{-1/2}\Phi(mg_a)
\]
are equal to $\varphi_M$ for $g_a=1$ and to zero for the other
representatives, and the excursion operators
of $M$ act on them through $\sigma_M$. If $M=G$ there is nothing
more to do: an operator which is zero on $\mathcal C$ is zero on
all functions of level $K$ by
Lemma~\ref{fl:lem:finite-row-testing}, in particular on
$\varphi_M$. Assume $M\ne G$.

\step{2}{the family of twists} For $c$ in the torus
$Z(\widehat M)^\circ$ let $\chi_c$ be the unramified character of
$M(\mathbb A)$ attached to the homomorphism $c^{\deg_F}$ of $W_F$,
and let $\Phi_c$ be the section obtained by multiplying the
$\varphi_{M,a}$ by $\chi_c$. By
Proposition~\ref{fl:prop:compact-central-twists} the excursion
operators act on the twisted functions through the Weil parameter
$\sigma_Mc^{\deg_F}$. This parameter need not extend continuously
to $\Gamma_F$, which is why Weil tuples are used. For a fixed $r$,
\[
 c\longmapsto \nu_{i(\sigma_M c^{\deg_F})}(r)
\]
is a Laurent polynomial in $c$: the degrees of the Weil elements
in $r$ are integers and the functions $f$ are regular.

\step{3}{Eisenstein series} By
Corollary~\ref{fl:cor:weil-to-galois-nonzero} the function
$\varphi_M$ takes values in a finite extension of $\mathbb Q_\ell$
and has central character $\omega_{\sigma_M}$. We transport it to
complex coefficients by $\iota$; the identities between values of
functions that express the action of the excursion operators are
finite sums and are preserved. For $c$ in a nonempty open subset
of the region where the twist is sufficiently positive, the
Eisenstein series $E_P(\Phi_c)$ converges absolutely.

\step{4}{the constant term} Let $r$ be zero on $\mathcal C$, hence
on all functions of level $K$. The excursion operators are
compatible with the normalized constant term along $P$, so
\[
 (i^*r)\,\mathsf{CT}^{\mathrm{nor}}_P E_P(\Phi_c)=0,
\]
where $i^*r$ is the corresponding polynomial in excursion data of
$M$. Since $\varphi_M$ is cuspidal, the constant term is a sum
over $W(M,M)=N_G(M)/M$,
\[
 \mathsf{CT}^{\mathrm{nor}}_{P,g_a}E_P(\Phi_c)
    =v_U\varphi_{M,c,a}
       +\sum_{\substack{w\in W(M,M)\\w\ne1}}
           \varphi_{M,w,c,a},
 \qquad v_U=\operatorname{vol}(U(F)\backslash U(\mathbb A))\ne0.
\]
The first term comes from the identity double coset; the others
are images of intertwining operators, on which the connected
centre of $M$ acts through $w(\omega_{\sigma_M}\chi_c)$
\cite[(6.2), (6.4), (6.17), and \S2.2]{G2BernsteinLapid24}. The
double cosets whose intersection with the Levi subgroup is a
proper parabolic subgroup contribute constant terms of
$\varphi_M$, which vanish.

\step{5}{specialization} The group $W(M,M)$ acts faithfully on
$T_M$, whose centralizer is $M$. The isogeny $T_M\to Q_M$ commutes
with the action of $W(M,M)$. For each $w\ne1$ there is therefore a
cocharacter of $T_M$ whose image in $X_*(Q_M)$ is moved by $w$;
let $a_w\in T_M(\mathbb A)$ be its value at a uniformizer at some
place. Then the degrees of $a_w$ and of $w^{-1}a_w$ in $X_*(Q_M)$
are different, so for $\chi_w=w(\omega_{\sigma_M}\chi_c)$ and
$\chi_1=\omega_{\sigma_M}\chi_c$ the equality
$\chi_1(a_w)=\chi_w(a_w)$ is a monomial equation in $c$ which is
not an identity. We remove from the torus the finitely many proper
closed subsets defined by these equations. Let $T_{a_w}$ be the
translation by $a_w$. The operator
\[
 e_c=\prod_{w\ne1}
       \frac{T_{a_w}-\chi_w(a_w)}
            {\chi_1(a_w)-\chi_w(a_w)}
\]
is the identity on the first term of the constant term and kills
the others, and it commutes with excursion operators. Applying it
to the equation of step~4 gives
\[
 \nu_{i(\sigma_M c^{\deg_F})}(r)\,v_U\varphi_{M,c,a}=0 .
\]
For the index $a$ of step~1 the function is not zero, so the
scalar vanishes for all $c$ in a Zariski dense subset of the
torus. Being a Laurent polynomial it vanishes identically, and at
$c=1$ we get $\nu_{i\sigma_M}(r)=0$.
\end{proof}

\begin{remark}
The specialization at $c=1$ is that of a Laurent polynomial, so
it is valid even if the Eisenstein series has a pole there.
\end{remark}

For a level $K$ and
$\mathcal C=C_c(G(F)\backslash G(\mathbb A)/K,k)$, let
$\mathcal C_{\rm cusp}\subset\mathcal C$ be the subspace of
cuspidal functions.

\begin{lemma}[Cuspidal functions with compact support]
\label{rw:lem:compact-cusp-tests}
\begin{enumerate}
\item The subspace $\mathcal C_{\rm cusp}$ is stable under the
operators $S_e$, for excursion data with tuples in the Weil group.
\item Let $h$ be a cuspidal function of level $K$. If $[c,h]=0$
for every $c\in\mathcal C_{\rm cusp}$, then $h=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $\mathcal C$ the operator $S_e$ is $S_e^{\mathrm{fun}}$, which
commutes with the normalized constant terms along all parabolic
subgroups, by Theorem~\ref{fl:thm:normalized-ct}. So it maps
cuspidal functions to cuspidal functions.

(2) Let $Q_G=G/G_{\mathrm{der}}$, and let
$\deg_G:G(\mathbb A)\to X_*(Q_G)$ be the degree. For
$\nu\in X_*(Q_G)$ let $h_\nu$ be the product of $h$ and of the
characteristic function of the elements of degree $\nu$. The
unipotent radicals of the parabolic subgroups lie in
$G_{\mathrm{der}}$, on whose adelic points the degree is zero; so
$h_\nu$ is cuspidal. Its support is compact. Indeed, let $\Xi$ be
a central lattice. The translates of $h_\nu$ by the elements of
$\Xi$ are supported in different degrees, because the degree is
injective on $\Xi$ and $T_G\to Q_G$ is an isogeny. So their sum is a
cuspidal function of level $K$ which is invariant under $\Xi$. By
Harder's theorem \cite[Chapter~I, \S5.3, p.~104]{Morris1982} the
support of this sum is compact modulo $\Xi$, and its part in
degree $\nu$, which is the support of $h_\nu$, is compact.

Suppose that $h_\nu\ne0$, and let $A$ be its support, a finite
subset of $G(F)\backslash G(\mathbb A)/K$. A function supported in
$A$ is cuspidal if and only if its values satisfy a system of
linear equations, whose coefficients are volumes of subsets of the
spaces $U(F)\backslash U(\mathbb A)$ which are invariant under
compact open subgroups; with a suitable normalization of the
measures they are rational numbers. So the space of cuspidal
functions supported in $A$ is $D\otimes_{\mathbb Q}k$, where $D$ is
the space of those with rational values. The weights of the points
in the pairing are positive rational numbers. Hence the pairing is
positive definite on $D$, and its extension to
$D\otimes_{\mathbb Q}k$ is nondegenerate, the determinant of its
matrix in a basis of $D$ being a nonzero rational number. As
$h_\nu$ belongs to $D\otimes_{\mathbb Q}k$, there is $c$ in this
space with $[c,h_\nu]\ne0$. Then $c\in\mathcal C_{\rm cusp}$, and
$[c,h]=[c,h_\nu]$ because $c$ is supported in degree $\nu$. This
contradicts the hypothesis. So $h_\nu=0$ for every $\nu$, and
$h=0$.
\end{proof}

\begin{lemma}[Relations modulo cuspidal functions]
\label{rw:lem:eisenstein-relation-mod-cusp}
In Lemma~\ref{fl:lem:eisenstein-relation-specialization} suppose
that $M\ne G$, and let $K$ be the level of its proof. Every
polynomial $r$ in Weil excursion data whose operator maps
$\mathcal C$ into $\mathcal C_{\rm cusp}$ satisfies
$\nu_{i\sigma_M}(r^\star)=0$, where $r^\star$ is the polynomial
obtained from $r$ by replacing each excursion datum $e$ by
$e^\star$.
\end{lemma}

\begin{proof}
We use the sections $\Phi_c$ and the Eisenstein series of steps~2
and~3 of that proof, with complex coefficients as there. Let $c$ be
in the region of absolute convergence. For $d\in\mathcal C_{\rm cusp}$,
\[
 [d,E_P(\Phi_c)]=0 .
\]
Indeed, the pairing is a finite sum of values of the Eisenstein
series, each of which is an absolutely convergent sum over
$P(F)\backslash G(F)$. Unfolding, it is the integral over
$P(F)\backslash G(\mathbb A)$ of $d\,\Phi_c$. The section $\Phi_c$
is invariant on the left under $U(\mathbb A)$, so integrating
first over $U(F)\backslash U(\mathbb A)$ replaces $d$ by its
constant term along $P$, which is zero.

Now let $r$ map $\mathcal C$ into $\mathcal C_{\rm cusp}$. Since
$(e^\star)^\star=e$, the definition \eqref{fl:eq:function-action}
gives, for every $b\in\mathcal C$,
\[
 [b,r^\star E_P(\Phi_c)]=[rb,E_P(\Phi_c)]=0,
\]
where $r^\star$ acts through the operators $S_e^{\mathrm{fun}}$.
Taking for $b$ the characteristic functions of points, we get
$r^\star E_P(\Phi_c)=0$. This is the only property of the
polynomial which is used in steps~4 and~5 of the proof of
Lemma~\ref{fl:lem:eisenstein-relation-specialization}. Applied to
$r^\star$ they give $\nu_{i(\sigma_Mc^{\deg_F})}(r^\star)=0$ for all
$c$ in a Zariski dense subset of the torus, hence identically, and
at $c=1$ we get $\nu_{i\sigma_M}(r^\star)=0$.
\end{proof}

\subsection{A nonzero character quotient}

\begin{lemma}[A character of a faithful finite module occurs in a quotient]
\label{fl:lem:faithful-finite-character-fibre}
Let $\mathcal B$ be a commutative $k$-algebra and $\mathcal C$ a
finitely generated faithful $\mathcal B$-module. For every
character $\eta:\mathcal B\to k$, the vector space
$\mathcal C/(\ker\eta)\mathcal C$ is nonzero and finite
dimensional.
\end{lemma}

\begin{proof}
If $(\ker\eta)\mathcal C=\mathcal C$, then by Nakayama's lemma
\cite[Tag~00DV(1)]{StacksProject} some element of $1+\ker\eta$
annihilates $\mathcal C$; it is nonzero, contradicting
faithfulness. The quotient is spanned over
$\mathcal B/\ker\eta=k$ by the images of finitely many generators.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:eisenstein-full-label}]
\step{1}{reduction to cuspidal $\varphi_M$} The Hecke operators at
an unramified place act on $\varphi_M$ through the Satake parameter
of $\sigma_M$ at that place. Since $\sigma_M$ is continuous, the
eigenvalues of this parameter in every representation of
$\widehat M$ are $\ell$-adic units; so the eigenvalues of the Hecke
operators, which are traces, are integral over $\mathcal O$. (They
need not be units: a sum of units can vanish.) By
Lemma~\ref{fl:lem:minimal-cuspidal-support}, applied in $M$, there
are a Levi subgroup $M_0\subset M$ and a cuspidal function on
$M_0$ which is an eigenfunction of the excursion operators with a
parameter $\sigma_{M_0}$, and which satisfies every relation
satisfied by $\varphi_M$. With
$j:\widehat M_0\hookrightarrow\widehat M$, the parameters
$j\sigma_{M_0}$ and $\sigma_M$ then have the same values on all
excursion data, and are conjugate because they are continuous and
semisimple. So we may replace $M$ by $M_0$ and assume $\varphi_M$
cuspidal. If $M=G$ the theorem follows from
Corollary~\ref{fl:cor:weil-to-galois-nonzero}.

\step{2}{a character of the excursion algebra} Now $M\ne G$. Take
$K$ and $\mathcal C$ as in
Lemma~\ref{fl:lem:eisenstein-relation-specialization}, and put
$\overline{\mathcal C}=\mathcal C/\mathcal C_{\rm cusp}$. By
Lemma~\ref{rw:lem:compact-cusp-tests}(1) the Weil excursion
operators act on $\overline{\mathcal C}$; let $\mathcal B$ be the
image of the algebra of polynomials in Weil excursion data in the
endomorphisms of $\overline{\mathcal C}$. We claim that
$\eta=\nu_{\vartheta_Gi\sigma_M}$ is a character of $\mathcal B$,
that is, vanishes on every $r$ whose operator on
$\overline{\mathcal C}$ is zero. Such an $r$ maps $\mathcal C$ into
$\mathcal C_{\rm cusp}$, and by
Lemma~\ref{rw:lem:eisenstein-relation-mod-cusp}
\[
 \eta(r)=\nu_{\vartheta_G i\sigma_M}(r)
           =\nu_{i\sigma_M}(r^\star)=0.
\]
In particular $\overline{\mathcal C}\ne0$, since $\eta(1)=1$.

\step{3}{a function which is not cuspidal} At a place $u$ outside
the level the spherical Hecke algebra acts on
$\overline{\mathcal C}$ through $\mathcal B$, and
$\overline{\mathcal C}$ is finitely generated over it, because
$\mathcal C$ is
(Proposition~\ref{fl:prop:classical-one-place-finiteness}); hence
it is finitely generated over $\mathcal B$, and it is a faithful
$\mathcal B$-module by definition. By
Lemma~\ref{fl:lem:faithful-finite-character-fibre} there is a
nonzero linear form on
$\overline{\mathcal C}/(\ker\eta)\overline{\mathcal C}$. We regard
it as a linear form on $\mathcal C$ which vanishes on
$\mathcal C_{\rm cusp}$. Through the pairing
$[\,\cdot\,,\cdot\,]$ it is given by a function $\varphi\ne0$ of
level $K$, and for every Weil excursion datum $e$ and every
$c\in\mathcal C$,
\[
 [c,S_e^{\mathrm{fun}}\varphi]
    =[S_{e^\star}c,\varphi]
    =\eta(e^\star)[c,\varphi]
    =\nu_{i\sigma_M}(e)[c,\varphi].
\]
Taking for $c$ the characteristic functions of points gives
$S_e^{\mathrm{fun}}\varphi=\nu_{i\sigma_M}(e)\varphi$. Moreover
$[c,\varphi]=0$ for every $c\in\mathcal C_{\rm cusp}$. If $\varphi$
were cuspidal it would be zero, by
Lemma~\ref{rw:lem:compact-cusp-tests}(2). So $\varphi$ is not
cuspidal.

\step{4}{from Weil to Galois tuples}
Corollary~\ref{fl:cor:weil-to-galois-nonzero} applies to $\varphi$
and the continuous parameter $i\sigma_M$. It shows that $\varphi$
is an automorphic form in
$\mathcal A^{\mathrm{cont}}(G)$, that
\eqref{fl:eq:eisenstein-full-label} holds for all Galois tuples,
that the connected centre acts through $\omega_{i\sigma_M}$, and
that for each lattice $\Xi$ as in the statement $\varphi$ lies in
the dual of the corresponding finite quotient, with the first
power of the ideal.
\end{proof}

\section{Proofs of the realization theorems}
\label{fl:sec:semisimple-proof}
\label{fl:sec:reductive-proof}

We now prove the three theorems of the introduction. The geometric
construction (Theorem~\ref{rw:thm:intro-geometric}) and the
classical one (Theorem~\ref{rw:thm:intro-classical}) both
give, for an
elliptic parameter of a simply connected simple group, a nonzero
cuspidal excursion summand. Between them they cover every type
under the hypothesis on the characteristic. Theorem~A follows by
taking products and passing to an isogenous group
(Section~\ref{fl:sec:arithmetic-central}); Theorem~B by passing to
a minimal Levi subgroup and applying
Theorem~\ref{fl:thm:eisenstein-full-label}; Theorem~C from the
central character.

\subsection{Semisimple groups}
\label{rw:sec:proof-semisimple}

The classical types are covered in every positive characteristic
by Theorem~\ref{rw:thm:intro-classical}. For the exceptional
types we use the geometric construction, which requires that $p$
does not divide the order of the Weyl group:
\[
\begin{array}{c|c|c}
\text{type}&|W|&\text{prime divisors}\\ \hline
G_2&2^2\,3&2,3\\
F_4&2^7\,3^2&2,3\\
E_6&2^7\,3^4\,5&2,3,5\\
E_7&2^{10}\,3^4\,5\,7&2,3,5,7\\
E_8&2^{14}\,3^5\,5^2\,7&2,3,5,7.
\end{array}
\]
For these types the condition \(p\nmid|W_G|\) is the condition
\(p>b(\Phi)\) of \eqref{fl:eq:root-bound-values}.

\begin{proof}[Proof of Theorem~\ref{fl:thm:semisimple-elliptic}]
If \(G\) is trivial, the constant function one is the required
form. Otherwise let \(G^{\mathrm{sc}}=\prod_{a\in A}G_a\) be the
simply connected cover of $G$, with the \(G_a\) simple, and let
\[
 \mathsf a:\widehat G\longrightarrow
       \widehat{G^{\mathrm{sc}}}
       =\prod_{a\in A}\widehat G_a,\qquad
 \sigma_a=\pr_a\mathsf a\sigma .
\]

\step{1}{the parameters of the factors} The map \(\mathsf a\) is a central
isogeny of groups over a field of characteristic zero, so it
induces an isomorphism of Lie algebras compatible with the adjoint
actions, and
\[
 \Lie C_{\widehat G}(\sigma)
   \simeq\bigoplus_{a\in A}
                 \Lie C_{\widehat G_a}(\sigma_a).
\]
The left-hand side is zero because $\sigma$ is elliptic. So each
\(\sigma_a\) is elliptic. It is semisimple because the image of a
reductive group under a homomorphism is reductive, and it is
continuous and finitely ramified.

\step{2}{the factors} For each $a$ the cuspidal excursion summand of $\sigma_a$ on $G_a$ is nonzero at some finite level: for
a factor of type $G_2$, $F_4$, $E_6$, $E_7$ or $E_8$ by
Theorem~\ref{rw:thm:intro-geometric}, whose hypothesis
holds since $p>b(G)\ge b(G_a)$, and for the other factors by
Theorem~\ref{rw:thm:intro-classical}. The summand
has finite dimension, so it contains a joint eigenvector \(v_a\)
of the excursion operators (see the remark after
Definition~\ref{fl:def:full-excursion-summand}).

\step{3}{the product} Let \(v=\bigotimes_av_a\), a function on
$G^{\mathrm{sc}}(F)\backslash G^{\mathrm{sc}}(\mathbb A_F)$. It is
not zero: evaluate it at a point whose components are points where
the \(v_a\) do not vanish. It is cuspidal: a proper parabolic
subgroup of a product is proper in at least one factor, and the
constant term of $v$ along it has as a factor a constant term of
the corresponding cusp form $v_a$. It is an eigenvector of the
excursion operators with character \(\nu_{\mathsf a\sigma}\): for every
finite set $I$ of legs, the ring of functions on
$\widehat{G^{\mathrm{sc}}}{}^I$ invariant under left and right
diagonal translation is the tensor product of the corresponding
rings of the factors, since each factor acts on its own
coordinates only; so every excursion operator of
$G^{\mathrm{sc}}$ is a sum of products of excursion operators of
the factors, and it acts on $v$ by its value at $\mathsf a\sigma$.

\step{4}{the isogenous group $G$} By
Theorem~\ref{fl:thm:arithmetic-central-bridge}, applied to
$G=G^{\mathrm{sc}}/C$ and to the summand of $\mathsf a\sigma$ which
contains $v$, the cuspidal excursion summand of \(\sigma\) on
\(G\) is nonzero. The theorem gives the parameter
$\sigma$ itself, and not only its image $\mathsf a\sigma$. A joint
eigenvector in this summand is the form \(\varphi_\sigma\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{rw:cor:intro-hecke}]
Let $S$ contain the places at which $\sigma$ is ramified and those
at which the component of $K$ is not $G(\mathcal O_v)$. For
$v\notin S$ and a representation $V$ of $\widehat G$, the excursion
operator attached to $V$ and $\Frob_v$ is the Hecke operator
$h_{V,v}$ which corresponds to $V$ under the Satake isomorphism
(Input~\ref{rw:in:vlafforgue}). So
\[
 h_{V,v}\varphi_\sigma=\operatorname{Tr}(\sigma(\Frob_v);V)\,
 \varphi_\sigma .
\]
The representation of $G(\mathbb A_F)$ generated by
$\varphi_\sigma$ is contained in the space of cusp forms, so it is
semisimple. Let $\pi$ be an irreducible constituent on which
$\varphi_\sigma$ has a nonzero projection. The projection commutes
with $G(\mathbb A_F)$, hence with the Hecke operators. Its value on
$\varphi_\sigma$ is therefore, for every $v\notin S$, a nonzero
vector of $\pi$ fixed by $G(\mathcal O_v)$ on which the spherical
Hecke algebra at $v$ acts through the same character.
\end{proof}

\subsection{Reductive groups and the central character}

\begin{proof}[Proof of Theorem~\ref{fl:thm:main}]
By Corollary~\ref{fl:cor:elliptic-minimal-levi-parameter} we may
write \(\sigma=i\sigma_M\), where
\(i:\widehat M\hookrightarrow\widehat G\) is the inclusion of a
minimal Levi subgroup containing the image and \(\sigma_M\) is
elliptic as a parameter of $M$.

\step{1}{the derived group of $M$} Let
\(\beta_M:\widehat M\to\widehat{M_{\mathrm{der}}}\) be the
projection dual to the inclusion of the derived group; its kernel
is the connected centre of $\widehat M$. The parameter
$\beta_M\sigma_M$ is elliptic. Indeed, if it were not, it would
factor through a proper Levi subgroup of
$\widehat{M_{\mathrm{der}}}$ by
Proposition~\ref{fl:prop:reductive-centralizer}; the inverse image
of that subgroup in $\widehat M$ is a proper Levi subgroup of
$\widehat M$, defined by the same set of simple roots, and it
contains the image of $\sigma_M$, which contradicts the minimality
of $\widehat M$.

\step{2}{a cusp form on $M$} Since \(p>b(M)\),
Theorem~\ref{fl:thm:semisimple-elliptic} gives a nonzero cuspidal excursion summand of \(\beta_M\sigma_M\) on
\(M_{\mathrm{der}}\); if \(M_{\mathrm{der}}\) is trivial, the
constant function one. By Lemma~\ref{fl:lem:derived-extension}
there is a nonzero cuspidal joint eigenfunction $\varphi_M$ on
\(M\) with parameter \(\sigma_M\) and connected central character
\(\omega_{\sigma_M}\). That lemma allows a central character of
infinite order, which it treats by a twist by a character of the
degree; so no condition on the central character is needed here.

\step{3}{transfer to $G$} If \(M=G\), then $\sigma$ is elliptic
and $\varphi_M$ is the required cusp form. Otherwise
Theorem~\ref{fl:thm:eisenstein-full-label} gives a function
\(\varphi_\sigma\in\mathcal A^{\mathrm{cont}}(G)\) which is not
cuspidal, in particular not zero, and which satisfies \eqref{fl:eq:main-full-label} for all tuples of elements
of $\Gamma_F$ and has connected central character
\(\omega_\sigma\). It is an automorphic form by
Corollary~\ref{fl:cor:excursion-space-automorphicity}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:central-period-realization}]
(1) The form \(\varphi_\sigma\) constructed above has connected
central character \(\omega_\sigma\). If this character is trivial
on \(\Xi\), then \(\varphi_\sigma\) is invariant under $\Xi$, and
by Corollary~\ref{fl:cor:weil-to-galois-nonzero} and the last
assertion of Theorem~\ref{fl:thm:eisenstein-full-label} it lies in
\(\mathcal A_\Xi(G)\).

(2) If $\omega_\sigma|_\Xi=1$, the cusp form of (1) is a nonzero
element of the summand. Conversely, suppose that the summand is
not zero. By Proposition~\ref{fl:prop:connected-central-character}
the connected centre acts on it through \(\omega_\sigma\). On the
other hand the translation by an element \(\xi\) of \(\Xi\) is the
identity on functions on \(G(F)\backslash G(\mathbb A_F)/\Xi\).
Since the summand is not zero, \(\omega_\sigma(\xi)=1\).
\end{proof}

The characteristic of $F$ enters the proof of
Theorem~\ref{fl:thm:main} only through the realization on
\(M_{\mathrm{der}}\), which requires \(p>b(M)\).
Proposition~\ref{fl:prop:levi-root-bound} gives \(b(M)\le b(G)\)
and the sharper bounds for proper Levi subgroups.

\appendix
\section{The partial Frobenius and the constant term}
\label{rw:app:partial-frobenius}

This appendix proves
Proposition~\ref{fl:lem:constant-term-frobenius-normalization}. The
proposition enters the proof of Theorem~\ref{fl:thm:normalized-ct},
and through it the realization of the parameters which are not
elliptic; it is not used for elliptic parameters. The proof is a
computation of normalizations: it determines a power of $q$ and
shows that an auxiliary choice cancels. It is independent of the
rest of the paper, which is why it is placed here. The notation is
that of Section~\ref{fl:sec:constant-term}.

\subsection{The Frobenius of the torsor of jets}

Let $Y\subset X^I$ be an open subset on which the legs, and the
finitely many translates of the legs by powers of Frobenius which
occur in the composite of maps under consideration, are pairwise
distinct. Choose an integer $d$ such that, for all the bounds on
modifications which occur, the action of the groups of jets on
the bounded affine Grassmannians factors through the jets of
order $d$. For $H\in\{G,P,M\}$ let $H_{i,d}$ be the group of jets
of order $d$ at the leg $i$, and put
\[
 U_{i,d}=\ker(P_{i,d}\to M_{i,d}),\qquad
 m_i=\dim U_{i,d},\qquad m=\sum_{i\in I}m_i .
\]
Fix a leg $i$. For $a=1,2$ let $\operatorname{Cht}^a_H$ be the
stack of shtukas of $H$ whose modifications are taken in the order
given by the partition $(\{i\},I\setminus\{i\})$ for $a=1$ and
$(I\setminus\{i\},\{i\})$ for $a=2$. The partial Frobenius
morphism at $i$ maps $\operatorname{Cht}^1_H$ to
$\operatorname{Cht}^2_H$. We write
$\operatorname{LocMod}^a_H$ for the corresponding stacks of local
modifications, the quotients of the bounded affine Grassmannians
by the groups of jets.

The constant-term morphism of Xue is defined by means of the stack
\[
 \operatorname{Cht}^{a,\mathrm{corr}}_M
  =\operatorname{Cht}^a_M
       \times_{\operatorname{LocMod}^a_M}\operatorname{LocMod}^a_P ,
\]
which adds to a shtuka of $M$ the local data of a modification of
$P$-bundles. The map
$\pi_{a,d}:\operatorname{Cht}^a_P\to
\operatorname{Cht}^{a,\mathrm{corr}}_M$ is smooth of relative
dimension $m$ \cite[Lemma~3.1.8 and (3.9)]{XueCusp2020}. The
partial Frobenius morphisms of $P$ and of $M$ are compatible with
these maps, and define
\[
 c:\operatorname{Cht}^1_P\longrightarrow
 \mathcal B'_i=
 \operatorname{Cht}^{1,\mathrm{corr}}_M
   \times_{\operatorname{Fr}^{\mathrm{corr}}_{M,i},
                 \operatorname{Cht}^{2,\mathrm{corr}}_M}
                   \operatorname{Cht}^2_P .
\]
The map $c$ sends a shtuka of $P$ to its image in the corrected
stack for $M$ together with its image under the partial
Frobenius.

\begin{lemma}[Rotation and its relative Frobenius]
\label{fl:lem:constant-term-rotation-square}
The map $c$ is a universal homeomorphism, finite and flat of
degree $q^{m_i}$.
\end{lemma}

\begin{proof}
All fibre products in this proof are taken with their scheme
structures, and the degree of a relative Frobenius morphism is
computed on its fibres as schemes. The \'etale site, and with it
the sheaves, are the same for a scheme and for its reduction.

The proof has two steps. The first recalls, for each of the groups
$G$, $P$ and $M$, the description of a partial Frobenius morphism
as a base change of the relative Frobenius of a torsor under a
group of jets, due to V.~Lafforgue. The second compares these
descriptions for $P$ and for $M$, and this is where the degree
$q^{m_i}$ appears: it is the order of the kernel of Frobenius on a
form of a group of jets of the unipotent radical.

\step{1}{the rotation square} Let $H$ be one of the three groups.
The objects introduced in this step concern the leg $i$ only: they
live over the curve $X-N$ in which this leg varies, and not over
$Y$. Let $Z_H$ be the bounded space of local modifications at one
point, with its action of $H_{i,d}$, and
\[
 \operatorname{LocMod}_{H,i}=[H_{i,d}\backslash Z_H],\qquad
 \mathcal B_{H,i}=\Bun_{H,N}\times\operatorname{LocMod}_{H,i}.
\]
A point of $\operatorname{LocMod}_{H,i}$ is a point $x$ of $X-N$,
a torsor $\mathcal P$ under $H_{i,d}$ and an equivariant map
$\mathcal P\to Z_H$. So $\mathcal B_{H,i}$ carries two torsors
under $H_{i,d}$: the torsor $\mathcal P$, and the torsor
$\mathcal T$ of trivializations of the restriction of the universal
bundle to the divisor $d\,\Gamma_x$. Let $\operatorname{Mod}_{H,i}$
be the stack of modifications $c_1:E_0\dashrightarrow E_1$ at one
point of $X-N$, with the given bound, where $E_1$ has a structure
of level $N$. Sending $c_1$ to the pair formed by $E_1$ and the
local modification of $c_1$ defines a map
\[
 \operatorname{loc}_H:\operatorname{Mod}_{H,i}
   \longrightarrow\mathcal B_{H,i},
\]
and a modification with a given image is the same as an
isomorphism of torsors $\mathcal P\simeq\mathcal T$. So
$\operatorname{loc}_H$ is a torsor under the group scheme
$\mathcal A_H=\underline{\operatorname{Aut}}(\mathcal P)$ over
$\mathcal B_{H,i}$, an inner form of $H_{i,d}$
\cite[Construction~1.8 and Remark~1.11]{VLa18}. This group scheme
is smooth of relative dimension $\dim H_{i,d}$. Let
\[
 F_{\operatorname{Mod}/\mathcal B}:\operatorname{Mod}_{H,i}
 \longrightarrow\operatorname{Mod}_{H,i}^{(q)}
 =\mathcal B_{H,i}\times_{F,\mathcal B_{H,i}}\operatorname{Mod}_{H,i}
\]
be the Frobenius of $\operatorname{Mod}_{H,i}$ relative to
$\mathcal B_{H,i}$, where $F$ is the Frobenius endomorphism of
$\mathcal B_{H,i}$. It is equivariant with respect to the relative
Frobenius of $\mathcal A_H$, a faithfully flat homomorphism whose
kernel $\mathcal A_H[F]$ is finite, locally free of rank
$q^{\dim H_{i,d}}$ and infinitesimal. So
$F_{\operatorname{Mod}/\mathcal B}$ is a torsor under
$\mathcal A_H[F]$.

For a bundle $E$ over $X\times S$, with $S$ a scheme over
$\mathbb F_q$, write
${}^{\tau}E=(\operatorname{id}_X\times\operatorname{Frob}_{q,S})^*E$.
A point of $\operatorname{Cht}^1_H$ consists of legs
$(x_j)_{j\in I}$ in $Y$ and a pair of modifications
\[
 c_1:E_0\dashrightarrow E_1,
 \qquad c_2:E_1\dashrightarrow{}^\tau E_0 ,
\]
the first at the leg $x_i$ and the second at the other legs. Its
image under the partial Frobenius is the pair $(c_2,{}^\tau c_1)$;
the leg $i$ has become $\operatorname{Frob}(x_i)$ and the other legs
are unchanged. Accordingly $\operatorname{Cht}^2_H$ is considered
over the open subset of $X^I$ which is the image of $Y$ under the
Frobenius of the factor $i$. Let
\[
 \mathcal T'_H=\operatorname{Cht}^2_H
   \times_{\operatorname{LocMod}_{H,i},F}\operatorname{LocMod}_{H,i},
\]
where the map from $\operatorname{Cht}^2_H$ is the local
modification of the second modification, the one at the leg $i$,
and $F$ is the Frobenius endomorphism of
$\operatorname{LocMod}_{H,i}$. So a point of $\mathcal T'_H$ is a
point of $\operatorname{Cht}^2_H$, whose second modification we
call $c_{\mathrm{mov}}$, a point $z$ of
$\operatorname{LocMod}_{H,i}$, and an isomorphism between the local
modification of $c_{\mathrm{mov}}$ and $F(z)$. Only the leg $i$ is
involved in $z$; the other legs belong to the point of
$\operatorname{Cht}^2_H$ and are not touched. If $E_1$ is the first
bundle of the point of $\operatorname{Cht}^2_H$, then $b_0=(E_1,z)$
is a point of $\mathcal B_{H,i}$, the target of $c_{\mathrm{mov}}$
is ${}^\tau E_1$, and the data identify
$\operatorname{loc}_H(c_{\mathrm{mov}})$ with
$F(b_0)=({}^\tau E_1,F(z))$. This defines a map from
$\mathcal T'_H$ to $\operatorname{Mod}_{H,i}^{(q)}$. The square
\begin{equation}\label{fl:eq:ct-framed-rotation-square}
\begin{tikzcd}[column sep=large]
 \operatorname{Cht}^{1}_H\arrow[r,"\operatorname{rot}_i"]
    \arrow[d] & \mathcal T'_H\arrow[d]\\
 \operatorname{Mod}_{H,i}
   \arrow[r,"F_{\operatorname{Mod}/\mathcal B}"']
   &\operatorname{Mod}_{H,i}^{(q)}
\end{tikzcd}
\end{equation}
in which the left vertical map is $(c_1,c_2)\mapsto c_1$, the
upper map is the partial Frobenius with $z$ the local
modification of $c_1$, and the lower map is the relative
Frobenius, is $2$-Cartesian. Indeed, a point of the fibre product
consists of $c_1$, of a point $(c_2,c_{\mathrm{mov}})$ of
$\operatorname{Cht}^2_H$ and of an isomorphism
$c_{\mathrm{mov}}\simeq{}^\tau c_1$ which induces the given
identification of local modifications. The target of $c_1$ is the
first bundle $E_1$ of the second datum, and
$c_2:E_1\dashrightarrow{}^\tau E_0$ is then the second modification
of a shtuka in $\operatorname{Cht}^1_H$, whose legs lie in $Y$
because their image under the Frobenius of the factor $i$ lies in
the image of $Y$. This construction is inverse to the map from
$\operatorname{Cht}^1_H$, on objects and on isomorphisms. The
statement is the variant, with trivializations at the target, of
\cite[Proposition~3.4 and Remark~3.5]{VLa18}; the argument does
not use that the group is reductive.

It follows that
$\operatorname{rot}_i:\operatorname{Cht}^1_H\to\mathcal T'_H$ is a
base change of $F_{\operatorname{Mod}/\mathcal B}$. So it is
representable, finite and locally free of degree
$q^{\dim H_{i,d}}$, and it is a torsor under the pullback of
$\mathcal A_H[F]$.

\step{2}{the map $c$} A point of $\mathcal B'_i$ consists of a
shtuka $(c_1^M,c_2^M)$ of $M$ in $\operatorname{Cht}^1_M$, of local
modifications of $P$-bundles at the legs which lift those of this
shtuka, of a shtuka $s'$ of $P$ in $\operatorname{Cht}^2_P$, and of
an identification of the images of these data in
$\operatorname{Cht}^{2,\mathrm{corr}}_M$. Let $z_P$ be the local
modification of $P$-bundles at the leg $i$, and $z_M$ its image.
Then $(s',z_P)$ is a point of $\mathcal T'_P$, and by step~1 for
$H=P$ the shtukas of $P$ with image $(s',z_P)$ under
$\operatorname{rot}_i$ form a torsor $\mathcal R_P$ under
$\mathcal A_P[F]$, the fibre of
$F_{\operatorname{Mod}/\mathcal B}$ for $P$. In the same way the
image of $(s',z_P)$ in $\mathcal T'_M$ defines a torsor
$\mathcal R_M$ under $\mathcal A_M[F]$, of which the shtuka
$(c_1^M,c_2^M)$ is a point. The fibre of $c$ over the given point
of $\mathcal B'_i$ is the fibre over this point of the map
$\mathcal R_P\to\mathcal R_M$ induced by $P\to M$: a shtuka of $P$
in $\operatorname{Cht}^1_P$ lies over the given point of
$\mathcal B'_i$ if and only if its image under
$\operatorname{rot}_i$ is $(s',z_P)$ and its image in
$\operatorname{Cht}^1_M$ is $(c_1^M,c_2^M)$.

The map $\mathcal R_P\to\mathcal R_M$ is equivariant with respect
to the homomorphism $\mathcal A_P[F]\to\mathcal A_M[F]$. Since
$P_{i,d}$ is the semidirect product of $U_{i,d}$ and $M_{i,d}$,
compatibly with Frobenius, the homomorphism
$\mathcal A_P\to\mathcal A_M$ is smooth and surjective, its kernel
$\mathcal U$ is a form of $U_{i,d}$, and
\[
 1\longrightarrow\mathcal U[F]\longrightarrow\mathcal A_P[F]
 \longrightarrow\mathcal A_M[F]\longrightarrow1
\]
is an exact sequence of finite locally free group schemes: locally
for the flat topology it is the sequence of the Frobenius kernels
of $U_{i,d}$, $P_{i,d}$ and $M_{i,d}$. So the fibres of
$\mathcal R_P\to\mathcal R_M$ are torsors under $\mathcal U[F]$,
which is finite, locally free of rank $q^{\dim U_{i,d}}=q^{m_i}$,
and infinitesimal. This holds over every scheme mapping to
$\mathcal B'_i$. Therefore $c$ is representable, finite and locally
free of degree $q^{m_i}$, and a universal homeomorphism.

As a check, the composite of $c$ with the map
$\mathcal B'_i\to\mathcal T'_P$ which sends a point as above to
$(s',z_P)$ is $\operatorname{rot}_i$ for $P$, of degree
$q^{\dim P_{i,d}}$; and $\mathcal B'_i\to\mathcal T'_P$ is a base
change of $\operatorname{rot}_i$ for $M$, of degree
$q^{\dim M_{i,d}}$. The quotient of the two degrees is $q^{m_i}$.
\end{proof}

\begin{lemma}[The trace of the map $c$]
\label{fl:lem:constant-term-rotation-trace}
Let $\pi_0=\pi_{1,d}$, and let
$\pi_1:\mathcal B'_i\to\operatorname{Cht}^{1,\mathrm{corr}}_M$ be
the base change of $\pi_{2,d}$, so that $\pi_0=\pi_1c$. Under the
purity isomorphisms for the smooth maps $\pi_0$ and $\pi_1$, the
trace map of $\pi_0$ composed with the pullback by $c$ is
$q^{m_i}$ times the trace map of $\pi_1$. The same holds after any
base change.
\end{lemma}

\begin{proof}
Both $\pi_0$ and $\pi_1$ are smooth of relative dimension $m$.
The constant-term morphism uses the trace map
\[
 (\pi_0)_!(\pi_0)^*[2m](m)
       \simeq(\pi_0)_!(\pi_0)^!
       \xrightarrow{\epsilon_{\pi_0}}\operatorname{id},
\]
as in \cite[(3.22)--(3.23)]{XueCusp2020}. Write $\pi_0=\pi_1c$.
For a sheaf $\mathcal K$ pulled back from
$\operatorname{Cht}^{1,\mathrm{corr}}_M$ to $\mathcal B'_i$, the
purity isomorphisms of $\pi_0$ and $\pi_1$ identify the
comparison between the two trace maps with
\begin{equation}\label{fl:eq:ct-finite-flat-coefficient-trace}
 c_!c^*\mathcal K\xrightarrow{c_!\operatorname{cl}_c}
 c_!c^!\mathcal K\xrightarrow{\epsilon_c}\mathcal K,
\end{equation}
where $\operatorname{cl}_c$ is the fundamental class of the
finite flat map $c$; this follows from the rule
$\epsilon_{\pi_0}=\epsilon_{\pi_1}\circ(\pi_1)_!\epsilon_c$ for
the composition of trace maps. For a finite flat map, the
adjunction map $\mathcal K\to c_*c^*\mathcal K$ followed by
\eqref{fl:eq:ct-finite-flat-coefficient-trace} is multiplication
by the degree \cite[Theorem~0.2.1 and (0.3.2)]{Laumon1976}, which
is $q^{m_i}$ by
Lemma~\ref{fl:lem:constant-term-rotation-square}. For the
constant sheaf this is an identity between maps of sheaves in
degree zero, because $c$ is a finite universal homeomorphism. The
projection formula gives it for every $\mathcal K$, complexes
included. Therefore
\[
 \operatorname{tr}_{\pi_0}\circ c^{*}
       =q^{m_i}\operatorname{tr}_{\pi_1}.
\]
Only the leg $i$ contributes, since the maps on the
trivializations at the other legs are the same on the two sides.
Base change preserves the purity isomorphisms and the trace maps,
and so does an isomorphism of the trivializations.
\end{proof}

\subsection{Proof of the proposition}

\begin{proof}[Proof of Proposition~\ref{fl:lem:constant-term-frobenius-normalization}]
Step~1 fixes the notation. The computation is in step~2. The square
formed by the constant-term maps and the partial Frobenius
morphisms is not Cartesian, and the factor $q^{-n_i/2}$ of
\eqref{fl:eq:ct-coefficient-rotation-identity} is the product of
the factor $q^{m_i}$ of
Lemma~\ref{fl:lem:constant-term-rotation-trace} and of the twist
$q^{-n_i/2-m_i}$ of the sheaves. Step~3 passes to cohomology.

\step{1}{notation, and the map of coefficients} We work over $Y$
and over its image under the Frobenius of the factor $i$. For
$H\in\{G,P,M\}$ let $\operatorname{LocMod}_H$ be the stack of local
modifications at all the legs, which over these open subsets is
the product over $j\in I$ of the stacks
$\operatorname{LocMod}_{H,j}$ of the proof of
Lemma~\ref{fl:lem:constant-term-rotation-square}. Let
\[
 \epsilon^a_H:\operatorname{Cht}^a_H\to\operatorname{LocMod}_H,
 \qquad
 \iota:\operatorname{LocMod}_P\to\operatorname{LocMod}_G,
 \qquad
 \rho:\operatorname{LocMod}_P\to\operatorname{LocMod}_M
\]
be the maps which take local modifications and which are induced
by $P\subset G$ and $P\to M$, and let $\Phi_H$ be the endomorphism
of $\operatorname{LocMod}_H$ which is the Frobenius endomorphism of
the factor $i$ and the identity on the other factors. The maps
$\iota$ and $\rho$ commute with $\Phi$, and
\begin{equation}\label{rw:eq:ct-local-frobenius}
 \epsilon^2_H\circ\operatorname{Fr}_{H,i}
   =\Phi_H\circ\epsilon^1_H ,
\end{equation}
because the local modification of ${}^\tau c_1$ is the image under
Frobenius of that of $c_1$.

Let $\mathcal S_G$ be the Satake sheaf of $V$ on
$\operatorname{LocMod}_G$, an exterior product over the legs, and
$\mathcal S_M=\bigoplus_\mu\mathcal S_{M,\mu}$ that of
$\operatorname{Res}V$, decomposed according to the weights
$\mu=(\mu_j)_{j\in I}$ of the centre of $\widehat M^I$. Every sheaf
$\mathcal K$ on a stack over $\mathbb F_q$ has a canonical
isomorphism with its pullback by the Frobenius endomorphism of the
stack, and these isomorphisms are compatible with pullbacks, with
direct images with proper supports and with base change. Applied to
the factor $i$ they give isomorphisms
\[
 \phi_G:\Phi_G^*\mathcal S_G\simeq\mathcal S_G,\qquad
 \phi_M:\Phi_M^*\mathcal S_M\simeq\mathcal S_M .
\]
By \eqref{rw:eq:ct-local-frobenius} they induce isomorphisms
$\operatorname{Fr}_{H,i}^*\mathcal F^2_H\simeq\mathcal F^1_H$ for
the sheaves $\mathcal F^a_H=(\epsilon^a_H)^*\mathcal S_H$ on the
stacks of shtukas, and the partial Frobenius map $F^H_i$ on
cohomology is the pullback by $\operatorname{Fr}_{H,i}$ followed by
this isomorphism \cite[\S\S3 and~4.3]{VLa18}. For the constant
sheaf $E(a)$ on a stack over $\mathbb F_q$ the canonical
isomorphism is the action of the geometric Frobenius, that is,
multiplication by $q^{-a}$ when $E(a)$ is identified with its
pullback as a sheaf coming from $\operatorname{Spec}\mathbb F_q$.

Lemma~\ref{fl:lem:constant-term-arithmetic-restriction}, together
with the fact that the cohomology with compact supports of the
classifying stack of $U_{j,d}$ is $E[2m_j](m_j)$
\cite[(3.18)]{XueCusp2020}, gives an isomorphism of sheaves on
$\operatorname{LocMod}_M$
\begin{equation}\label{rw:eq:ct-local-iso}
 \lambda:\rho_!\iota^*\mathcal S_G\simeq
 \bigoplus_\mu\mathcal S_{M,\mu}\otimes\mathcal L_\mu,
 \qquad
 \mathcal L_\mu=\bigotimes_{j\in I}
     E[n_{\mu_j}+2m_j]\bigl(\tfrac{n_{\mu_j}}2+m_j\bigr),
\end{equation}
which is an exterior product over the legs of isomorphisms defined
over $\mathbb F_q$. Let
$\widetilde\rho_a:\operatorname{Cht}^{a,\mathrm{corr}}_M\to
\operatorname{Cht}^a_M$ and
$\widetilde\epsilon_a:\operatorname{Cht}^{a,\mathrm{corr}}_M\to
\operatorname{LocMod}_P$ be the two projections, so that the map
$\pi^a:\operatorname{Cht}^a_P\to\operatorname{Cht}^a_M$ is
$\widetilde\rho_a\pi_{a,d}$ and
$\epsilon^a_P=\widetilde\epsilon_a\pi_{a,d}$. The map of
coefficients which defines the constant-term morphism
\cite[(3.18)--(3.23)]{XueCusp2020} is the composite
\begin{equation}\label{rw:eq:ct-coefficient-map}
\begin{aligned}
 \kappa_a:\ (\pi^a)_!(\epsilon^a_P)^*\iota^*\mathcal S_G
 &=(\widetilde\rho_a)_!(\pi_{a,d})_!\pi_{a,d}^*
       \widetilde\epsilon_a^*\iota^*\mathcal S_G\\
 &\xrightarrow{\ \operatorname{tr}\ }
   (\widetilde\rho_a)_!\widetilde\epsilon_a^*\iota^*
        \mathcal S_G[-2m](-m)\\
 &\xrightarrow{\ \sim\ }
   (\epsilon^a_M)^*\rho_!\iota^*\mathcal S_G[-2m](-m)\\
 &\xrightarrow{\ \lambda\ }
   \bigoplus_\mu\mathcal F^a_{M,\mu}[n_\mu]\bigl(\tfrac{n_\mu}2\bigr),
\end{aligned}
\end{equation}
where the first map is the trace map of the smooth map
$\pi_{a,d}$, the second is the base change isomorphism of the
Cartesian square which defines
$\operatorname{Cht}^{a,\mathrm{corr}}_M$, and in the third the
twist $(m)$ of $\mathcal L_\mu$ is cancelled against $(-m)$; here
$n_\mu=\sum_jn_{\mu_j}$. The component of
$\mathsf{CT}^{\mathrm{geo}}$ on the summand $\mu$ is obtained by
identifying $E(n_\mu/2)$ with $E$; these identifications are chosen
once and for all, compatibly with tensor products.

\step{2}{the identity of maps of sheaves} We claim that, on the
summand of weight $\mu$,
\begin{equation}\label{fl:eq:ct-coefficient-rotation-identity}
 \kappa_1\circ(\pi^1)_!(\epsilon^1_P)^*\iota^*(\phi_G)
      \circ\mathrm{BC}
 =q^{-n_i/2}\,\phi_M\circ\operatorname{Fr}_{M,i}^*(\kappa_2),
 \qquad n_i=n_{\mu_i},
\end{equation}
as maps from
$\operatorname{Fr}_{M,i}^*(\pi^2)_!(\epsilon^2_P)^*\iota^*\mathcal S_G$
to $\mathcal F^1_{M,\mu}[n_\mu]$. Here $\mathrm{BC}$ is the base
change map of the commutative square formed by $\pi^1$, $\pi^2$
and the partial Frobenius morphisms of $P$ and of $M$: the pullback
of sheaves along the map from $\operatorname{Cht}^1_P$ to the fibre
product. The square is not Cartesian, and this is the point of the
computation. We compare the three maps of
\eqref{rw:eq:ct-coefficient-map} for $a=1$ and $a=2$ in turn.

(a) \emph{The trace map.} The square formed by $\pi_{1,d}$,
$\pi_{2,d}$ and the partial Frobenius morphisms factors through
the Cartesian square with corner $\mathcal B'_i$ and the map $c$.
The trace map of $\pi_{2,d}$ is compatible with the base change to
$\mathcal B'_i$, and by
Lemma~\ref{fl:lem:constant-term-rotation-trace} the trace map of
$\pi_{1,d}=\pi_1c$ composed with the pullback by $c$ is $q^{m_i}$
times the trace map of $\pi_1$. Hence, for every sheaf $\mathcal K$
on $\operatorname{Cht}^{2,\mathrm{corr}}_M$,
\[
 \operatorname{tr}_{\pi_{1,d}}\circ\mathrm{BC}_d
   =q^{m_i}\,(\operatorname{Fr}^{\mathrm{corr}}_{M,i})^*
        (\operatorname{tr}_{\pi_{2,d}})
\]
as maps from
$(\operatorname{Fr}^{\mathrm{corr}}_{M,i})^*(\pi_{2,d})_!\pi_{2,d}^*
\mathcal K$ to
$(\operatorname{Fr}^{\mathrm{corr}}_{M,i})^*\mathcal K[-2m](-m)$,
where $\mathrm{BC}_d$ is the base change map of the square. In this
identity the sheaf $E(-m)$ is identified with its pullback as a
sheaf coming from $\operatorname{Spec}\mathbb F_q$; the partial
Frobenius morphisms are morphisms of stacks over $\mathbb F_q$.

(b) \emph{The base change isomorphism.} The Cartesian squares
which define $\operatorname{Cht}^{1,\mathrm{corr}}_M$ and
$\operatorname{Cht}^{2,\mathrm{corr}}_M$ are the two ends of a
commutative cube whose other edges are
$\operatorname{Fr}^{\mathrm{corr}}_{M,i}$,
$\operatorname{Fr}_{M,i}$, $\Phi_P$ and $\Phi_M$. Base change maps
for composite squares are composites of base change maps. So the
second map of \eqref{rw:eq:ct-coefficient-map} transforms the base
change map of $\widetilde\rho$ with respect to the partial
Frobenius morphisms into the pullback by $\epsilon^1_M$ of the
base change map of $\rho$ with respect to $\Phi_P$ and $\Phi_M$.

(c) \emph{The local isomorphism.} Since the canonical isomorphisms
with Frobenius pullbacks are compatible with $\iota^*$, with
$\rho_!$ and with base change, the isomorphism
$\rho_!\iota^*(\phi_G)$, composed with the base change map of
$\rho$ with respect to $\Phi$, is the canonical isomorphism of the
sheaf $\rho_!\iota^*\mathcal S_G$ for the factor $i$. The
isomorphism $\lambda$ of \eqref{rw:eq:ct-local-iso} is an exterior
product of isomorphisms defined over $\mathbb F_q$, so it
transforms this canonical isomorphism into that of the right-hand
side, which on the summand $\mu$ is the tensor product of $\phi_M$
and of the canonical isomorphism of the factor $i$ of
$\mathcal L_\mu$. By step~1 the latter is multiplication by
\[
 q^{-n_i/2-m_i}.
\]

Combining (a), (b) and (c): the composite on the left of
\eqref{fl:eq:ct-coefficient-rotation-identity} is
$\phi_M\circ\operatorname{Fr}_{M,i}^*(\kappa_2)$ multiplied by
\[
 q^{m_i}\cdot q^{-n_i/2-m_i}=q^{-n_i/2},
\]
in which the auxiliary dimension $m_i$ has cancelled, in agreement
with the fact that the constant-term morphism does not depend on
$d$. The shifts do
not enter an identity between maps of sheaves; their effect on
trace functions is discussed in Remark~\ref{rw:rem:signed-satake}.

It remains to pass to cohomology with compact supports. Fix the
degree of the $M$-bundle at the target and use the bounded
correspondences of \cite[\S3.5]{XueCusp2020}. On the dense open
subset of Proposition~3.5.3 of that paper the pullback from $G$ to
$P$ is the pullback along a proper map of the correspondence.
Without a central lattice the same proper maps are obtained on the
open and closed components of given degree of the correspondence
with a central lattice. For the partial Frobenius maps take the inverse
image of the bounded stack at the target, as in
\cite[\S4.3]{VLa18}, and extend by zero to a larger bound which
contains it. The comparison of trace maps and base change maps
above is compatible with these restrictions and with the
extensions by zero when the bound increases
\cite[\S3.5.9]{XueCusp2020}. Hence \eqref{fl:eq:ct-coefficient-rotation-identity} passes to
the limit. This is an identity on the generic stalk, which is
where the partial Frobenius maps enter the construction of the
action of $W_F^I$. Over the diagonals no Frobenius is involved:
there the constant-term morphism is compatible with fusion by
Lemma~\ref{fl:lem:constant-term-arithmetic-restriction} and
\cite[Lemma~4.1.5]{XueHecke2020}, and on the diagonal the summand
of weight $\mu$ lies in the summand whose weight is the sum of the
$\mu_j$, with $n$ additive.

\step{3}{normalization} The constant-term morphism on cohomology
is the pullback from the shtukas of $G$ to those of $P$, which
commutes with the partial Frobenius maps, followed by the direct
image of $\kappa_a$. The partial Frobenius morphism of $M$ maps the
shtukas of degree $\nu$ whose modification at the leg $i$ has
weight $\mu_i$ to shtukas of degree $\nu-\mu_i$. So taking
cohomology in \eqref{fl:eq:ct-coefficient-rotation-identity} gives
the first formula of the proposition. With the factor of
Lemma~\ref{fl:lem:constant-term-haar-measure},
\[
 \begin{aligned}
 c_U\delta_P(\nu)^{1/2}
       \mathsf{CT}^{\mathrm{geo}}_\nu F_i^G
 &=F_i^M c_U\delta_P(\nu)^{1/2}q^{-n_i/2}
                  \mathsf{CT}^{\mathrm{geo}}_{\nu-\mu_i}\\
 &=F_i^M c_U\delta_P(\nu-\mu_i)^{1/2}
                  \mathsf{CT}^{\mathrm{geo}}_{\nu-\mu_i},
 \end{aligned}
\]
because $\delta_P(\nu-\mu_i)=q^{-n_i}\delta_P(\nu)$. This is the
second assertion. Note finally that for a shtuka the sum of the
$\mu_i$ has image zero in the cocharacter group of
$M/M_{\mathrm{der}}$, because the pullback by Frobenius does not
change the degree of a bundle. So the sum of the shifts $[-n_i]$
is zero, and the constant-term morphism preserves the
cohomological degree.
\end{proof}

\begin{remark}
The map $c$ of Lemma~\ref{fl:lem:constant-term-rotation-square}
is a universal homeomorphism, so it induces an equivalence of
\'etale sites. Its trace map is nevertheless multiplication by
its degree $q^{m_i}$ and not the identity, and this is the factor
that cancels the dependence on the order of the jets.
\end{remark}

\begin{remark}[Signs of trace functions]\label{rw:rem:signed-satake}
Proposition~\ref{fl:lem:constant-term-frobenius-normalization} is an
identity between maps of cohomology groups, and no sign occurs in
it. Signs occur when Satake sheaves are replaced by functions. The
shift by $n_i$ multiplies the trace function of
Section~\ref{fl:app:conventions} by $(-1)^{n_i}$, and a negative
half Tate twist cannot absorb this sign at all places, since at a
place of degree $d$ it would contribute $(-1)^d$. The function
attached to a Satake sheaf $\mathcal S$ supported on a connected
component $c$ of the affine Grassmannian is therefore taken with
the sign of \cite[before Remark~1.21]{VLa18}:
\[
 h_{\mathcal S}=(-1)^{p_G(c)}t_{\mathcal S},\qquad
 p_G(c)=\langle2\rho_G,\lambda\rangle\bmod2
 \quad\text{for }\lambda\in c .
\]
This sign is multiplicative for convolution, and with it the
function of the sheaf attached to $V$ is the element of the
spherical Hecke algebra whose Satake transform is the character of
$V$. For example, for $\mathrm{PGL}_2$ and the minuscule coweight
the intersection complex has trace $-q_v^{-1/2}$ on its support,
and the function is $q_v^{-1/2}$ there; here $q_v$ is the
cardinality of the residue field of the place at which the trace
is taken. In the
restriction at the leg $i$, the component $\mu_i$ of the
modifications of $M$ lies over a component $c$ of the
modifications of $G$, and $n_i\equiv p_G(c)-p_M(\mu_i)\pmod2$ by
the definition of $n_i$. So the three signs $(-1)^{p_G(c)}$,
$(-1)^{n_i}$ and $(-1)^{p_M(\mu_i)}$ cancel, and the comparison of
functions has the factor $q_v^{-n_i/2}$ and no sign.
For a semisimple simply connected group, in particular in
\cite{HuII}, all coweights lie in the coroot
lattice and $p_G=0$.
\end{remark}

\begin{remark}[A check on the normalization]
\label{rw:rem:ct-normalization-check}
In Proposition~\ref{fl:lem:constant-term-frobenius-normalization} the
scalar $q^{-n_i/2}$ appears when the
Satake sheaves of $M$ are normalized to weight zero at each leg
separately, and the degree changes from $\nu$ to $\nu-\mu_i$
because the partial Frobenius replaces the first bundle of a shtuka
by the second. Both can be checked on Hecke operators. For
an excursion operator which is a Hecke operator at an unramified
place, Theorem~\ref{fl:thm:normalized-ct} says that
$\mathsf{CT}^{\mathrm{nor}}_P$ intertwines a spherical Hecke
operator of $G$ with its image under the homomorphism of Hecke
algebras which corresponds to the restriction of representations
from $\widehat G$ to $\widehat M$. That homomorphism is the
Satake transform with the factor $\delta_P^{1/2}$, and the
statement is the classical one: if $\varphi$ lies in a
representation induced from $\pi\otimes\delta_P^{1/2}$, then
$m\mapsto\delta_P(m)^{-1/2}\varphi(mg)$ transforms according to
$\pi$. With another power of $q$ in
Proposition~\ref{fl:lem:constant-term-frobenius-normalization} the
exponent of $\delta_P$ would be different.

Here is the check in the simplest case, by counting. Let
$G=\mathrm{GL}_2$ and $P$ the upper triangular subgroup, so that
$\mathsf{CT}^{\mathrm{geo}}h(L_1,L_2)$ is the sum of $h(E)$ over
the extensions $E$ of $L_2$ by $L_1$, divided by
$|\operatorname{Hom}(L_2,L_1)|$, and
$\delta_P(L_1,L_2)=q^{\deg L_1-\deg L_2}$. Let $v$ be a place of
degree one, and $T_v$ the Hecke operator of the double coset which
enlarges lattices; it is the transpose of the one which shrinks
them. It sums a function over the
$q+1$ bundles $E'\supset E$ with $E'/E$ of length one at $v$. For
an extension $E$, one of these bundles is the pushout of $E$ along
$L_1\to L_1(v)$, and the other $q$ are extensions of $L_2(v)$ by
$L_1$. The pushout map
$\operatorname{Ext}^1(L_2,L_1)\to\operatorname{Ext}^1(L_2,L_1(v))$
is surjective with kernel of order
$q\,|\operatorname{Hom}(L_2,L_1)|/|\operatorname{Hom}(L_2,L_1(v))|$,
by the cohomology sequence of
$0\to L_2^{-1}L_1\to L_2^{-1}L_1(v)\to k_v\to0$. And the pairs
$E\subset E'$ of the second kind correspond, by pullback along
$L_2\to L_2(v)$, to the extensions $E'$ of $L_2(v)$ by $L_1$, with
the same automorphisms. Hence
\[
 \mathsf{CT}^{\mathrm{geo}}(T_vh)(L_1,L_2)
 =q\,\mathsf{CT}^{\mathrm{geo}}h(L_1(v),L_2)
  +\mathsf{CT}^{\mathrm{geo}}h(L_1,L_2(v)).
\]
Since
$\delta_P(L_1(v),L_2)=q\,\delta_P(L_1,L_2)$ and
$\delta_P(L_1,L_2(v))=q^{-1}\delta_P(L_1,L_2)$, the two
coefficients are $q^{1/2}(\delta_P(m')/\delta_P(m))^{1/2}$, where
$m'$ is the pair on the right. So
$\delta_P^{1/2}\mathsf{CT}^{\mathrm{geo}}$ intertwines
$q^{-1/2}T_v$ with the sum of the two translations, as the proposition
says: the coefficient of the term in which the degree of the
$M$-bundle is changed by $-\mu$ is $q^{-n_\mu/2}$ times the
symmetric one.
\end{remark}

\section*{Notation}
\addcontentsline{toc}{section}{Notation}
\markboth{Notation}{}
\label{rw:sec:notation}
The table lists notation used in more than one section, with the
place where it is introduced.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
                    >{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\toprule
Notation & Meaning and location \\
\midrule
\endfirsthead
\toprule
Notation & Meaning and location \\
\midrule
\endhead
\bottomrule
\endfoot
\(X,F,\Gamma_F,W_F\) & The original curve, its function field, its
absolute Galois group and its Weil group
(Sections~\ref{fl:sec:introduction} and~\ref{fl:sec:parameters-parameters}).\\
\(p,q,\ell,k\) & The geometric characteristic, size of the constant
field, coefficient prime, and \(k=\overline{\mathbb Q}_\ell\).\\
\(E,\mathcal O_E\) & A finite extension of \(\mathbb Q_\ell\) and
its ring of integers (Section~\ref{fl:sec:compact-foundations}).\\
\(\deg_F,d_v\) & Arithmetic Galois degree and the degree of a closed
point \(v\); geometric Frobenius at \(v\) has degree \(-d_v\).\\
\(\operatorname{Fr}_q,\Frob_q\) & The \(q\)-power map of a scheme
and geometric Frobenius acting on sheaf cohomology, respectively.\\
\(G,\widehat G,M,\widehat M\) & The split group, its dual, a Levi
subgroup and the corresponding dual Levi.\\
\(K_N,\mathscr H_{G,u,\mathcal O_E}\) & The open compact subgroup
of level \(N\) and the integral spherical Hecke algebra at
\(u\notin N\)
(Section~\ref{fl:sec:compact-foundations}).\\
\(\sigma,\nu_\sigma\) & The prescribed parameter and its character
on excursion data, defined by \eqref{fl:eq:main-full-label}.\\
\(\vartheta_G,\sigma^\dagger\) & The Chevalley involution
preserving the pinning, and \(\vartheta_G\sigma\)
(Section~\ref{fl:sec:parameters-parameters}).\\
\(T_G,\Xi,\omega_\sigma\) & The connected centre with its reduced
structure, a central lattice, and the central character of
\(\sigma\) (Definition~\ref{fl:def:central-period-lattice}).\\
\(Q_G,\alpha_G,\beta_G\) & The quotient \(G/G_{\mathrm{der}}\) and
the homomorphisms \(\widehat G\to\widehat T_G\),
\(\widehat G\to\widehat{G_{\mathrm{der}}}\)
\eqref{fl:eq:two-central-maps}.\\
\(\mathsf a\) & The isogeny of dual groups dual to a central
isogeny \(H_0\to G\) (Section~\ref{fl:sec:arithmetic-central}).\\
\(\mathcal A_\Xi(G),\mathcal A^{\rm cont}(G)\) & The functions
invariant under \(\Xi\) with a finite integral spherical orbit, and
the span of the twists of such functions by characters of the
degree
(Definition~\ref{fl:def:parameter-independent-spaces}).\\
\(Y_N,C_{N,\mathcal O}\) & The double coset space of level \(N\)
and the functions with compact support on it
(Section~\ref{fl:sec:compact-foundations}).\\
\(e=(I,f,\boldsymbol\gamma),\ e^\star\) & An excursion datum and
its transpose (Definition~\ref{fl:def:weil-excursion-datum}).\\
\(S_e,S_e^{\mathrm{fun}}\) & The excursion operator on functions
with compact support, and its extension to all functions of finite
level (Definition~\ref{fl:def:function-excursion-action}).\\
\(\mathcal Q_{N,\Xi,u,\mathfrak a}\) & A finite Hecke quotient
(Definition~\ref{fl:def:finite-hecke-model}).\\
\(T_\psi\) & Multiplication by the class-field character of a
central parameter \(\psi\)
(Proposition~\ref{fl:prop:compact-central-twists}).\\
\(c^{\deg_F}\) & The twist by a unit point \(c\) of
\(Z(\widehat G)^\circ\)
(Definition~\ref{fl:def:constant-field-central-homomorphism}).\\
\(\mathsf{CT}^{\mathrm{nor}}_P\) & The normalized constant term
(Section~\ref{fl:sec:constant-term}).\\
\(\iota\) & A fixed isomorphism \(k\simeq\mathbb C\) which maps
\(q^{1/2}\) to the positive square root of \(q\)
(Section~\ref{fl:sec:parameters-parameters}).\\
\end{longtable}
\endgroup

\medskip
The following terms are introduced in this paper, or are used in a
sense fixed here.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}
                    >{\raggedright\arraybackslash}p{.54\textwidth}@{}}
\toprule
Term & Where it is defined \\
\midrule
\endfirsthead
\toprule
Term & Where it is defined \\
\midrule
\endhead
parameter; semisimple; elliptic &
Definition~\ref{fl:def:intro-parameter}\\
excursion datum; excursion character \(\nu_\sigma\) &
Section~\ref{fl:sec:introduction};
Definition~\ref{fl:def:weil-excursion-datum}\\
automorphic form & Section~\ref{fl:sec:introduction}, after
Theorem~\ref{fl:thm:semisimple-elliptic}\\
central lattice; invariant under \(\Xi\) &
Definition~\ref{fl:def:central-period-lattice}\\
excursion summand & Definition~\ref{fl:def:full-excursion-summand}\\
automorphic realization; to realize a parameter &
Section~\ref{fl:sec:introduction}, after \eqref{fl:eq:main-full-label}\\
arithmetic monodromy group; strongly pure of weight zero &
Section~\ref{fl:sec:arithmetic-purity};
Definition~\ref{fl:def:strong-purity}\\
unit point; twist by the field of constants &
Definition~\ref{fl:def:constant-field-central-homomorphism}\\
central lattice; periodization &
Section~\ref{fl:sec:compact-foundations}\\
functions with compact support &
Section~\ref{fl:sec:compact-foundations}\\
finite Hecke quotient; cofinite ideal &
Definition~\ref{fl:def:finite-hecke-model}\\
finite integral spherical orbit &
Definition~\ref{fl:def:finite-integral-orbit}\\
unit-valued Satake parameters &
Definition~\ref{fl:def:unit-satake-support}\\
generalized excursion character; for Weil tuples &
Definition~\ref{fl:def:locally-generalized-weil-label}\\
operator with finite rows & Section~\ref{fl:sec:constant-term}\\
\bottomrule
\end{longtable}
\endgroup

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}
\markboth{Statement on the use of AI}{}

The mathematical arguments of the three papers of this series were
developed with GPT-6 Astra Pro. The papers were then organized and
rewritten with Claude Fable~5.2, and in the course of this several
arguments were replaced or expanded. The three papers were then
reviewed in detail, line by line, by GPT and Claude models, in
sessions which had not taken part in writing them, and the errors
found in this way were corrected.

Boyang Hu organized the work and is responsible for the manuscript.


\begin{thebibliography}{{Ope}26b}

\bibitem[II]{HuII}
B.~Hu.
\newblock Automorphic realization of {L}anglands parameters for split groups
  over global function fields, {II}: {T}he geometric construction.
\newblock Preprint, 2026.

\bibitem[III]{HuIII}
B.~Hu.
\newblock Automorphic realization of {L}anglands parameters for split groups
  over global function fields, {III}: {C}lassical groups.
\newblock Preprint, 2026.

\bibitem[BHKT19]{BHKT2019}
G.~B{\"o}ckle, M.~Harris, C.~Khare, and J.~A. Thorne.
\newblock {$\hat G$}-local systems on smooth projective curves are potentially
  automorphic.
\newblock {\em Acta Mathematica}, 223(1):1--111, 2019.

\bibitem[BL24]{G2BernsteinLapid24}
J.~Bernstein and E.~Lapid.
\newblock On the meromorphic continuation of {Eisenstein} series.
\newblock {\em Journal of the American Mathematical Society}, 37(1):187--234,
  2024.

\bibitem[BMR05]{BMR2005}
M.~Bate, B.~Martin, and G.~R{\"o}hrle.
\newblock A geometric approach to complete reducibility.
\newblock {\em Inventiones Mathematicae}, 161(1):177--218, 2005.
\newblock arXiv:math/0408109.

\bibitem[Car79]{Cartier1979}
P.~Cartier.
\newblock Representations of {$p$}-adic groups: a survey.
\newblock In {\em Automorphic forms, representations and {$L$}-functions
  ({C}orvallis, 1977), {P}art 1}, volume~33 of {\em Proc. Sympos. Pure Math.},
  pages 111--155. Amer. Math. Soc., Providence, RI, 1979.

\bibitem[CF67]{CasselsFrohlich}
J.~W.~S. Cassels and A.~Fr{\"o}hlich, editors.
\newblock {\em Algebraic Number Theory}.
\newblock Academic Press, London, 1967.

\bibitem[Con]{ConradCompactSubgroups}
K.~Conrad.
\newblock {Compact subgroups of $\mathrm{GL}_n(\overline{\mathbb Q}_p)$}.
\newblock Expository note.
\newblock \url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/GLnQpbar.pdf}.

\bibitem[GR25]{GR2025}
D.~Gaitsgory and S.~Raskin.
\newblock Geometric {Langlands} in positive characteristic from characteristic
  zero.
\newblock G\'eom\'etrie Alg\'ebrique et Programme de {Langlands}, un volume en
  l'honneur de {G\'erard Laumon}, electronic publication, 2025.
\newblock arXiv:2508.02237v1.

\bibitem[GRS99]{GRS1999}
D.~Ginzburg, S.~Rallis, and D.~Soudry.
\newblock On explicit lifts of cusp forms from {$\mathrm{GL}_m$} to classical
  groups.
\newblock {\em Annals of Mathematics}, 150(3):807--866, 1999.

\bibitem[GRS11]{GRS2011}
D.~Ginzburg, S.~Rallis, and D.~Soudry.
\newblock {\em The Descent Map from Automorphic Representations of
  {$\mathrm{GL}(n)$} to Classical Groups}.
\newblock World Scientific, 2011.

\bibitem[HLR24]{HLRNormality}
T.~J. Haines, J.~Louren{\c c}o, and T.~Richarz.
\newblock On the normality of {Schubert} varieties: remaining cases in positive
  characteristic.
\newblock {\em Annales Scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  57(3):895--959, 2024.
\newblock arXiv:1806.11001.

\bibitem[Laf02]{LLa02}
L.~Lafforgue.
\newblock Chtoucas de {Drinfeld} et correspondance de {Langlands}.
\newblock {\em Inventiones Mathematicae}, 147(1):1--241, 2002.

\bibitem[Laf18]{VLa18}
V.~Lafforgue.
\newblock Chtoucas pour les groupes r{\'e}ductifs et param{\'e}trisation de
  {Langlands} globale.
\newblock {\em Journal of the American Mathematical Society}, 31(3):719--891,
  2018.
\newblock arXiv:1209.5352v10.

\bibitem[Lau76]{Laumon1976}
G.~Laumon.
\newblock Homologie \'etale.
\newblock {\em Ast\'erisque}, 36--37:163--188, 1976.

\bibitem[Li19]{Li19}
W.-W. Li.
\newblock Contragredient representations over local fields of positive
  characteristic.
\newblock {\em Algebra \& Number Theory}, 13(5):1197--1242, 2019.

\bibitem[Lom09]{Lomeli2009}
L.~A. Lomel{\'i}.
\newblock Functoriality for the classical groups over function fields.
\newblock {\em International Mathematics Research Notices},
  2009(22):4271--4335, 2009.

\bibitem[Lom19]{Lomeli19}
L.~A. Lomel\'i.
\newblock Rationality and holomorphy of {Langlands--Shahidi} {$L$}-functions
  over function fields.
\newblock {\em Mathematische Zeitschrift}, 291:711--739, 2019.
\newblock arXiv:1505.06043v3.

\bibitem[Mor82]{Morris1982}
L.~E. Morris.
\newblock {Eisenstein} series for reductive groups over global function fields.
  {I}. {T}he cusp form case.
\newblock {\em Canadian Journal of Mathematics}, 34(1):91--168, 1982.

\bibitem[MV07]{MV2007}
I.~Mirkovi\'c and K.~Vilonen.
\newblock Geometric {Langlands} duality and representations of algebraic groups
  over commutative rings.
\newblock {\em Annals of Mathematics}, 166:95--143, 2007.

\bibitem[MV18]{MVErratum2018}
I.~Mirkovi\'c and K.~Vilonen.
\newblock Erratum for ``geometric {Langlands} duality and representations of
  algebraic groups over commutative rings''.
\newblock {\em Annals of Mathematics}, 188:1017--1018, 2018.

\bibitem[{Ope}26a]{OpenAIConstructible2026}
{OpenAI}.
\newblock Constructible tame {Hecke} eigensheaves in positive characteristic.
\newblock Preprint, \url{https://github.com/openai/math}, 2026.

\bibitem[{Ope}26b]{OpenAIFrobenius2026}
{OpenAI}.
\newblock {Frobenius} structures on tame {Hecke} eigensheaves.
\newblock Preprint, \url{https://github.com/openai/math}, 2026.

\bibitem[{Ope}26c]{OpenAIRestricted2026}
{OpenAI}.
\newblock The restricted geometric {Langlands} equivalence in positive
  characteristic.
\newblock Preprint, \url{https://github.com/openai/math}, 2026.

\bibitem[Ral84]{Rallis1984}
S.~Rallis.
\newblock On the {Howe} duality conjecture.
\newblock {\em Compositio Mathematica}, 51(3):333--399, 1984.

\bibitem[{The}26]{StacksProject}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, 2026.
\newblock \url{https://stacks.math.columbia.edu/}.

\bibitem[Xue20a]{XueCusp2020}
C.~Xue.
\newblock Cuspidal cohomology of stacks of shtukas.
\newblock {\em Compositio Mathematica}, 156(6):1079--1151, 2020.

\bibitem[Xue20b]{XueHecke2020}
C.~Xue.
\newblock Finiteness of cohomology groups of stacks of shtukas as modules over
  {Hecke} algebras, and applications.
\newblock {\em \'{E}pijournal de G\'eom\'etrie Alg\'ebrique}, 4:Article 6,
  2020.

\bibitem[Xue20c]{XueSmoothCoh2020}
C.~Xue.
\newblock Smoothness of cohomology sheaves of stacks of shtukas, 2020.
\newblock Version 1. arXiv:2012.12833.

\bibitem[Xue23]{XueIntegral2023}
C.~Xue.
\newblock Cohomology with integral coefficients of stacks of shtukas, 2023.
\newblock All references are to the numbering of version~2 of 30 August 2023.
  arXiv:2001.05805v2.

\bibitem[Zhu17]{Zhu2017}
X.~Zhu.
\newblock An introduction to affine {Grassmannians} and the geometric {Satake}
  equivalence.
\newblock In {\em Geometry of Moduli Spaces and Representation Theory},
  volume~24 of {\em IAS/Park City Mathematics Series}, pages 59--154. American
  Mathematical Society, Providence, RI, 2017.
\newblock arXiv:1603.05593.

\bibitem[Zyw13]{Zywina2013}
D.~Zywina.
\newblock Explicit class field theory for global function fields.
\newblock {\em Journal of Number Theory}, 133:1062--1078, 2013.

\end{thebibliography}
\end{document}